\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools,booktabs,tikz}
\usetikzlibrary{decorations.pathreplacing}
\usepackage[a4paper,margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newcommand{\LeoName}{Leo Ubbiali}
\hypersetup{pdftitle={Every 65 points contain a convex heptagon},pdfauthor={Mack Grenfell, Wilhelm Klopp, Dave Askey, Josh McStay, Johann Klopp, James Robert Brisbourne, Lorenz Köbis, Lukas Koebis, \LeoName}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}

\newcommand{\ES}{\operatorname{ES}}
\newcommand{\key}[1]{\texttt{#1}}
\newcommand{\rev}[1]{\overline{#1}}
\newcommand{\hash}[1]{{\footnotesize\texttt{#1}}}
\numberwithin{equation}{section}
\title{Every 65 points contain a convex heptagon}
\author{Mack Grenfell}
\author{Wilhelm Klopp}
\author{Dave Askey}
\author{Josh McStay}
\author{Johann Klopp}
\author{James Robert Brisbourne}
\author{Lorenz K\"obis}
\author{Lukas Koebis}
\author{\LeoName}
\date{25 December 2026}


\begin{document}
\begin{abstract}
We prove that every $65$ points in the plane, no three on a line, contain the vertices of a convex heptagon, so $\ES(7)\le65$. The best earlier bound was our $66$. As before, we project a set without convex heptagons from the vertices of its hull and ask how many points are needed to meet all six-cups of a projection. At most $44$ points can remain, by a theorem of Rey Gonz\'alez, and at most $21$ points are needed, by our earlier theorem on families of six-cups. For $65$ points this leaves the two values $20$ and $21$. We compare the three projections of the set with one another. We also change the orientation of single triples, so that the three orders remain consistent with each other but need not come from points, until no further change of a certain kind is possible. In the final system each order has one distinguished end, and three positions of one point at each corner have to be excluded. The proof uses the $168$ formulas of our earlier theorem, the $62$ formulas behind the bound $44$, and four new propositional formulas, all of which a SAT solver found unsatisfiable. The bound $44$ is needed for systems of signs that do not come from points. AI systems found the proof and checked it. No person has checked it, and it has not been peer reviewed.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Let $\ES(n)$ be the least number such that every $\ES(n)$ points in the plane, no three on a line, contain the vertices of a convex $n$-gon. Erd\H{o}s and Szekeres \cite{ES35,ES60} proved that $\ES(n)$ exists and is at least $2^{n-2}+1$, and they conjectured equality. For $n=7$ the conjectured value is $33$. Rey Gonz\'alez \cite{RG} proved $\ES(7)\le69$. We lowered this to $68$ in \cite{G}, to $67$ in \cite{H} and to $66$ in \cite{I}. Here we lower it once more.

\begin{theorem}\label{main}
Every $65$ points in the plane, no three on a line, contain the vertices of a convex heptagon. So $\ES(7)\le65$.
\end{theorem}

\subsection*{What the proof starts from}
Give the points of a finite planar set distinct abscissae and order them from left to right. A \emph{$k$-cup} is a set of $k$ points in convex position on the graph of a convex function, and a \emph{$k$-cap} is defined in the same way with a concave function. Let $P$ be a set of points, no three on a line, without a convex heptagon, and let $\alpha$ be a vertex of its hull. The projection of $P$ from $\alpha$ is a set $Q_\alpha$ of $|P|-1$ points that contains no six-cap and no convex heptagon \cite[Section~2]{H}. Two theorems on such sets are the starting point. They hold for \emph{signed orders}, which are finite ordered sets with a sign for each triple that satisfies three rules (Section~\ref{basic}). Every $Q_\alpha$ is a signed order, but not every signed order comes from points.
\begin{itemize}
\item A signed order without six-cups has at most $44$ points (Proposition~\ref{fortyfour}). For points in the plane this is a theorem of Rey Gonz\'alez \cite{RG}.
\item All six-cups of a signed order can be met by $21$ points. More precisely, for a family of six-cups that uses $N$ of $20$ possible labels, $N+1$ points are enough (Theorem~\ref{family}). This is the main theorem of \cite{I}.
\end{itemize}
If $|P|=65$, then $Q_\alpha$ has $64$ points. After deleting a set of points that meets all six-cups, at most $44$ points are left. So at least $20$ points are needed, and at most $21$. To prove Theorem~\ref{main} we have to exclude both values. We use the three projections of $P$ from the corners of its hull, which turns out to be a triangle, at the same time.

\subsection*{Outline}
Throughout, $A,B,C$ are the corners of the hull, and $X$, $V$, $T$ are the orders of the projections from $A$, $C$, $B$. The order $X$ runs from $B$ to $C$, the order $V$ from $A$ to $B$, and the order $T$ from $C$ to $A$. The reverse of $V$ is written $\rev V$.
\begin{enumerate}
\item We collect the facts on signed orders that we need (Section~\ref{basic}), and three bounds for the six-cups on one side or on both sides of a point that plays the role of a hull vertex (Section~\ref{sides}). These bounds rest on four new formulas. In Section~\ref{admissible} we define \emph{admissible systems}: $65$ names with an orientation of every triple, such that the views from $A$, $B$, $C$ are signed orders. All later sections are about admissible systems.
\item If something goes wrong at one end of a view, one point can be saved in a set that meets all six-cups. Two savings give $19$, a contradiction. So every view has a \emph{strong} end, where nothing goes wrong (Sections~\ref{omission}--\ref{sixth}). At a strong end the points that we call low are in a restricted pattern.
\item No corner is a strong end of both views that meet there. So the strong ends are arranged cyclically, say $X$ at $B$, $V$ at $A$ and $T$ at $C$, and every view needs exactly $20$ points (Section~\ref{twostrong}).
\item At each corner the two views begin with the same points, up to and including the fourth low point (Section~\ref{commonbeginning}). The fifth low point $H$ of $X$ also lies in $V$, and there it has one of three positions, called R, L2 and L3 (Sections~\ref{pivot} and~\ref{position}).
\item We change the orientation of one triple at a time, in such a way that the system remains admissible, until no change of a certain kind is possible (Section~\ref{moves}). In the final system the six-cups of every family that needs at least $8$ points and has positive labels satisfy the sign condition for lying below a chord. This gives a lemma on families of six-cups (Section~\ref{peeling}) that is used many times.
\item With this lemma all combinations of the three types at the three corners are excluded except L3, L3, L3 (Sections~\ref{ltwo}--\ref{typer}).
\item In the last case a count of labels has no slack, and this forces a certain six-cup in each of the three views. Together they contradict the sign rule for four points (Section~\ref{last}).
\end{enumerate}
Section~\ref{clauses} goes through the four new formulas and shows that each of their clauses holds. Section~\ref{fortyfoursection} is about the bound $44$ for signed orders.

\subsection*{What the result rests on}
Theorem~\ref{main} rests on the arguments in this paper and on the following.
\begin{enumerate}
\item[(a)] Theorem~\ref{family}, the family theorem of \cite{I}. Its proof uses $168$ unsatisfiable formulas and facts from \cite{G} and \cite{H}. There is also a formal proof in Lean that deduces the theorem, for all signed orders, from the unsatisfiability of these formulas \cite[\texttt{Heptagon.Cover21.family\_21}]{L}.
\item[(b)] Proposition~\ref{fortyfour}, the bound $44$ in signed orders. It rests on $62$ unsatisfiable formulas from the preprints \cite{RG,U} and on the deduction of the bound from them. That deduction has been checked in Lean for signed orders (Section~\ref{fortyfoursection}). The theorem for points in the plane, as it is stated in \cite{RG}, is not enough for our proof.
\item[(c)] Four new unsatisfiable formulas and one of the $168$ (Section~\ref{sides}). That each clause of these formulas is true is proved in Section~\ref{clauses}.
\item[(d)] The solver CaDiCaL and the program that replays its certificates.
\end{enumerate}
The bounds in (a) and (b) are applied to orders that no set of points need have. In several places the count has no slack, so an error of $1$ in (a) or (b) would invalidate the proof. Section~\ref{remarks} lists the main places.

The proof was found and checked by AI systems. No person has checked it, and it has not been peer reviewed. The same holds for \cite{G}, \cite{H} and \cite{I}.

\section{Signed orders}\label{basic}

We recall the definitions and facts that we need from \cite{I}, and add a few. Let $Q$ be a finite ordered set in which every triple $x<y<z$ has a sign $[x,y,z]$, which is $+$ or $-$. We call the elements of $Q$ points or names. A set of at least two points is a \emph{cup} if all its triples are positive and a \emph{cap} if all its triples are negative. A $k$-cup and a $k$-cap have $k$ points. We write a cup or a cap as a list in increasing order, and call its first and last point its ends.

\begin{definition}
A \emph{signed order} is a finite ordered set with a sign for each triple $x<y<z$ such that
\begin{enumerate}
\item[(S1)] for $i<j<k<l$ the sequence $[i,j,k],[i,j,l],[i,k,l],[j,k,l]$ changes sign at most once,
\item[(S2)] there is no seven-cup, and a cup and a cap with the same two ends have together at most $8$ points, where the ends are counted twice,
\item[(S3)] there is no six-cap.
\end{enumerate}
\end{definition}

A set of points in the plane, no three on a line and with distinct abscissae, without six-caps and without convex heptagons is a signed order, if $[x,y,z]=+$ means that $x,y,z$ is a cup \cite{I}. The \emph{reversal} $\rev Q$ of $Q$ has the reverse order and the same sign for every triple. It is again a signed order. It has the same cups and caps. Every statement below has a mirror statement, which we get by applying it to $\rev Q$.

For the rest of this section $Q$ is a signed order.

\smallskip\noindent\textbf{Four signs.} We call (S1) the \emph{four-sign rule}. We use it in the following way. If two of the four signs are known and equal, the signs between them are the same. If two of them are known and different, the signs before the first one are equal to the first one and those after the second one are equal to the second one. Two consequences are used all the time.
\begin{itemize}
\item If $[i,j,k]=[j,k,l]$, then all four signs agree. So a set is a cup or a cap if and only if its consecutive triples have the corresponding sign.
\item \emph{Replacing a point.} If a cup begins with $s,t,u$, if $s<x<t$ and $[s,x,t]=-$, then $[x,t,u]=+$, and $x$ can replace $s$ in the cup.  The mirror statement holds at the last point: if a cup ends with $r',r,s$ and $r<x<s$ with $[r,x,s]=-$, then $[r',r,x]=+$ and $x$ can replace $s$. If a cup ends with $r',r,s$ and $s<x$ with $[r,s,x]=+$, the cup can be extended by $x$, and then $x$ can also replace $s$.
\end{itemize}

\smallskip\noindent\textbf{Starts and ends.} A \emph{start} is the first point of a six-cup of $Q$ and an \emph{end} is the last point of one. Let a six-cup begin with $s,b$ and end with $z,e$.
\begin{itemize}
\item \emph{Chord.} If $s<i<e$, then $[s,i,e]=+$. Otherwise the cap $s,i,e$ and the six-cup violate (S2).
\item \emph{Nonextension.} If $i<s$, then $[i,s,b]=-$. If $j>e$, then $[z,e,j]=-$. Otherwise there is a seven-cup.
\item \emph{No start is the last point of a five-cap, and no end is the first point of a five-cap.} By nonextension the cap could be extended by $b$ or by $z$, against (S3).
\end{itemize}

\smallskip\noindent\textbf{Ranks.} For $x<y$ let $I(x,y)$ and $D(x,y)$ be the largest numbers of edges in a cup and in a cap whose last edge is $xy$, and let $O(x,y)$ and $W(x,y)$ be the same numbers for cups and caps whose first edge is $xy$. Here a chain with $k$ points has $k-1$ edges. All four are at least $1$, and
\begin{equation}\label{sums}
I(x,y)+O(x,y)\le6,\qquad D(x,y)+W(x,y)\le5 .
\end{equation}
If $[x,y,z]=+$, then
\begin{equation}\label{grow}
\begin{gathered}
I(y,z)\ge I(x,y)+1,\qquad O(x,y)\ge O(y,z)+1,\\
I(x,z)\ge I(x,y),\qquad O(x,z)\ge O(y,z),\qquad D(x,z)\le D(x,y),\qquad W(x,z)\le W(y,z).
\end{gathered}
\end{equation}
If $[x,y,z]=-$, the same holds with $I,O$ and $D,W$ exchanged. These are proved in \cite[Section~2]{I}, except for the last two inequalities. For $D(x,z)\le D(x,y)$ let a cap end with $w,x,z$. In the four signs of $w<x<y<z$ the second is $-$ and the fourth is $+$. So the first is $-$, and $y$ can replace $z$. The last inequality is the reflection.

\smallskip\noindent\textbf{Labels.} Let $h(y)$, the \emph{height} of $y$, be the maximum of $D(x,y)$ over $x<y$, and let $A(y)$ be the maximum of $D(x,y)$ over those $x<y$ with $I(x,y)\ge2$. An empty maximum is $0$. Let $g(y)$ and $B(y)$ be the same numbers in $\rev Q$. So $g(y)$ is the maximum of $W(y,x)$ over $x>y$, and $B(y)$ is the maximum over those $x>y$ with $O(y,x)\ge2$. The \emph{start label} of $y$ is $L(y)=h(y)A(y)$ and its \emph{end label} is $R(y)=g(y)B(y)$, written as two digits. If $s$ is a start, then $0\le A(s)\le h(s)\le3$, and if $e$ is an end, then $0\le B(e)\le g(e)\le3$. So there are ten possible labels for starts and ten for ends. We write $L\le L'$ if both digits of $L$ are at most those of $L'$. \emph{Labels and ranks are always taken in the whole signed order, also when we consider only some of its six-cups.}

\smallskip\noindent\textbf{Low points.} A point $y$ is \emph{low} if $[i,j,y]=-$ for all $i<j<y$. Otherwise it is \emph{positive}. A point is \emph{right-low} if it is low in $\rev Q$, that is, if $[y,i,j]=-$ for all $y<i<j$, and otherwise it is \emph{right-positive}. The following facts are immediate from the definitions.
\begin{itemize}
\item The point $y$ is low if and only if $A(y)=0$. It is positive if and only if $h(y)\ge A(y)\ge1$.
\item If $y$ is low, every cap that ends before $y$ can be extended by $y$. So $h(y)>h(x)$ for all $x<y$, and a cap with $r$ points before $y$ gives $h(y)\ge r$. In particular there is at most one low point of each height, and the heights of the low points increase from left to right. The heights of all points are at most $4$, by (S3).
\item The first two points of $Q$ are low, with heights $0$ and $1$.
\item A right-low point is not a start, and a low point is not an end, since a six-cup beginning with $s,b,c$ has $[s,b,c]=+$.
\end{itemize}
So each of the start labels $00,10,20,30$ occurs at no more than one point, the low point of that height, and each of the end labels $00,10,20,30$ occurs at no more than one point, the right-low point $y$ with $g(y)=0,1,2,3$. We call these eight labels \emph{low} and the other twelve, $11,21,22,31,32,33$ for starts and for ends, \emph{positive}. The point with a low label is its \emph{carrier}.

\begin{lemma}\label{equal}
Let $s<t$ be points of $Q$. If $h(s)\ge h(t)$, then $I(s,t)\ge2$. If $L(s)\ge L(t)$ and $t$ is positive, then $I(s,t)\ge3$. In $\rev Q$ this reads: if $q<p$ and $g(q)\le g(p)$, then $O(q,p)\ge2$, and if $R(q)\le R(p)$ and $q$ is right-positive, then $O(q,p)\ge3$.
\end{lemma}
\begin{proof}
This is \cite[Lemma~5]{I}, where $s$ and $t$ are starts. The proof does not use this. If $I(s,t)=1$, then $[w,s,t]=-$ for all $w<s$, and a longest cap that ends at $s$ extends to $t$, so $h(t)>h(s)$. Now let $L(s)\ge L(t)$ and suppose $I(s,t)=2$. Then $A(t)\ge D(s,t)$. If $A(s)>0$, take $w<s$ with $I(w,s)\ge2$ and $D(w,s)=A(s)$. The sign $[w,s,t]$ is negative, since otherwise $I(s,t)\ge3$. So $A(t)\ge D(s,t)>A(s)$, a contradiction. If $A(s)=0$, then $A(t)\ge1>A(s)$, a contradiction.
\end{proof}

\begin{lemma}\label{mixed}
Let $x<y<w$ with $[x,y,w]=+$ and $I(x,y)\ge3$. Then $O(j,w)\le2$ for every $j$ with $y\le j<w$ and $[x,j,w]=+$.
\end{lemma}
\begin{proof}
By \eqref{grow}, $I(y,w)\ge4$, so $O(y,w)\le2$. Let $j>y$ and suppose $O(j,w)\ge3$. Then $O(x,j)\ge4$, so $I(x,j)\le2$. The four signs of $x<y<j<w$ have $+$ in the second and third place, so $[x,y,j]=+$ or $[y,j,w]=+$. In the first case $I(x,j)\ge I(x,y)\ge3$, and in the second case $O(y,w)\ge O(j,w)\ge3$. Both are impossible.
\end{proof}
This is a part of \cite[Lemma~7]{I}. We call it the \emph{mixed chord rule}. If $x\to w$ is a six-cup, all signs $[x,j,w]$ are positive by the chord property, and the rule says: if $I(x,y)\ge3$ and $x<y<w$, then $O(j,w)\le2$ for all $j$ with $y\le j<w$.

\smallskip\noindent\textbf{Cups and caps.} A signed order, or a subset of one, that contains no $a$-cup and no $b$-cap has at most $\binom{a+b-4}{a-2}$ points. The proof of Erd\H{o}s and Szekeres \cite{ES35} uses only the four-sign rule: if a point is the last point of an $(a-1)$-cup and the first point of a $(b-1)$-cap, then one of the two chains can be extended. We use the cases $(a,b)=(4,4)$, with $6$ points, and $(4,5)$, with $10$ points.

\smallskip\noindent\textbf{Slopes.} By \cite[Lemma~9]{I} one can assign different integers $\mu(i,j)$ to the pairs $i<j$ of $Q$ such that for $i<j<k$
\begin{equation}\label{slopes}
\begin{aligned}
\mu(i,j)<\mu(i,k)<\mu(j,k)&\quad\text{if $[i,j,k]=+$,}\\
\mu(i,j)>\mu(i,k)>\mu(j,k)&\quad\text{if $[i,j,k]=-$.}
\end{aligned}
\end{equation}

\smallskip\noindent\textbf{Inner upper points.} Let $M$ be a set of points of $Q$. A point $H\in M$ is an \emph{inner upper point} of $M$ if it is neither the first nor the last point of $M$ and $[i,H,j]=-$ for all $i<H<j$ in $M$. By \cite[Lemma~10(i)]{I}, \emph{if $M$ has at least two points, first point $u$ and last point $v$, and no inner upper point, then $[u,i,v]=+$ for all $i\in M$ with $u<i<v$.} If $H$ is an inner upper point of $M$, no six-cup inside $M$ has points before $H$ and points after $H$ unless $H$ is its first or last point. For if $s<H<e$ are the ends of the six-cup, then $[s,H,e]=-$ contradicts the chord property. So a six-cup inside $M$ lies \emph{strictly before} $H$, or \emph{strictly after} $H$, or it ends at $H$, or it starts at $H$. We say that a six-cup \emph{straddles} $H$ if its ends are $s<H<e$.

\smallskip\noindent\textbf{Transversals.} Let $F$ be a family of six-cups of $Q$. A \emph{transversal} of $F$ is a set of points that meets every member of $F$, and $\tau(F)$ is the least size of a transversal. We also call $\tau(F)$ the \emph{cost} of $F$, and the points of a transversal its \emph{hits}. If $M$ is a set of points, the cost of $M$ is the cost of the family of six-cups inside $M$, and a transversal of $M$ is one of this family. We write $\tau(Q)$ for the cost of $Q$. A point is \emph{live} for $F$ if it lies on a member of $F$. Let $N(F)$ be the number of different start labels at the starts of members of $F$ plus the number of different end labels at their ends. A label \emph{occurs} in $F$, in one of the two roles, if it is counted here.

\begin{theorem}[{\cite[Theorem~1]{I}}]\label{family}
Every nonempty family $F$ of six-cups of a signed order satisfies $\tau(F)\le N(F)+1$.
\end{theorem}
The theorem is proved in \cite{I} for all signed orders. Section~15 there, ``Why every step holds in a signed order'', goes through its proof with this question. We use it mostly in the following form. \emph{Paying} a set $S$ of points means that we put $S$ into the transversal and pass to the members that avoid $S$. If the members of $F$ that avoid $S$ use at most $n$ labels, then $F$ has a transversal with at most $|S|+n+1$ points that contains $S$. (If no member avoids $S$, then $S$ itself is a transversal.)

\begin{proposition}\label{fortyfour}
A signed order without six-cups has at most $44$ points.
\end{proposition}
This is discussed in Section~\ref{fortyfoursection}. For points in the plane it is \cite[Theorem~1.3]{RG}. It follows that in a signed order with $64$ points every transversal of all six-cups has at least $20$ points. So by Theorem~\ref{family}
\begin{equation}\label{twentyone}
20\le\tau(Q)\le21\qquad\text{for every signed order $Q$ with $64$ points.}
\end{equation}

We need one more simple fact.
\begin{lemma}\label{seven}
Let $M$ be a set of points of $Q$ with cost at least $7$. Then $M$ contains a four-cap. Every low point after $M$ has height $4$, and every right-low point $y$ before $M$ has $g(y)=4$. In particular no low label occurs at a start after $M$ or at an end before $M$.
\end{lemma}
\begin{proof}
Suppose that $M$ contains no four-cap. If $s$ is the start of a six-cup inside $M$, then no three-cap of $M$ ends at $s$, since by nonextension it could be extended by the second point of the six-cup. So all triples of such starts are positive. They form a cup, which has at most six points, and they are a transversal of $M$. This contradicts the cost. A low point after a four-cap has height at least $4$, and heights are at most $4$. The rest is the reflection.
\end{proof}

\section{Six-cups on the two sides of a point}\label{sides}

The three propositions of this section rest on formulas. The reductions to the formulas and the reasons for all clauses are in Section~\ref{clauses}. In all three, $Q$ is a signed order.

\begin{proposition}\label{oneside}
Let $H<u<v$ be points of $Q$ with $[H,u,v]=-$, and let $M$ be a set of points before $H$ with $[i,H,u]=-$ for all $i\in M$. Then the cost of $M$ is at most $6$.

The mirror statement: let $u<v<H$ with $[u,v,H]=-$, and let $M$ be a set of points after $H$ with $[v,H,j]=-$ for all $j\in M$. Then the cost of $M$ is at most $6$.
\end{proposition}
No six-cup is assumed to start or end at $H$, and $u$ and $v$ can be any points of $Q$.

\begin{proposition}\label{twopos}
Let $H$ be a point of $Q$, let $F$ be a nonempty family of six-cups strictly before $H$, and $G$ a nonempty family of six-cups strictly after $H$. Suppose that $[i,H,j]=-$ whenever $i$ lies on a member of $F$ and $j$ on a member of $G$, and that all labels that occur in $F$ and in $G$ are positive. Then $\tau(F)+\tau(G)\le5$.
\end{proposition}

\begin{proposition}\label{fivetwo}
Let $H$, $F$ and $G$ be as in Proposition~\textup{\ref{twopos}}, but without any assumption on labels. If $\tau(F)\ge5$, then $\tau(G)=1$, and if $\tau(G)\ge5$, then $\tau(F)=1$.
\end{proposition}

\begin{corollary}\label{split}
In the situation of Proposition~\textup{\ref{fivetwo}} we have $\tau(F),\tau(G)\le6$ and $\tau(F)+\tau(G)\le8$. So if an inner upper point $H$ of a set $M$ has six-cups of $M$ strictly on both sides, the cost of $M$ is at most $9$.
\end{corollary}
\begin{proof}
Let $s,t$ be the first two points of a member of $G$. Then $[H,s,t]=-$ by nonextension, and $[i,H,s]=-$ for all points $i$ on members of $F$. Proposition~\ref{oneside} gives $\tau(F)\le6$, and by reflection $\tau(G)\le6$. If one of the two numbers is at least $5$, the other one is $1$ and the sum is at most $7$. Otherwise both are at most $4$. The last claim follows because $H$ meets all other six-cups inside $M$.
\end{proof}

\section{Admissible systems}\label{admissible}

Let $\chi$ be an alternating orientation on a finite set of names. So $\chi(x,y,z)\in\{+,-\}$ for distinct names, and $\chi$ changes its sign when two arguments are exchanged. In particular $\chi(x,y,z)=\chi(y,z,x)$. For points in the plane, no three on a line, let $\chi(x,y,z)=+$ if $x,y,z$ is a counterclockwise triangle.

\begin{definition}
An \emph{admissible system} is a set of $65$ names, three of which are called $A$, $B$, $C$, with an alternating orientation $\chi$ such that the following holds.
\begin{enumerate}
\item[(A1)] For each $D\in\{A,B,C\}$ the relation ``$i$ comes before $j$ if and only if $\chi(D,i,j)=-$'' is a linear order on the $64$ names other than $D$. The order for $D=A$ is called $X$. Its first name is $B$ and its last name is $C$. The order for $D=C$ is called $V$. It runs from $A$ to $B$. The order for $D=B$ is called $T$. It runs from $C$ to $A$.
\item[(A2)] Each of $X$, $V$, $T$, with the sign $[i,j,k]=\chi(i,j,k)$ for $i<j<k$ in this order, satisfies the four-sign rule \textup{(S1)}.
\item[(A3)] There are no seven distinct names $z_1,\dots,z_7$ such that all $\chi(z_i,z_j,z_k)$ with $i<j<k$ are equal.
\end{enumerate}
\end{definition}
We call $X$, $V$ and $T$ the \emph{views}, and the names other than $A,B,C$ \emph{interior}. When several orders are in use, we write $i<_Xj$ and $[i,j,k]_X$ for the order and the signs in $X$, and similarly for the others. Condition (A3) does not change if the list $z_1,\dots,z_7$ is rotated or reversed (which changes all signs).

\begin{lemma}\label{changed}
Let $Q$ be a set of names of an admissible system, and let a linear order on $Q$ be given such that the signs $[i,j,k]=\chi(i,j,k)$ for $i<j<k$ satisfy \textup{(S1)} and there is no six-cap. Then $Q$ is a signed order. The same holds with the signs $-\chi(i,j,k)$.
\end{lemma}
\begin{proof}
The second claim follows from the first one, because (A3) does not change when $\chi$ is replaced by $-\chi$. We have to check (S2). All triples of a seven-cup are positive, against (A3). Let a cup and a cap have the same ends $l<r$ and nine points in total. If $t$ is an inner point of the cap and $a$ one of the cup, then $[l,t,r]=-$ and $[l,a,r]=+$. So the inner points are different, and the union has seven points. We show that these signs hold:
\begin{equation}\label{polygon}
\begin{aligned}
\chi(a,b,t)&=+\quad\text{for points $a<b$ of the cup and an inner point $t$ of the cap,}\\
\chi(t,t',a)&=-\quad\text{for points $t<t'$ of the cap and an inner point $a$ of the cup.}
\end{aligned}
\end{equation}
For a point $a<t$ of the cup, $[a,t,r]=-$. This is clear for $a=l$, and otherwise the four signs of $l<a<t<r$ have $+$ in the second and $-$ in the third place. In the same way $[l,t,b]=-$ for a point $b>t$ of the cup: for $b\neq r$ the four signs of $l<t<b<r$ have $-$ in the second and $+$ in the third place. If $a<t<b$, then $[a,t,b]=-$. For $b=r$ this was just shown, and otherwise the four signs of $a<t<b<r$ have $-$ in the second and $+$ in the third place. If $t<a$, then $[t,a,b]=+$, by the four signs of $l<t<a<b$, where the second is $-$ and the third is $+$. If $b<t$, then $[a,b,t]=+$, by the four signs of $a<b<t<r$, where the second is $+$ and the third is $-$. (For $a=l$ in the second to last case there is nothing to show, as $t<a$ is impossible, and for $b=r$ in the last case as well.) This proves the first line of \eqref{polygon}. The second line is the same statement with all signs reversed.

Now list the points of the cup in increasing order and then the inner points of the cap in decreasing order. These are seven names. A triple of the cup is positive. A triple $a,b,t$ with $a<b$ on the cup is positive by the first line. A triple $a,t',t$ with $a$ on the cup and inner points $t<t'$ of the cap is positive by the second line, or, if $a\in\{l,r\}$, because $a,t,t'$ lie on the cap. A triple of inner points of the cap in decreasing order is positive. This contradicts (A3).
\end{proof}

\begin{lemma}\label{views}
In an admissible system $X$, $V$ and $T$ are signed orders with $64$ points. So every view $Q$ has $20\le\tau(Q)\le21$.
\end{lemma}
\begin{proof}
If $z_1,\dots,z_6$ is a six-cap of $X$, then all triples of $A,z_1,\dots,z_6$ are negative, against (A3). So there is no six-cap in $X$, and in the same way none in $V$ and $T$. Lemma~\ref{changed} and \eqref{twentyone} give the claims.
\end{proof}

We shall also change the order of one view and keep $\chi$. Such an order need not be a view of an admissible system. Lemma~\ref{changed} says when it is a signed order. We need the signs $-\chi$ if we start from the reversal of a view.

\begin{proposition}\label{real}
Let $P$ be a set of $65$ points in the plane, no three on a line, without a convex heptagon. Then the convex hull of $P$ is a triangle. If $A,B,C$ are its vertices in clockwise order, then $P$ with the orientation of its triples is an admissible system.
\end{proposition}
\begin{proof}
For a hull vertex $\alpha$ let $Q_\alpha$ be the projection of $P$ from $\alpha$. By \cite[Section~2]{H} it is a signed order on the $64$ points of $P\setminus\{\alpha\}$ in clockwise order around $\alpha$, and the signs are the orientations of the triples of $P$. Suppose that the hull has more than three vertices. Then it has a vertex $H$ other than $\alpha$ and its two neighbours, and this $H$ is an inner upper point of $Q=Q_\alpha$. (See the proof of \cite[Lemma~9]{H}. Let $i<H<j$ in $Q$. Then $H$ lies in the angle $i\alpha j$. It does not lie in the triangle $\alpha ij$, because it is a hull vertex. So $H$ and $\alpha$ are on different sides of the line $ij$, and $i,H,j$ is a clockwise triangle.) If there are six-cups strictly on both sides of $H$, then $\tau(Q)\le9$ by Corollary~\ref{split}. If there are none on either side, then $\tau(Q)\le1$. Let there be six-cups strictly after $H$ only. Pay $H$. Every other start $s$ comes after $H$, and $[i,H,s]=-$ for the first point $i$ of $Q$, so $h(s)\ge2$. So the start labels $00,10,11$ do not occur, and $\tau(Q)\le1+17+1=19$. By reflection the same holds if there are six-cups strictly before $H$ only. All this contradicts \eqref{twentyone}.

So the hull is a triangle. The clockwise order around $A$ starts at the next vertex $B$ and ends at $C$. The same holds at the other two vertices, and this gives (A1). Condition (A2) holds for points in the plane. If all triples $z_i,z_j,z_k$ with $i<j<k$ of seven points have the same orientation, then the line through $z_i$ and $z_{i+1}$ has all other points on one side (with $z_8=z_1$), so the seven points are in convex position. This gives (A3).
\end{proof}
Until the end of the proof of Theorem~\ref{main} we show that there is no admissible system. Points in the plane are not used any more.

\subsection*{Symmetries}
If we rename the corners by $A\to C\to B\to A$, the views change by $X\to V\to T\to X$. So every statement on $X$ and the corner $B$ also holds for $V$ and the corner $A$, and for $T$ and the corner $C$. We call this \emph{rotation}. Next, replace $\chi$ by $-\chi$ and exchange the names of two corners, say $B$ and $C$. Then all three orders are reversed, and we get an admissible system again. Its views are $\rev X$, $\rev T$ and $\rev V$ in the places of $X$, $V$ and $T$, with the same signs of sorted triples. If we exchange $A$ and $C$ instead, the new views are $\rev V$, $\rev X$ and $\rev T$ in the places of $X$, $V$ and $T$. We call this \emph{reflection}.

At the corner $B$ the view $X$ begins and the view $V$ ends. So $X$ and $\rev V$ both begin with $B$. In the same way $V$ and $\rev T$ begin with $A$, and $T$ and $\rev X$ begin with $C$.

\subsection*{Reading one view in another}
By (A1), and since $B$ is the first and $C$ the last name of $X$ and so on, we have for interior names $i<_Xj$
\begin{equation}\label{readx}
[i,j,C]_X=-\iff i<_Vj,\qquad [B,i,j]_X=-\iff i<_Tj,\qquad [B,i,C]_X=+ .
\end{equation}
For the last one note that $C$ is the first name of $T$, so $\chi(B,C,i)=-$ and $\chi(B,i,C)=+$. By rotation, for interior names $i<_Vj$ and $i<_Tj$, respectively,
\begin{align}
[i,j,B]_V=-&\iff i<_Tj,& [A,i,j]_V=-&\iff i<_Xj,& [A,i,B]_V&=+ ,\label{readv}\\
[i,j,A]_T=-&\iff i<_Xj,& [C,i,j]_T=-&\iff i<_Vj,& [C,i,A]_T&=+ .\label{readt}
\end{align}
If three names occur in the same order in two views, their signs in the two views agree. If they occur in the opposite order, for instance $x<y<z$ in $X$ and $z<y<x$ in $V$, the signs are opposite. So
\begin{equation}\label{opposite}
[x,y,z]_{\rev V}=-[x,y,z]_X\qquad\text{if $x<y<z$ in $X$ and in $\rev V$,}
\end{equation}
and the same holds for $V$ and $\rev T$, and for $T$ and $\rev X$.

\section{The first omitted point}\label{omission}

If $S$ is a transversal of some family, the points that are not in $S$ are \emph{omitted}. The next lemma is used on almost every page. In \cite{H} it appears for minimum transversals of a projection.

\begin{lemma}\label{cleanup}
Let $Q$ be a signed order, and let $S$ be a transversal of all six-cups of $Q$ that omits at least one point. Let $u$ be the first omitted point, and let $i<r<u$ with $[i,r,u]=+$. Then $S\setminus\{r\}$ is also a transversal of all six-cups of $Q$.

The same holds for the family of all six-cups of $Q$ that end before a fixed point.
\end{lemma}
\begin{proof}
All points before $u$ are in $S$, in particular $r$. Suppose that a six-cup meets $S$ only in $r$. Its other points are omitted, so they are not before $u$, and the six-cup begins with $r,t,v$ where $t\ge u$. By nonextension $[i,r,t]=-$. So $t\neq u$. The four signs of $i<r<u<t$ begin with $+,-$, so $[r,u,t]=-$. Hence $u$ can replace $r$ in the six-cup. The new six-cup contains no point of $S$, a contradiction. It has the same last point as the old one, so the argument also works for the second family.
\end{proof}

If the first omitted point $u$ is positive, there are such $i$ and $r$. We say that we \emph{clean up} when we replace $S$ by $S\setminus\{r\}$. This saves one hit. The hit $r$ that is removed lies strictly between the first point of $Q$ and $u$. In particular, \emph{the first omitted point of a transversal of $Q$ with $\tau(Q)$ points is low.} By reflection we can clean up at the last omitted point if it is right-positive.

A \emph{private cup} of a hit $r\in S$ is a member of the family under consideration that meets $S$ only in $r$. If a hit has no private cup, it can be removed from $S$. If all private cups of $r$ contain a point $e\ne r$, we can replace $r$ by $e$. In both cases we get a transversal that omits $r$ and has at most as many points.

\section{Three tests at an end}\label{tests}

In this section $Q$ is a view of an admissible system or the reversal of a view. So $Q$ has $64$ points, and \eqref{twentyone} holds. Let $o$ be its first point and $l$ its last point. We state tests for the left end of $Q$. The tests for the right end are those for the left end of $\rev Q$.

\begin{itemize}
\item[(E1)] The four labels $00,10,20,30$ occur at starts, and there is a low point $k$ of height $4$ among the first $22$ points of $Q$.

If (E1) holds, let $s_0<s_1<s_2<s_3<k$ be the low points of heights $0,1,2,3,4$. So $s_0=o$.

\item[(E2)] Let $K$ be a nonempty set of points before $k$ with $o\notin K$. Consider the six-cups that lie in $K\cup\{y:k\le y<l\}$ and contain a point of $K$. Every set of points outside $K$ that meets all of them has at least $|K|$ points, and at least $|K|+1$ points if the first point of $K$ is positive.

\item[(E3)] The following configuration does not exist: $D$ is the set of points before $s_3$, $|D|\le6$, and $J>s_3$ is a point such that $[i,J,j]=-$ for all $i<J<j$ outside $D$, no six-cup that avoids $D$ lies strictly before $J$, and $[d,j,J]=+$ for all $d\in D$ and $s_3\le j<J$.
\end{itemize}
Condition (E2) is only formulated when (E1) holds, and (E3) when (E1) holds. An end \emph{passes} a test if the condition holds there, and it \emph{fails} otherwise. If (E1) fails we also say that the end fails (E2). In (E2) a six-cup of the described kind may consist of points of $K$ and points from $k$ on. If one of these six-cups lies inside $K$, no set outside $K$ meets it, and then (E2) says nothing. We note two special cases of (E2).

\begin{lemma}\label{single}
Let the left end pass \textup{(E1)} and \textup{(E2)}. Every point $r$ with $o<r<k$ is the first point of a six-cup whose other points are in $\{y:k\le y<l\}$. If $r$ is positive, there are two such six-cups with different last points, and no point other than $r$ lies on all of them.
\end{lemma}
\begin{proof}
Take $K=\{r\}$. The six-cups in question start at $r$. The empty set does not meet all of them, and if $r$ is positive, no single point does.
\end{proof}

\subsection*{Opposite failures of \textup{(E1)} or \textup{(E2)}}

\begin{lemma}\label{opposite12}
At least one end of $Q$ passes both \textup{(E1)} and \textup{(E2)}.
\end{lemma}
\begin{proof}
Suppose that both ends fail. Pay the carriers of the low labels that occur, at starts and at ends. Let $m\le8$ be their number. At most $12$ labels are left. By Theorem~\ref{family} we get a transversal $S$ with at most $m+13=21-(8-m)$ points that contains these carriers. We show that each failing end saves one more hit.

If one of the four low labels of the end does not occur, then this end contributes to $8-m$, and one hit is already saved. Let this not be the case at the left end. Then $s_0,\dots,s_3\in S$. Since $|S|\le21$, the first omitted point $u$ is among the first $22$ points. If $u$ is positive, we clean up. If $u$ is low, its height is not one of $0,1,2,3$, so it is $4$. So $k$ exists and $u=k$, and (E1) holds. All points before $k$ are hits. As the end fails, (E2) is violated by a set $K$ and a set $R$ outside $K$ that meets all the six-cups in question, where $|R|<|K|$, or $|R|=|K|$ and the first point of $K$ is positive. Let $S'=(S\setminus K)\cup R$. This is a transversal. Indeed a six-cup that avoids $S'$ meets $K$. It contains no point before $k$ outside $K$. It does not contain $l$, since otherwise it ends at $l$, the label $00$ occurs at the end $l$, and $l\in S$. (Note that $l\notin K$.) So it lies in $K\cup\{y:k\le y<l\}$, and $R$ meets it. If $|R|<|K|$, we have saved a hit. If $|R|=|K|$, the first omitted point of $S'$ is the first point of $K$, which is positive, and we clean up.

All hits that were removed are among the first $22$ points of $Q$, and $o$ was not removed. Now treat the right end in the same way, starting from the new transversal. The argument used that the carriers at that end are hits, but only those among the last $22$ points of $Q$, as the last omitted point is one of these $22$ points. It also used that the point $o$ is a hit if it is a start. Since $64\ge44$, nothing of this has changed. So we get a transversal of $Q$ with at most $19$ points, against \eqref{twentyone}.
\end{proof}
We shall use the second part of this proof again in the following form.

\begin{lemma}\label{saveone}
Let the right end of $Q$ fail \textup{(E1)} or \textup{(E2)}. Let $S$ be a transversal of all six-cups of $Q$ with at most $21$ points that contains the carriers of all low end labels that occur, and also $o$ if $o$ is a start. If all four low end labels occur, there is a transversal of $Q$ with at most $|S|-1$ points. All hits that are removed are among the last $22$ points of $Q$.
\end{lemma}

\subsection*{Moving one point}
\begin{lemma}\label{swap}
Let a linear order with signs satisfy \textup{(S1)}. Let $j,J$ be consecutive, $j<J$, let $c\in\{+,-\}$, and suppose that $[i,j,J]=c$ for all $i<j$ and $[j,J,z]=-c$ for all $z>J$. Exchange $j$ and $J$ in the order, and reverse the signs of all triples that contain both. The new order satisfies \textup{(S1)}.
\end{lemma}
\begin{proof}
The rule can only fail for four points that include $j$ and $J$. Let $a,b$ be the signs of the two triples that contain only one of the two, in the order in which they appear in (S1) before the exchange. The four signs change as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
other two points & before & after\\
\midrule
both earlier & $(a,b,c,c)$ & $(b,a,-c,-c)$\\
one earlier, one later & $(c,a,b,-c)$ & $(-c,b,a,c)$\\
both later & $(-c,-c,a,b)$ & $(c,c,b,a)$\\
\bottomrule
\end{tabular}
\end{center}
A sequence in the second column has more than one change exactly if $(a,b)$ is $(c,-c)$ in the first and in the third row, and $(-c,c)$ in the second row. A sequence in the last column has more than one change exactly if $(b,a)$ is $(-c,c)$ in the first and in the third row, and $(c,-c)$ in the second row. These are the same conditions.
\end{proof}

\subsection*{The configuration in \textup{(E3)}}
In the rest of the section let the left end pass (E1) and (E2) and fail (E3), and let $D$ and $J$ be as in (E3). Put $U=s_3$. So $D$ contains $s_0,s_1,s_2$. As $h(U)=3$ and $U$ is low, $D$ contains a three-cap and no four-cap, and every point of $D$ has height at most $2$. By the condition on $J$, a six-cup that avoids $D$ and $J$ lies strictly after $J$. So $D$, $J$ and a transversal of the points after $J$ meet all six-cups, and
\begin{equation}\label{thirteen}
\text{the cost of }\{y:y>J\}\text{ is at least }20-6-1=13 .
\end{equation}

\begin{lemma}\label{allpositive}
$[i,j,J]=+$ for all $i<j<J$ with $j\ge U$.
\end{lemma}
\begin{proof}
For $i\in D$ this is assumed. By (E1), $U$ is the first point of a six-cup. It avoids $D$, so it does not straddle $J$ and does not lie strictly before $J$. So it ends at $J$, and the chord property gives $[U,j,J]=+$ for $U<j<J$. Suppose that $[i,j,J]=-$ for some $U<i<j<J$. For all $z>J$ we have $[j,J,z]=-$. The mirror statement in Proposition~\ref{oneside}, with $u=i$, $v=j$ and $H=J$, shows that the points after $J$ have cost at most $6$. This contradicts \eqref{thirteen}.
\end{proof}

\begin{lemma}\label{deletion}
Suppose that $D\cup\{J\}$ contains a four-cap that ends at $J$. Then no six-cup that avoids $J$ has the start label $30$ or $31$. This remains true if the order of the points after $J$ is changed, while every triple keeps its orientation, in such a way that we still have a signed order in which $[i,J,j]=-$ for all $i<J<j$ outside $D$ and every six-cup that avoids $D$ and $J$ lies strictly after $J$.
\end{lemma}
\begin{proof}
Let $s$ be the start of a six-cup that avoids $J$. If $s\in D$, then $h(s)\le2$. Otherwise the six-cup avoids $D$ and lies strictly after $J$. Let $s,t$ be its first two points and $a,c,d,J$ the four-cap. By nonextension $[J,s,t]=-$. If $[d,J,s]=-$, then $a,c,d,J,s,t$ is a six-cap. So $[d,J,s]=+$ and $I(J,s)\ge2$. Also $[U,J,s]=-$, so $D(J,s)\ge2$. Hence $A(s)\ge2$. These steps use only the stated properties.
\end{proof}

Now suppose that $D\cup\{J\}$ contains no four-cap that ends at $J$. Let $Q^*$ be the order that arises from $Q$ when $J$ is moved to the place immediately before $U$, where every triple keeps its orientation: if two points of a triple are exchanged in the order, its sign is reversed. So the sign of a triple in the new order is again its orientation $\chi$, or $-\chi$ if $Q$ is the reversal of a view. We write $[\cdot]^*$, $h^*$ and so on for signs and labels in $Q^*$.

\begin{lemma}\label{moving}
\textup{(i)} $Q^*$ is a signed order. For $U\le j<J$ and every $z$ after $j$ in $Q^*$ we have $[J,j,z]^*=+$.

\noindent\textup{(ii)} The points $s_0,s_1,s_2$ are low in $Q^*$ and have the same heights as in $Q$. The start label $30$ does not occur in $Q^*$.

\noindent\textup{(iii)} Let $S^*$ be a transversal of the following six-cups of $Q^*$: those that are also six-cups of $Q$, and those of the form $J,x_1,\dots,x_5$ where $x_1,\dots,x_5,J$ is a six-cup of $Q$ and $x_1\ge U$. If $s_0,s_1,s_2\in S^*$, then $Q$ has a transversal $S$ with $|S|\le|S^*|$ that contains $o$ and all points of $S^*\setminus D$.
\end{lemma}
\begin{proof}
(i) We move $J$ to the left, past one point $j$ at a time. Before the step from $j,J$ to $J,j$ we have $[i,j,J]=+$ for every earlier $i$, by Lemma~\ref{allpositive}. For every later $z$ we have $[j,J,z]=-$. If $z>J$ in $Q$ this is assumed. Otherwise $J$ has already passed $z$, so $j<z<J$ in $Q$, and $[j,z,J]=+$ was reversed. So Lemma~\ref{swap} applies, and (S1) holds after each step. After the step $[J,j,z]=+$ for all later $z$, and this does not change any more. This is the second claim.

Suppose that $Q^*$ contains a six-cap $E$. If $E$ does not contain both $J$ and a point $j$ with $U\le j<J$ in $Q$, then its points have the same order in $Q$, and it is a six-cap of $Q$. Otherwise let $j$ be the point after $J$ in $E$. The points right after $J$ in $Q^*$ are those that $J$ has passed, so $U\le j<J$ in $Q$. No point $z$ follows $j$ in $E$, since $[J,j,z]^*=+$. So four points of $E$ come before $J$. They lie in $D$, and the last three of them and $J$ form a four-cap in $D\cup\{J\}$ that ends at $J$, against the assumption. So $Q^*$ has no six-cap, and Lemma~\ref{changed} applies.

(ii) The points of $D$ and their predecessors have not changed. The point $U$ is low in $Q^*$, since $[d,d',U]^*=-$ for $d<d'$ in $D$ as before, and $[d,J,U]^*=-[d,U,J]=-$. A three-cap of $D$ extends to $U$, so $h^*(U)\ge3$. A cap with more points that ends at $U$ has to contain $J$, since $h(U)=3$. It then consists of a cap of $D\cup\{J\}$ that ends at $J$ and of $U$, and so it has at most four points. Hence $h^*(U)=3$. If a six-cup of $Q^*$ starts at $U$, it avoids $D$ and $J$, and it is a six-cup of $Q$. But the six-cups of $Q$ that start at $U$ end at $J$, as we have seen in the proof of Lemma~\ref{allpositive}. So the only low point of height $3$ is not a start in $Q^*$.

(iii) First, $J,x_1,\dots,x_5$ is a cup in $Q^*$, because $[J,x_1,x_2]^*=[x_1,x_2,J]=+$. A six-cup of $Q$ that does not contain $J$ is a six-cup of $Q^*$. Suppose $D\subseteq S^*$. Then $S^*$ is a transversal of $Q$. Indeed a six-cup of $Q$ that avoids $S^*$ would avoid $D$ and contain $J$. It does not straddle $J$. If it begins with $J$, it is a six-cup of $Q^*$ too. If it ends with $J$, it has the form $x_1,\dots,x_5,J$ with $x_1\ge U$. In both cases $S^*$ meets it. Now let $D\not\subseteq S^*$. The set $S^*\cup\{J\}$ meets all six-cups of $Q$. Its first omitted point lies in $D$. It is positive, because the low points in $D$ are $s_0,s_1,s_2$. So we can clean up in $Q$, and this removes a point of $D$ other than $o$. The result has at most $|S^*|$ points.
\end{proof}

\subsection*{Opposite failures that involve \textup{(E3)}}

\begin{proposition}\label{opposite123}
At least one end of $Q$ passes \textup{(E1)}, \textup{(E2)} and \textup{(E3)}.
\end{proposition}
\begin{proof}
By Lemma~\ref{opposite12} and by reflection we may assume that the left end passes (E1) and (E2) and fails (E3). Let $D,U,J$ be as above.

\emph{Suppose that the right end fails \textup{(E1)} or \textup{(E2)}.} Let $m\le4$ be the number of low end labels that occur.

First assume that $D\cup\{J\}$ contains a four-cap that ends at $J$. Pay $J$, $o$ and the $m$ carriers at the right end. By Lemma~\ref{deletion} the start labels $30$ and $31$ do not occur any more, and $00$ does not either. So at most $7$ start labels and $6$ end labels are left, and $Q$ has a transversal with at most $2+m+14=16+m$ points that contains the $m$ carriers and $o$. If $m<4$, it has at most $19$ points. If $m=4$, Lemma~\ref{saveone} gives a transversal with at most $19$ points.

Now assume that there is no such four-cap, and consider $Q^*$. Let $F^*$ be the family of those six-cups of $Q^*$ whose last point is an end in $Q$ or is one of the points $y$ with $U\le y<J$ in $Q$. It contains all six-cups in Lemma~\ref{moving}(iii). Let $e$ be the last point of a member of $F^*$ with a low end label in $Q^*$. The points after $J$ in $Q$ have the same order in $Q^*$, so their cost is at least $13$ in $Q^*$ too, by \eqref{thirteen}. By Lemma~\ref{seven}, applied in $Q^*$, the point $e$ is one of these points. So it is an end in $Q$, and its end label in $Q$ is the same. So at most $m$ low end labels occur in $F^*$, and their carriers are among the $m$ carriers in $Q$. Pay $s_0,s_1,s_2$ and the $m$ carriers. At most $6$ start labels are left, as $30$ does not occur, and at most $6$ end labels. We get a transversal $S^*$ of $F^*$ with at most $3+m+13$ points. Lemma~\ref{moving}(iii) gives a transversal of $Q$ with at most $16+m$ points that contains $o$ and the $m$ carriers, which are not in $D$. As before we get one with at most $19$ points.

\emph{Suppose that the right end passes \textup{(E1)} and \textup{(E2)} and fails \textup{(E3)}.} Let $D',U',J'$ be the corresponding points. So $D'$ is the set of points after $U'$. By \eqref{thirteen} the points before $J'$ have cost at least $13$. So not all of them are in $D$, which has at most $6$ points. This gives $U<J'$, and by reflection $J<U'$. If $J=J'$, then every six-cup that avoids $D\cup D'\cup\{J\}$ lies strictly after $J$ and strictly before $J$, so there is none and $\tau(Q)\le13$. Suppose $J'<J$. Then $U<J'<J$, and $U,J\notin D'$, so $[U,J',J]=-$ by (E3) at the right end. But $[U,J',J]=+$ by Lemma~\ref{allpositive}. So $J<J'$.

Assume first that both $D\cup\{J\}$ and $D'\cup\{J'\}$ contain a four-cap as in Lemma~\ref{deletion}. Pay $J$ and $J'$. At most $8+8$ labels are left, so $\tau(Q)\le2+17=19$.

Next assume that $D\cup\{J\}$ contains no such four-cap and $D'\cup\{J'\}$ does. In $Q^*$ the points from $J'$ on are as in $Q$, and the points before $J'$ are the same as in $Q$, in a different order. So $[i,J',j]=-$ for all $i<J'<j$ outside $D'$ in $Q^*$. A six-cup of $Q^*$ that avoids $D'$ and $J'$ does not straddle $J'$, and it does not lie strictly after $J'$, since it would be a six-cup of $Q$. So Lemma~\ref{deletion}, reflected, applies to $Q^*$: when we pay $J'$, the end labels $30$ and $31$ do not occur in $Q^*$ any more. Pay $J',s_0,s_1,s_2$. At most $6$ start labels and $8$ end labels are left, and we get a transversal of $Q^*$ with at most $4+15=19$ points. By Lemma~\ref{moving}(iii) $\tau(Q)\le19$. The reflected case is the same.

Finally assume that neither set contains such a four-cap. The intervals $\{y:U\le y<J\}$ and $\{y:J'<y\le U'\}$ are disjoint, so the two moves do not interfere. In $Q^*$ the right end still has the properties that were used for the move of $J'$: we have $[i,J',j]=-$ for all $i<J'<j$ outside $D'$, no six-cup that avoids $D'$ lies strictly after $J'$, and $[J',j,z]$ for $J'<j<z$, $j\le U'$, are unchanged and positive by the mirror of Lemma~\ref{allpositive}. A six-cup of $Q^*$ that ends at $U'$ avoids $D'$, does not straddle $J'$, and does not lie strictly after $J'$. So it starts at $J'$. This is what the proof of Lemma~\ref{moving}(ii) uses. Hence we can move $J'$ in $Q^*$ to the place immediately after $U'$. We get a signed order $Q^{**}$ in which the end label $30$ does not occur. If we make the two moves in the other order, we get the same order $Q^{**}$, and we see that the start label $30$ does not occur either. Let $s_0',s_1',s_2'$ be the right-low points $y$ with $g(y)=0,1,2$. Pay $s_0,s_1,s_2,s_0',s_1',s_2'$ in $Q^{**}$. We get a transversal of $Q^{**}$ with at most $6+13=19$ points. Now apply Lemma~\ref{moving}(iii) twice, first at the right end, to get a transversal of $Q^*$ with at most $19$ points that still contains $s_0,s_1,s_2$, since these points are not in $D'$, and then at the left end. So $\tau(Q)\le19$.

All cases contradict \eqref{twentyone}.
\end{proof}

\section{Four-cups near an end}\label{sixth}

Again $Q$ is a view of an admissible system or the reversal of a view, $o$ is its first point and $l$ its last point. We add a fourth test. As before, $k$ is the low point of height $4$.
\begin{itemize}
\item[(E4)] No four-cup lies strictly before $k$.
\end{itemize}

\begin{definition}
An end is \emph{strong} if it passes \textup{(E1)}, \textup{(E2)}, \textup{(E3)} and \textup{(E4)}.
\end{definition}

\begin{lemma}\label{opening}
Let the left end of $Q$ pass \textup{(E1)} and \textup{(E4)}, with low points $s_0<s_1<s_2<s_3<k$.
At most $10$ points come before $k$. At most $6$ points come before $s_3$, and among them there is neither a four-cup nor a four-cap. The points before $s_2$ form a cup with $2$ or $3$ points. So $s_0,s_1$ are the first two points, and $s_2$ is the third or the fourth point. In the second case the third point $w$ satisfies $[s_0,s_1,w]=+$. No right-low point $y$ with $g(y)\le3$ satisfies $y\le k$.
\end{lemma}
\begin{proof}
A five-cap before $k$ would extend to $k$. So there is none, and the number of points before $k$ is at most $\binom53=10$. A four-cap before $s_3$ would extend to $s_3$ and give height $4$. So at most $\binom42=6$ points come before $s_3$. A negative triple before $s_2$ would give $h(s_2)\ge3$. So the points before $s_2$ form a cup, and it has at most three points. The at most $11$ points up to $k$ and a transversal of the points after $k$ meet all six-cups. So the points after $k$ have cost at least $9$, and Lemma~\ref{seven} gives the last claim.
\end{proof}

The purpose of this section is the following statement.

\begin{theorem}\label{strong}
Every view of an admissible system has a strong end.
\end{theorem}

By Proposition~\ref{opposite123} some end passes (E1), (E2) and (E3). Suppose that this end is not strong. By reflection let it be the left end. So it fails (E4). If the theorem is false, the right end is not strong either. So it fails one of the first three tests, or it passes them and fails (E4). These two cases are treated in the last two subsections.

\subsection*{Preparations}
Until the end of the section let the left end pass (E1) and (E2) and fail (E4). Points before $k$ have height at most $3$, since $h(k)=4$. The low points before $k$ are $s_0,s_1,s_2,s_3$. By Lemma~\ref{single} every positive point before $k$ is a start.

\begin{lemma}\label{inherit}
Let $i<j$ and $I(i,j)\ge2$. No six-cup begins with $i,j$. If $i,t,u,\dots$ is a six-cup and $t>j$, then $j,t,u,\dots$ is a six-cup.
\end{lemma}
\begin{proof}
There is $w<i$ with $[w,i,j]=+$. So the first claim follows by nonextension. In the second case $[w,i,t]=-$ by nonextension, and the four signs of $w<i<j<t$ give $[i,j,t]=-$. So $j$ can replace $i$.
\end{proof}
We say that $j$ \emph{inherits} the six-cup from $i$.

\begin{lemma}\label{nofive}
No five-cup lies before $k$. So every end is $\ge k$.
\end{lemma}
\begin{proof}
Let $a,b,c,d,e$ be such a five-cup. The point $d$ is positive. By Lemma~\ref{single} there are two six-cups from $d$ with last points $f<g$ whose other points are $\ge k$. The point $e$ inherits them. By the chord property for the six-cup from $d$ to $f$ and the one from $e$ to $g$, $[d,e,f]=[e,f,g]=+$. So $a,b,c,d,e,f,g$ is a seven-cup, a contradiction. A six-cup that ends before $k$ would contain a five-cup before $k$.
\end{proof}

As (E4) fails, there is a four-cup $\alpha,\beta,x,y$ before $k$. We choose it such that $x$ is as early as possible, and fix it. Then $x$ and $y$ are positive and $I(x,y)\ge3$.

\begin{lemma}\label{before}
\textup{(i)} If $s<t\le x$ and $s$ is positive, then $I(s,t)\le2$ and $D(s,t)>A(s)\ge1$. If $t$ is positive too, then $L(s)\ge L(t)$ does not hold.

\noindent\textup{(ii)} The positive points before $x$ of height at most $2$ have different labels $L$ among $11,21,22$. So there are at most three of them.

\noindent\textup{(iii)} If $s<x$ and $h(s)=3$, then $I(s,j)\ge2$ for all $j$ with $s<j\le x$. In a six-cup that begins with $s$ the second point comes after $x$, and $x$ inherits it.

\noindent\textup{(iv)} Let $e<f$ be the last points of two six-cups that start at $x$ and whose second points come after $y$. Then $\alpha,\beta,x,y,e,f$ is a six-cup and $g(e)>g(f)$. So $g(f)\le2$, and if there are three such last points, the largest one has $g\le1$.

\noindent\textup{(v)} At most one positive point of height $3$ comes before $x$.
\end{lemma}
\begin{proof}
(i) If $I(s,t)\ge3$, there is a four-cup before $k$ whose last two points are $s,t$, and its third point is $s<x$. This contradicts the choice of $x$. Take $w<s$ with $I(w,s)\ge2$ and $D(w,s)=A(s)$. If $[w,s,t]=+$, then $I(s,t)\ge3$. So $[w,s,t]=-$ and $D(s,t)\ge A(s)+1$. The last claim follows from Lemma~\ref{equal}.

(ii) The labels of two such points $s<t$ are different, by (i).

(iii) If $I(s,j)=1$, then all $[w,s,j]$ are negative, and a cap with $h(s)=3$ edges extends to $j$, but $h(j)\le3$. The rest is Lemma~\ref{inherit}.

(iv) The point $y$ inherits both six-cups. The chord property for the one from $x$ to $e$ and for the one from $y$ to $f$ gives $[x,y,e]=[y,e,f]=+$. So $\alpha,\beta,x,y,e,f$ is a six-cup. By nonextension at $f$ a longest cap that begins at $f$ can be extended by $e$, or $g(f)=0$. So $g(e)\ge g(f)+1$. As $e$ is an end, $g(e)\le3$.

(v) Let $u<v<x$ be positive with $h(u)=h(v)=3$. By (iii) $I(u,v)$, $I(u,x)$ and $I(v,x)$ are at least $2$. A six-cup in $\{u,v,x\}\cup\{y':k\le y'<l\}$ that contains a point of $\{u,v,x\}$ contains only one of them, by Lemma~\ref{inherit}, since it would begin with two of them otherwise. If it begins with $u$ or $v$, then $x$ inherits it. So the last points of these six-cups are last points of six-cups that begin with $x$ and have their other points $\ge k$. They meet all these six-cups. By (E2) there are at least four of them, $e_1<e_2<e_3<e_4<l$. By (iv) $3\ge g(e_1)>g(e_2)>g(e_3)>g(e_4)$, so $g(e_4)=0$. But $g(e_4)\ge1$ because $e_4<l$.
\end{proof}

\subsection*{The one-sided argument}
We describe an argument that is used in several situations. The setting is as follows.
\begin{enumerate}
\item[(a)] $\hat Q$ is $Q$, or it is a signed order that arises from $Q$ by a change of the order of points that come after $k$, where the triples keep their orientations. Ranks, labels, starts and ends now refer to $\hat Q$.
\item[(b)] $Z$ is a set of points of $\hat Q$ that contains $s_0,s_1,s_2,s_3$ and no other point before $k$. We call its points the \emph{payments}. $\Gamma\in\{12,13\}$ is a number with $|Z|+\Gamma\le21$, so that a proper transversal, defined below, has at most $21$ points. Only positive labels occur at the six-cups of $\hat Q$ that avoid $Z$. If $\Gamma=12$, the end label $31$ does not occur either. So at most $\Gamma-1$ labels occur.
\end{enumerate}
A transversal of all six-cups of $\hat Q$ with at most $|Z|+\Gamma$ points that contains $Z$ is called \emph{proper}. By Theorem~\ref{family} there are proper transversals.

The points up to $k$ and their order are the same in $\hat Q$ and in $Q$. So (E4) fails with the same $\alpha,\beta,x,y$, and Lemma~\ref{before}(i), (ii), (iii) and (v) remain true: they are statements on points before $k$, except for the last claim in (iii), and that claim and (iv) hold in every signed order by the same proofs. Every end of $\hat Q$ is $\ge k$, since a five-cup before $k$ would be one in $Q$.

We now choose two points $a,b$ and two sets $\Theta,\Sigma$. Go through the positive points $r<x$ of height at most $2$ from left to right. If there is no positive start $b>r$ of $\hat Q$ with $L(b)\le L(r)$, put $r$ into a set $\Theta$ and go on. Otherwise stop, and let $a=r$ and let $b$ be such a start. If we do not stop, let $a=x$ and $b=y$. By Lemma~\ref{before}(ii), $|\Theta|\le3$. Let $\Sigma$ be the set of the positive points of height $3$ before $a$. By Lemma~\ref{before}(v), $|\Sigma|\le1$. The points of $\Theta\cup\Sigma$ come before $a\le x$.

Let $a\neq x$. We have $I(a,b)\ge3$ by Lemma~\ref{equal}. So $b\ge k$, since otherwise there would be a four-cup before $k$ with last points $a,b$, and $a<x$. The height of $x$ is at least $2$, since otherwise $L(x)=11\le L(a)$, against Lemma~\ref{before}(i). As $h(b)\le h(a)\le2$, Lemma~\ref{equal} gives $I(x,b)\ge2$. So $D(x,b)\le A(b)\le A(a)<D(a,x)$, where the last inequality is Lemma~\ref{before}(i). Therefore $[a,x,b]=+$. To summarize,
\begin{equation}\label{ab}
I(a,b)\ge3,\qquad y\le b,\qquad\text{and if $a\ne x$, then $b\ge k$, $h(b)\le2$, $[a,x,b]=+$.}
\end{equation}

\begin{proposition}\label{onesided}
In this setting there is a proper transversal that contains $\Theta$ and omits a point $\le y$.
\end{proposition}
The first omitted point of such a transversal is positive, since the low points before $k$ are payments.

\begin{proof}[Proof of Proposition~\textup{\ref{onesided}}]
Suppose that the proposition is false. So
\begin{equation}\label{star}
\text{every proper transversal that contains $\Theta$ contains all points $\le y$.}
\end{equation}
Let $S$ be a proper transversal with $\Theta\subseteq S$ and $r\le y$ a positive point, $r\notin\Theta$. The private cups of $r$ avoid all other points $\le y$, so they begin with $r$ and their second points come after $y$. If $r$ had no private cup, or if all of them ended at the same point $e$, then we could remove $r$ from $S$ or replace it by $e$. This gives a proper transversal that contains $\Theta$ but not $r$, against \eqref{star}. So
\begin{equation}\label{private}
\begin{minipage}{.86\textwidth}
\emph{for every proper transversal that contains $\Theta$, every positive point $r\le y$ outside $\Theta$ has two private cups with different last points. Private cups of $r$ begin with $r$, and their second points come after $y$.}
\end{minipage}
\end{equation}
Moreover, if $s\in\Sigma$, then $x$ has private cups with three different last points. Otherwise replace $s$ and $x$ in $S$ by the at most two last points of private cups of $x$. A six-cup that avoids the new set contains $s$ or $x$. It does not contain both, since it would begin with $s,x$, and $I(s,x)\ge2$. So it is a private cup of $s$ or of $x$ for $S$. In the first case $x$ inherits it, and the result is a private cup of $x$ with the same last point. So the new set is a proper transversal that contains $\Theta$, against \eqref{star}.

\smallskip\noindent\emph{The families $F$ and $G$.} Let $F$ be the family of six-cups that avoid $Z\cup\Theta$, and $G$ the family of those members of $F$ that avoid $\Sigma$. For $r\in\Theta$ the start label $L(r)$ does not occur in $F$: a start with this label after $r$ would have stopped the procedure, and the positive points before $r$ have other labels, by Lemma~\ref{before}(ii) or because their height is $3$. So
\begin{equation}\label{budget}
N(F)+1\le\Gamma-|\Theta| ,
\end{equation}
and $F$ has a transversal with at most $\Gamma-|\Theta|$ points. Together with $Z\cup\Theta$ it is a proper transversal. By \eqref{star} it contains $\Sigma$. All points before $a$ are in $Z\cup\Theta\cup\Sigma$. By \eqref{private}, $a$, $x$ and $y$ are starts of members of $G$. So $a$ is the first live point of $G$.

A member of $F$ that contains a point $s\in\Sigma$ begins with $s$, since all points before $s$ are in $Z\cup\Theta$. By Lemma~\ref{before}(iii) $x$ inherits it, and we get a member of $G$ with the same last point. So \emph{the same ends occur in $F$ and in $G$. This remains true if we remove from both families all members through some points after $y$.} We call this the \emph{end rule}.

Let $e<f$ be last points of two private cups of $x$, for some proper transversal. Then
\begin{equation}\label{fb}
f\ge b .
\end{equation}
This is clear for $b=y$. Otherwise let $d,e$ be the last two points of the first private cup. By nonextension $[d,e,f]=-$. By Lemma~\ref{before}(iv) $e,f$ are the last two points of a six-cup. If $f<b$, then $[e,f,b]=-$, so $d,e,f,b$ is a cap and $h(b)\ge3$, against \eqref{ab}.

\smallskip\noindent\emph{The steps.} We now pay more points one after another. At each moment, $\Pi$ is the set of points paid in addition to $Z\cup\Theta$, all after $y$. We also denote by $F$ and $G$ the families of those members of the original families that avoid $\Pi$. We make sure that at each moment $F$ has a transversal that gives a proper transversal together with $Z\cup\Theta\cup\Pi$. We say for short that $F$ is \emph{within the budget}. By \eqref{star} and \eqref{private}, applied to such a proper transversal, $a$ is the first live point of $G$, and $x$ and $y$ are starts of members of $G$. From now on every proper transversal that we consider contains $\Theta$. When we speak of private cups, we mean such a proper transversal that also contains $\Pi$. It contains $\Sigma$ and $\Pi$, so the private cups of $a$ and $x$ are members of $G$. Let $p$ be the last live point of $G$.

\emph{Case 1: $G$ has an inner upper point $H$ with members of $G$ strictly on both sides.} (An inner upper point of a family is one of the set of its live points.) By Proposition~\ref{twopos}, $H$ and $5$ further points meet all members of $G$. Suppose that this is within the budget, that is,
\begin{equation}\label{six}
|\Theta|+|\Sigma|+|\Pi|+6\le\Gamma .
\end{equation}
Then we have a proper transversal that contains $H$. A member of $G$ strictly before $H$ ends at a point $\ge k$, so $x<H$. Let $e<f$ be last points of private cups of $x$. These six-cups avoid $H$, so they lie strictly before $H$. Let $s,t$ be the first two points of a member of $G$ strictly after $H$. Then $e,H,s,t$ and $f,H,s,t$ are caps, and $g(e),g(f)\ge3$. This contradicts Lemma~\ref{before}(iv).

\emph{Case 2: $G$ has an inner upper point $H$, and no member of $G$ lies strictly before $H$.} Then all members of $G$ that start at $a$ end at $H$. This contradicts \eqref{private} for $r=a$.

\emph{Case 3: $G$ has an inner upper point $H$, and members of $G$ lie strictly before $H$ but none strictly after $H$.} There are live points after $H$, so a member of $G$ runs from $H$ to a point $v$. Call it the \emph{incident cup}. It is disjoint from all members strictly before $H$. So a transversal of $G$ with $n$ points contains a transversal of the members strictly before $H$ with at most $n-1$ points. We pay $H$, that is, we add $H$ to $\Pi$, and we stay within the budget: a transversal of $F$ within the budget contains $\Sigma$, and the other points meet $G$. After this \emph{$H$-step} the members of $G$ are those strictly before $H$. Each of their last points $e$ satisfies $[e,H,v]=-$, so $g(e)\ge2$. If $\Sigma\ne\emptyset$, then $x$ has private cups with three different last points, and the largest one has $g\le1$ by Lemma~\ref{before}(iv). So $\Sigma=\emptyset$ and $F=G$ after an $H$-step.

\emph{Case 4: $G$ has no inner upper point.} Then $[a,i,p]=+$ for all live points $i$ of $G$ with $a<i<p$. Let $e<f$ be last points of private cups of $x$. We claim that $[a,b,p]=+$ or $b=p$. If $a=x$, then $b=y$ is live and $y<p$. Let $a\neq x$. By \eqref{fb} $b\le f$. If $b<f$, then $[x,b,f]=+$ by the chord property, and with $[a,x,b]=+$ we get $[a,b,f]=+$. If $f<p$, then $[a,f,p]=+$, and the four signs of $a<b<f<p$ give $[a,b,p]=+$. If $b=f$ or $f=p$, the claim is clear. The mixed chord rule gives
\begin{equation}\label{two}
O(b,p)\le2\ \text{ if }b<p,\qquad O(j,p)\le2\ \text{ for live points $j$ of $G$ with }b\le j<p .
\end{equation}

If no $H$-step has been made before, we proceed as follows. We claim that $p$ is the only end in $G$ with the label $R(p)$.

Suppose first that $f=p$. Then a six-cup runs from $x$ to $p$. By the mixed chord rule for $x,y,p$ we have $O(e',p)\le2$ for every end $e'<p$, since $e'\ge k>y$. By Lemma~\ref{equal} no end $e'<p$ has $R(e')=R(p)$.

Now let $f<p$. By \eqref{fb} and \eqref{two} $O(f,p)\le2$. Then
\begin{equation}\label{bone}
B(p)=1 .
\end{equation}
Indeed $B(p)\ge1$ since the label is positive. If $B(p)\ge2$, there are $t,z$ with $O(p,t)\ge2$ and $[p,t,z]=-$. If $[f,p,t]=+$, then $O(f,p)\ge3$. So $f,p,t,z$ is a cap and $g(f)\ge3$, against Lemma~\ref{before}(iv). Suppose that there is an end $e'<p$ in $G$ with $R(e')=R(p)$. Then $O(e',p)\ge3$ by Lemma~\ref{equal}, so $e'<b$ by \eqref{two}. As $e'\ge k>y$, we have $a\ne x$, and $b$ is a start. We have $b\le f<p$. If $[e',b,p]=-$, then $b$ can replace $e'$ in a cup that begins with $e',p$, and $O(b,p)\ge3$, against \eqref{two}. So $[e',b,p]=+$ and $O(e',b)\ge2$. By nonextension at the start $b$, $W(e',b)\ge2$. So $B(e')\ge2$, but $B(e')=B(p)=1$. This proves the claim.

By the end rule $R(p)$ occurs in $F$ only at $p$. We pay $p$. Then $N(F)$ drops by at least $1$, and $F$ is still within the budget, by \eqref{budget} and Theorem~\ref{family}. We call this a \emph{chord step}. For the new proper transversal, which contains $p$, the private cups of $x$ are members of the old $G$ that avoid $p$. So their last points $e<f$ satisfy $f<p$, and $B(p)=1$ by \eqref{bone}. So $R(p)\in\{11,21,31\}$, and different chord steps remove different labels. Moreover $\Sigma=\emptyset$. Otherwise there are three such last points, and the largest one, which we call $f$, has $g(f)\le1$. Take a cup $p,t,z$, which exists since $B(p)=1$. If $[f,p,t]=-$, then $g(f)\ge2$. If $[f,p,t]=+$, then $O(f,p)\ge3$, against \eqref{two}. Both are impossible.

\smallskip\noindent\emph{The budget.} All numbers in this argument are bounds for the number of points that we may still choose. We never claim that a family has exactly this cost. As long as no $H$-step has been made, there are at most $\Gamma-10$ chord steps, since the end label $31$ is missing if $\Gamma=12$. If $\Sigma\neq\emptyset$, there has been no chord step. So before the first $H$-step $|\Theta|+|\Sigma|+|\Pi|$ is at most $3+1+0$ or at most $3+0+(\Gamma-10)$. Both are at most $\Gamma-7$, and \eqref{six} holds. After the first $H$-step, and before anything else is paid, $|\Theta|+|\Sigma|+|\Pi|\le3+(\Gamma-10)+1=\Gamma-6$, and \eqref{six} still holds.

So Cases 1 and 2 are impossible in these two situations. As $G$ always has members, Case 3 or Case 4 occurs, and after finitely many chord steps there has to be an $H$-step. After the first $H$-step, Case 3 or Case 4 occurs again. We show that both lead to a contradiction.

\smallskip\noindent\emph{Two $H$-steps.} Let the first $H$-step pay $H_1$ with the incident cup $H_1,r_1,r_2,r_3,r_4,r_5$ and the next one $H_2$ with the incident cup $H_2,q_1,q_2,q_3,q_4,q_5$. Let $x,a_1,b_1,c_1,d_1,e$ be a private cup of $x$ after the second step and $f>e$ the last point of another one. Then
\[
x<y<a_1<b_1<c_1<d_1<e<f<H_2<q_1<\dots<q_5<H_1<r_1<\dots<r_5 .
\]
When $H_1$ was paid, all these points except $y$ were live, or equal to $H_1$. So $[i,H_1,r_j]=-$ for all other points $i<H_1$ in the list except $y$. In the same way $[i,H_2,q_j]=-$ for $i\in\{x,a_1,\dots,e,f\}$.
\begin{itemize}
\item $[H_2,r_1,r_2]=-$. Otherwise $H_2,r_1,\dots,r_5$ is a six-cup, but $[H_2,H_1,r_5]=-$.
\item $[f,H_2,r_1]=+$. Otherwise $f,H_2,r_1,r_2$ is a cap and $g(f)\ge3$.
\item $[e,f,H_2]=-$. Otherwise $x,y,e,f,H_2,r_1$ is a six-cup, by Lemma~\ref{before}(iv) and the last item. But $[x,H_1,r_1]=-$.
\item $[H_2,q_4,r_1]=+$. Otherwise $f,H_2,q_4,r_1$ is a cap and $g(f)\ge3$.
\item $[q_4,r_1,r_2]=-$. Otherwise $H_2,q_4,r_1,\dots,r_5$ is a seven-cup.
\item $[q_3,q_4,r_1]=-$. Otherwise $H_2,q_1,q_2,q_3,q_4,r_1$ is a six-cup, but $[H_2,H_1,r_1]=-$.
\item $[c_1,d_1,q_3]=-$. Otherwise $x,a_1,b_1,c_1,d_1,q_3$ is a six-cup, but $[x,H_2,q_3]=-$.
\item $[d_1,q_3,q_4]=+$. Otherwise $c_1,d_1,q_3,q_4,r_1,r_2$ is a six-cap.
\end{itemize}
So $d_1,q_3,q_4,q_5$ is a four-cup. On the other hand $[d_1,e,f]=-$ by nonextension, $[e,f,H_2]=-$ and $[f,H_2,q_5]=-$, so $d_1,e,f,H_2,q_5$ is a five-cap. This contradicts (S2).

\smallskip\noindent\emph{An $H$-step and then Case 4.} Let $H$ be the point that was paid in the $H$-step, let the incident cup be $H,d_1,d_2,d_3,d_4,v$, and suppose that $G$, which now consists of six-cups strictly before $H$, has no inner upper point. So $\Sigma=\emptyset$, $[a,i,p]=+$ for the live points between $a$ and $p$, and \eqref{two} holds. We claim: \emph{if a proper transversal contains $Z\cup\Theta\cup\Pi$ and $e<f$ are last points of private cups of $x$, then $f=p$.} (Here $\Pi$ contains $H$. The transversal may contain more points, also $p$.) Suppose $f<p$. If $[p,d_1,d_2]=+$, then $p,d_1,\dots,d_4,v$ is a six-cup, but $[p,H,v]=-$. So $[p,d_1,d_2]=-$. If $[f,p,d_1]=-$, then $f,p,d_1,d_2$ is a cap and $g(f)\ge3$. So $[f,p,d_1]=+$. Also $[a,f,p]=+$. There is a four-cup with last points $a,f$. For $a=x$ take $\alpha,\beta,x,f$. For $a\ne x$ there is a four-cup with last points $a,b$, by \eqref{ab}, and if $b\neq f$ then $[a,b,f]=+$, as shown in Case 4, so that $f$ can replace $b$. If $w_1$ is the first point of this four-cup, we get a six-cup from $w_1$ to $d_1$ with last points $a,f,p,d_1$. But $[w_1,H,d_1]=-$ by nonextension, since $H,d_1$ are the first two points of a six-cup. (The point $w_1$ need not be live.) This contradicts the chord property and proves the claim.

By \eqref{private} there is such a transversal, so a six-cup runs from $x$ to $p$. By the mixed chord rule
\begin{equation}\label{alltwo}
O(e',p)\le2\qquad\text{for all ends $e'<p$ of $\hat Q$,}
\end{equation}
as $e'>y$. So $R(p)$ occurs in $G$ only at $p$.

\emph{No chord step was made before the $H$-step.} Then the ends in $G$ have $g\ge2$, as we saw in Case 3, so the end label $11$ does not occur in $G$, and $R(p)\neq11$. If we pay $p$, the remaining family has at most $\Gamma-1-|\Theta|-2$ labels. So $\Theta\cup\{H,p\}$ and at most $\Gamma-|\Theta|-2$ further points meet all six-cups that avoid $Z$. We get a proper transversal that contains $Z\cup\Theta\cup\{H,p\}$. By the claim $x$ has a private cup that ends at $p$, but $p$ is in the transversal. This is a contradiction.

\emph{A chord step was made before.} Let $p_1$ be a point that was paid in one. Then $p_1$ was the last live point of $G$ at that moment, and $H$ and $v$ were live or $v=p_1$. So $H<v\le p_1$. Since $b\le f=p<H$ we have $O(H,p_1)\le2$ by \eqref{two} at that moment. Take a cup $p_1,r_1,r_2$. Then
\begin{itemize}
\item $[H,p_1,r_1]=-$, since otherwise $O(H,p_1)\ge3$.
\item $[p,H,p_1]=+$, since otherwise $p,H,p_1,r_1$ is a cap, but $g(p)=g(f)\le2$. So $O(p,H)\ge2$.
\item $[w,p,H]=-$ for all ends $w<p$, since otherwise $O(w,p)\ge3$, against \eqref{alltwo}.
\end{itemize}
Let $z,w$ be the last two points of a member of $G$ with $w<p$. By nonextension $[z,w,p]=-$. Since $[p,H,d_3]=[p,H,v]=-$, the five points $z,w,p,H,d_3$ form a cap, and so do $z,w,p,H,v$.
\begin{itemize}
\item $[z,d_3,d_4]=-$, since otherwise the four-cup $z,d_3,d_4,v$ and the second cap violate (S2).
\item $[d_3,d_4,r_1]=-$, since otherwise $H,d_1,d_2,d_3,d_4,r_1$ is a six-cup, but $[H,p_1,r_1]=-$.
\end{itemize}
Let $E$ be the set of all these points $z$. Let $i<z$ be in $E$. If $[i,z,d_3]=-$, then $i,z,d_3,d_4,r_1$ is a five-cap. If a five-cap begins with $i,z$, then $[h',i,z]=+$ for all $h'<i$, as there is no six-cap. So a five-cup that ends at $i$ can be extended by $z$, and $z$ is an end. But $z$ is the first point of the five-cap $z,w,p,H,d_3$, a contradiction. So
\begin{equation}\label{izd}
[i,z,d_3]=+\quad\text{for $i<z$ in $E$, and no five-cap begins with two points of $E$.}
\end{equation}
If $i<j<z$ are in $E$ and $[i,j,z]=+$, then $i,j,z,d_3$ is a four-cup. It has the same ends as a five-cap $i,w,p,H,d_3$, against (S2). So all triples in $E$ are negative, and by \eqref{izd} $|E|\le4$. The set $E\cup\{p\}$ meets all members of $G$. It has at most $5$ points, and $|\Theta|+|\Pi|+5\le\Gamma-1$. So we get a proper transversal that contains $Z\cup\Theta\cup\Pi$ and $p$, and we have the same contradiction as before.
\end{proof}

\subsection*{The right end fails \textup{(E1)}, \textup{(E2)} or \textup{(E3)}}
\begin{lemma}\label{caseone}
Let the left end of $Q$ pass \textup{(E1)}, \textup{(E2)} and fail \textup{(E4)}. Then the right end passes \textup{(E1)}, \textup{(E2)} and \textup{(E3)}.
\end{lemma}
\begin{proof}
Suppose not. We apply Proposition~\ref{onesided} and clean up at the first omitted point. This removes a point before $y$ other than $o$, and $y<k$. So no payment at the right end is removed. In each case we show that $\tau(Q)\le19$.

\emph{The right end fails \textup{(E1)} or \textup{(E2)}.} Let $\hat Q=Q$, let $Z$ consist of $s_0,\dots,s_3$ and the $m\le4$ carriers of low end labels that occur, and let $\Gamma=13$. These carriers are ends, so they are $\ge k$ by Lemma~\ref{nofive}. We get a transversal with at most $4+m+13-1=16+m$ points that contains $o$ and these carriers. If $m=4$, Lemma~\ref{saveone} saves one more.

If the right end passes (E1) and (E2) and fails (E3), let $D',U',J'$ be the points in the reflected condition (E3), and let $s_0',s_1',s_2'$ be the right-low points $y$ with $g(y)=0,1,2$. They lie in $D'$. By the reflection of \eqref{thirteen} there is a six-cup strictly before $J'$, and it ends at a point $\ge k$. So $k<J'$.

\emph{There is a four-cap as in the reflection of Lemma~\textup{\ref{deletion}}.} Let $\hat Q=Q$, $\Gamma=12$, and let $Z$ consist of $s_0,\dots,s_3$, $J'$ and $s_0',s_1',s_2'$. The end labels $30$ and $31$ do not occur at the six-cups that avoid $J'$. We get a transversal of $Q$ with at most $8+12-1=19$ points.

\emph{There is no such four-cap.} Let $\hat Q$ be the order that arises from $Q$ when $J'$ is moved to the place immediately after $U'$, as in the reflection of Lemma~\ref{moving}. Let $\Gamma=13$ and let $Z$ consist of $s_0,\dots,s_3$ and $s_0',s_1',s_2'$. The end label $30$ does not occur in $\hat Q$, so $Z$ has the required properties. We get a transversal of $\hat Q$ with at most $7+13-1=19$ points that contains $s_0',s_1',s_2'$. By the reflection of Lemma~\ref{moving}(iii) $\tau(Q)\le19$.
\end{proof}

\subsection*{Both ends fail \textup{(E4)}}
\begin{lemma}\label{casetwo}
If both ends of $Q$ pass \textup{(E1)} and \textup{(E2)}, then one of them passes \textup{(E4)}.
\end{lemma}
\begin{proof}
Suppose that both fail (E4). We use the notation above at the left end, and the same letters with a prime for the points that we get by the same choices in $\rev Q$ at the right end. The points $k$ and $k'$ are among the first and the last $22$ points of $Q$. So $x<y<k<k'<y'<x'$. By Lemma~\ref{nofive} all ends are $\ge k$ and all starts are $\le k'$.

Let $Z$ be the set of the eight carriers of low labels. They all occur by (E1), and the ones at the right end are $\ge k$. We are in the setting of the one-sided argument on both sides, with $\hat Q=Q$ and $\Gamma=13$. We choose $a,b,\Theta,\Sigma$ at the left end and $a',b',\Theta',\Sigma'$ at the right end. If $b\ne y$, then $b$ is a start, and if $b'\ne y'$, then $b'$ is an end. So
\begin{equation}\label{bbprime}
a\le x<y\le b<y'<x'\le a',\qquad y<b'\le y'.
\end{equation}
In particular $\Theta\cup\Sigma$ consists of points before $x$ and $\Theta'\cup\Sigma'$ of points after $x'$.

Let $F$ be the family of six-cups that avoid $Z\cup\Theta\cup\Theta'$, and $G$ the family of those that avoid $\Sigma\cup\Sigma'$ too. As in \eqref{budget}, the labels of the points of $\Theta$ and $\Theta'$ do not occur in $F$. So $F$ has a transversal with at most $13-|\Theta|-|\Theta'|$ points, and there is a transversal of $Q$ with at most $21$ points that contains $Z\cup\Theta\cup\Theta'$.

If a transversal of $Q$ with at most $21$ points contains $Z$ and omits a point $\le y$ and a point $\ge y'$, then the first omitted point is positive and the last one is right-positive. We clean up at both ends. The two hits that are removed are different, and the second step is possible after the first one, since the last omitted point has not changed. So $\tau(Q)\le19$. It is therefore enough to find such a transversal. We call it a \emph{double omission}.

\smallskip\noindent\emph{Rebasing.} There is no six-cup from $x$ to $x'$. Otherwise the mixed chord rule for $x<y<x'$ gives $O(y',x')\le2$, but $O(y',x')\ge3$ is the reflection of $I(x,y)\ge3$. A member of $F$ that starts at one of $a,x,y$ avoids $\Sigma$, as is clear for $a$, and for $x$ and $y$ because the points of $\Sigma$ come before $a\le x$. If it contains a point of $\Sigma'$, this is its last point, and by the reflection of Lemma~\ref{before}(iii) we can replace this last point by $x'$ and get a member of $G$ with the same start. For the start $x$ this is impossible. So \emph{all members of $F$ that start at $x$ are in $G$}.

\smallskip\noindent\emph{Obstructions.} Let $E(r)$ be the set of the last points of those members of $F$ that start at $r$ and have their second point after $y$. We claim that there is a double omission if one of the following holds.
\begin{enumerate}
\item[(O1)] For some $r\in\{a,x,y\}$ the set $E(r)$ has at most one element, and it is $<y'$.
\item[(O2)] $\Sigma=\{s\}$, and $E(x)$ has at most two elements, all of them $<y'$.
\end{enumerate}
The same is then true for the reflected statements. To prove the claim, apply the reflection of Proposition~\ref{onesided}. There is a transversal $S$ of $Q$ with at most $21$ points that contains $Z\cup\Theta'$ and omits a point $\ge y'$. If $S$ omits a point $\le y$, we are done. Otherwise $S$ contains all points $\le y$, in particular $\Theta$. The points $r$ in (O1) and $s,x$ in (O2) are not in $Z\cup\Theta$. In (O1) replace $r$ by the element of $E(r)$, if there is one. In (O2) replace $s$ and $x$ by the elements of $E(x)$. The new set omits a point $\le y$, and it still omits a point $\ge y'$. It is a transversal. Indeed, let a six-cup avoid it. In (O1) it is a private cup of $r$ for $S$. It starts at $r$, its second point comes after $y$, and it avoids $Z\cup\Theta\cup\Theta'$. So its last point is in $E(r)$, a contradiction. In (O2) it contains $s$ or $x$, but not both. It starts at this point and its second point comes after $y$. If it starts at $s$, then $x$ inherits it. In both cases its last point is in $E(x)$, a contradiction.

\smallskip
If $a$, $x$ or $y$ is not live for $G$, no member of $G$ starts there. By the paragraph on rebasing no member of $F$ starts there either, so (O1) holds. The same is true at the right end. So we may assume that $a,x,y,y',x',a'$ are live for $G$. All points before $a$ are in $Z\cup\Theta\cup\Sigma$. So $a$ is the first and, by reflection, $a'$ is the last live point of $G$.

\smallskip\noindent\emph{$G$ has an inner upper point $H$.} Suppose first that members of $G$ lie strictly on both sides of $H$. A member strictly before $H$ ends at a point $\ge k$, and one strictly after $H$ starts at a point $\le k'$. So $y<H<y'$. A member of $G$ that starts at $x$ ends at or before $H$. If it ends at $e<H$, then $g(e)\ge3$, since $e,H,s,t$ is a cap for the first two points $s,t$ of a member strictly after $H$. By Lemma~\ref{before}(iv) $E(x)$ contains at most one point before $H$. If $\Sigma\neq\emptyset$, this is (O2). If $\Sigma'\ne\emptyset$, the reflection of (O2) holds. Let $\Sigma=\Sigma'=\emptyset$, so $F=G$. By Proposition~\ref{twopos} we get a transversal $S$ of $Q$ with at most $8+|\Theta|+|\Theta'|+1+5\le20$ points that contains $Z\cup\Theta\cup\Theta'\cup\{H\}$. By \eqref{twentyone} it has $20=\tau(Q)$ points, so its first omitted point is low, and it contains all points before $k$. The point $x$ has two private cups with different last points $e<f$. Otherwise we could replace $x$ by one point and clean up. Private cups of $x$ start at $x$ and their second points come after $y$, and they are members of $F$ that avoid $H$. So $e,f<H$ are in $E(x)$, a contradiction.

If no member of $G$ lies strictly before or strictly after $H$, then $Z\cup\Theta\cup\Theta'\cup\Sigma\cup\Sigma'\cup\{H\}$ meets all six-cups, and $\tau(Q)\le8+6+2+1=17$.

By reflection it remains to consider the case that members of $G$ lie strictly after $H$ but none strictly before $H$. As before $H<y'$. The members of $G$ that start at $a$ end at $H$. A member of $F$ that starts at $a$ and is not in $G$ contains a point of $\Sigma'$, and by rebasing we get a member of $G$ from $a$ to $x'>H$, a contradiction. So $E(a)\subseteq\{H\}$, and (O1) holds.

\smallskip\noindent\emph{$G$ has no inner upper point.} Then $[a,i,a']=+$ for all live points $i$ of $G$ with $a<i<a'$. By the argument for \eqref{fb}, which uses only that the two six-cups start at $x$ and have their second points after $y$, any two points $e<f$ of $E(x)$ satisfy $f\ge b$. If all points of $E(x)$ are before $b$, there is at most one, and since $b<y'$ we have (O1). So let $f\in E(x)$ with $f\ge b$. The point $f$ is live for $G$. As in Case 4 of the proof of Proposition~\ref{onesided} we get $[a,b,a']=+$. (We have $b<y'<a'$.) By reflection $[a,b',a']=+$. Since $I(a,b)\ge3$, the mixed chord rule gives $O(j,a')\le2$ for all $j$ with $b\le j<a'$ and $[a,j,a']=+$. On the other hand $O(b',a')\ge3$ is the reflection of $I(a,b)\ge3$. So $b'<b$, and
\[
y<b'<b<y' .
\]
Hence $b$ is a start and $b'$ is an end. If $[b',b,a']=-$, then $b$ can replace $b'$ in a cup that begins with $b',a'$, and $O(b,a')\ge3$, a contradiction. So $[b',b,a']=+$ and $O(b',b)\ge2$. By nonextension at $b$, $W(b',b)\ge2$. So $B(b')\ge2$. By the choice of $b'$ we have $R(b')\le R(a')$, so $B(a')\ge2$.

No six-cup runs from $x$ to $a'$. Otherwise the mixed chord rule for $x<y<a'$ gives $O(b',a')\le2$, as $y<b'$. Suppose that $E(x)$ has two elements $e<f$. Then $b\le f<a'$ and $O(f,a')\le2$. As $B(a')\ge2$, there are $t,z$ with $O(a',t)\ge2$ and $[a',t,z]=-$. If $[f,a',t]=+$, then $O(f,a')\ge3$. So $f,a',t,z$ is a cap and $g(f)\ge3$, against Lemma~\ref{before}(iv). So $E(x)$ has at most one element $e$. By reflection the corresponding set at the right end, the set $E'(x')$ of the first points of members of $F$ that end at $x'$ and whose last but one point is before $y'$, has at most one element $e'$. Since there is no six-cup from $x$ to $x'$, we have $e\ne x'$ and $e'\neq x$.

Take a transversal $S$ of $Q$ with at most $21$ points that contains $Z\cup\Theta\cup\Theta'$.
\begin{enumerate}
\item If $S$ contains all points $\le y$, replace $x$ by $e$, or remove $x$ if $E(x)=\emptyset$.
\item If the set now contains all points $\ge y'$, replace $x'$ by $e'$, or remove $x'$ if $E'(x')=\emptyset$.
\item If the set now contains all points $\le y$, replace $x$ by $e$, or remove $x$.
\end{enumerate}
As in the proof of the claim on obstructions, we have a transversal after each step. After step (1) a point $\le y$ is omitted. If step (3) is carried out, then step (1) was not, since after step (1) the point $x$ is omitted and step (2) does not insert it. After step (2) a point $\ge y'$ is omitted. If step (2) was carried out, this is $x'$, and step (3) does not insert it. If step (2) was not carried out, step (3) is not carried out either. So in the end a point $\le y$ and a point $\ge y'$ are omitted, and we have a double omission.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{strong}}]
By Proposition~\ref{opposite123} and by reflection we may assume that the left end passes (E1), (E2) and (E3). If it is not strong, it fails (E4). By Lemma~\ref{caseone} the right end passes (E1), (E2) and (E3), and by Lemma~\ref{casetwo} it passes (E4).
\end{proof}

We need the following variant in the next section.
\begin{lemma}\label{single21}
Let $Q$ be a view of an admissible system with $\tau(Q)=21$. Then both ends of $Q$ are strong.
\end{lemma}
\begin{proof}
Suppose that the left end is not strong. We show $\tau(Q)\le20$. If it fails (E1) or (E2), take the transversal $S$ from the first paragraph of the proof of Lemma~\ref{opposite12}. The proof shows that the failure saves one hit. If it passes (E1) and (E2) and fails (E3), let $D,U,J$ be as in Section~\ref{tests}. If $D\cup\{J\}$ contains a four-cap that ends at $J$, pay $J$. Two labels are lost by Lemma~\ref{deletion}, so $\tau(Q)\le1+18+1=20$. Otherwise pay $s_0,s_1,s_2$ in $Q^*$. At most $6+10$ labels are left, so there is a transversal of $Q^*$ with at most $3+17=20$ points that contains $s_0,s_1,s_2$, and $\tau(Q)\le20$ by Lemma~\ref{moving}(iii). If it passes the first three tests and fails (E4), let $\hat Q=Q$, $\Gamma=13$ and let $Z$ be the set of the carriers of low labels that occur. By Proposition~\ref{onesided} there is a transversal with at most $21$ points whose first omitted point is positive, and we clean up.
\end{proof}

\section{No corner has two strong ends}\label{twostrong}

From now on we work in an admissible system. A strong end of $X$ at $B$ is a strong left end of $X$, and a strong end of $V$ at $B$ is a strong left end of $\rev V$, and so on. In this section let $X$ be strong at $B$. The low points of $X$ at this end are
\[
B<b<p<q<H\qquad\text{with heights }0,1,2,3,4 .
\]
Let $W$ be the set of points of $X$ before $q$. By Lemma~\ref{opening}, $3\le|W|\le6$, $W$ contains no four-cup and no four-cap, $b$ is the second point, $p$ is the third or the fourth point, and at most $10$ points come before $H$.

Let $D$ be the longest common beginning of $X$ and $\rev V$, that is, the largest set that consists of the first $|D|$ points of $X$ and also of the first $|D|$ points of $\rev V$, in the same order. It contains $B$. Let $U$ be the next point in $X$ and $J$ the next point in $\rev V$.

\begin{lemma}\label{front}
Suppose that $D$ does not contain all interior names. Then $U$ and $J$ are interior and $U<_XJ$. In $X$ we have $[i,J,j]=-$ for all $i<J<j$ outside $D$, and $[d,j,J]=+$ for $d\in D$ and $U\le j<J$.
\end{lemma}
\begin{proof}
$U$ and $J$ are interior since $C$ is the last point of $X$ and $A$ the last point of $\rev V$. They are different, as $D$ is longest. Every name outside $D\cup\{J,A\}$ comes after $J$ in $\rev V$, so before $J$ in $V$. Let $i<J<j$ be outside $D$ in $X$. By \eqref{readx} $[i,J,C]=-$. This is the first claim for $j=C$. Otherwise $j$ comes before $J$ in $V$, and $[J,j,C]=+$. The four signs of $i<J<j<C$ give $[i,J,j]=-$. Let $d\in D$ and $U\le j<J$. In $V$ the point $j$ is before $J$ and $d$ is after both. So $[j,J,C]=-$ and $[d,j,C]=+$, also for $d=B$. The four signs of $d<j<J<C$ give $[d,j,J]=+$.
\end{proof}

\begin{lemma}\label{early}
Suppose $U\le_Xq$. Then the following holds in $X$.
\begin{enumerate}
\item $H<J$. Every six-cup that avoids $D\cup\{J\}$ ends before $J$. These six-cups have cost at least $19-|D|\ge13$. We have $g(J)=1$.
\item $|D|\ge3$, and $B,b\in D$. If $|D|=3$, then $D$ is a cup. If $|D|\ge4$, then $p\in D$.
\item No right-low point $y$ with $g(y)\le3$ is in $D$.
\end{enumerate}
\end{lemma}
\begin{proof}
We have $D\subseteq W$, so $|D|\le6$. By Lemma~\ref{single} $U$ is the first point of a six-cup whose other points are $\ge H$. It avoids $D$, so by Lemma~\ref{front} it does not straddle $J$. As $U<J$, it ends at or before $J$, and so $H<J$. The set $D\cup\{J\}$ and transversals for the six-cups that avoid $D$ and lie strictly before or strictly after $J$ meet all six-cups. So the cost of these two families is at least $20-|D|-1\ge13$ in total, and by Corollary~\ref{split} exactly one of them is nonempty.

Suppose that no six-cup that avoids $D$ lies strictly before $J$. Then every six-cup in $\{y:U\le y<C\}$ that starts before $H$ ends at $J$. We apply (E2) to $K=\{y:U\le y<H\}$. The set $\{J\}$ meets all the six-cups in question. So $|K|=1$ and its point $U$ is low. As $q\in K$, we have $U=q$. But now $D$ and $J$ are as in (E3), by Lemma~\ref{front}. This contradicts (E3). So there is no six-cup that avoids $D$ and lies strictly after $J$, and the others have cost at least $19-|D|$. Suppose that $[J,u,v]=-$ for some $J<u<v$. Then Proposition~\ref{oneside} with $J$ in place of $H$ shows that the cost of the points outside $D$ before $J$ is at most $6$, a contradiction. So $g(J)\le1$. As $J\neq C$, $g(J)=1$. This proves (1), and (3) follows from (1) and Lemma~\ref{seven}.

Pay $D\cup\{J\}$. All remaining ends $e$ satisfy $e<J$ and $[e,J,C]=-$, so $g(e)\ge2$. So the end labels $00,10,11$ do not occur any more, and neither do the start labels of the low points in $D$. If $n$ labels are lost in total, then $20\le|D|+1+(20-n)+1$, so $n\le|D|+2$. If $|D|=1$, we have $n\ge4$, and if $|D|=2$, then $D=\{B,b\}$ and $n\ge5$. So $|D|\ge3$. If $|D|=3$ and $p\in D$, then $n\ge6$, which is impossible. So for $|D|=3$ the third point is positive, and $D$ is a cup. If $|D|\ge4$, then $p\in D$, since $p$ is the third or the fourth point.
\end{proof}

\subsection*{Saving at the other end}

\begin{lemma}\label{saving}
Suppose that $U\le_Xq$ and that at least two points come after $J$ in $X$. If $X$ has a right-low point $y$ with $g(y)=2$, call it $\eta$. Suppose that $\eta$ does not exist, or that $J<\eta$, or that $J$ is not a start in $X$.

Let $S$ be a transversal of $X$ that contains the low points of $X$ in $D$, the last two points of $X$ and, if it exists, $\eta$. Let $|S|\le21$, and $|S|\le20$ if $\eta$ does not exist. Then $D\not\subseteq S$. So the first omitted point of $S$ is a positive point of $D$. In particular $|S|=21$.
\end{lemma}
\begin{proof}
We have $\eta\ne J$, because $g(J)=1$, and $\eta$ is not one of the last two points, which have $g=0,1$. Suppose $D\subseteq S$. By Lemma~\ref{early}(1) every six-cup that avoids $D$ and contains a point after $J$ contains $J$.
\begin{itemize}
\item If $J<\eta$, remove $\eta$ and the last two points and add $J$. We get a transversal with at most $19$ points.
\item If $\eta<J$ and $J$ is not a start, remove the last two points. If a six-cup avoids the new set, it avoids $D$ and contains one of these two points. So it contains $J$. It does not start at $J$ and does not straddle $J$, a contradiction. So we have a transversal with at most $19$ points.
\item If $\eta$ does not exist, remove the last two points and add $J$. We get a transversal with at most $19$ points.
\end{itemize}
All this is impossible. So the first omitted point is in $D$. It is not low, since the low points in $D$ are in $S$. If $|S|\le20$, we clean up and get a transversal with $19$ points, a contradiction.
\end{proof}

\begin{lemma}\label{bothstrong}
Under the assumptions of the first paragraph of Lemma~\textup{\ref{saving}}, $X$ is strong at $C$ too, and $\eta$ exists.
\end{lemma}
\begin{proof}
Call the right-low points $y$ of $X$ with $g(y)\le3$ the \emph{right carriers}. The last two points of $X$ and $\eta$, if it exists, are among them. None is in $D$, by Lemma~\ref{early}(3).

\emph{$\eta$ exists.} Otherwise pay $B,b,p,q$ and the at most three right carriers. At most $12$ labels are left, and we get a transversal with at most $7+13=20$ points, against Lemma~\ref{saving}.

\emph{All four low end labels occur.} Suppose that one of them does not occur. Pay $B,b,p,q$ and the right carriers, except the carrier of one label that does not occur, if it has a carrier. These are at most $7$ points, and at most $12$ labels are left. We get a transversal $S$ with at most $20$ points. If $D\not\subseteq S$, the first omitted point is a positive point of $D$, and we clean up. Let $D\subseteq S$. If $J<\eta$, then at least two of the three points $\eta$ and the last two points of $X$ are in $S$. Replace those that are in $S$ by $J$. If $\eta<J$, then at least one of the last two points is in $S$, and we remove those that are in $S$. As in the proof of Lemma~\ref{saving} we get a transversal with at most $19$ points. All this is impossible.

\emph{\textup{(E1)} and \textup{(E2)} at $C$.} Pay the eight carriers. We get a transversal $S$ with at most $21$ points. By Lemma~\ref{saving} its first omitted point is a positive point of $D$. We clean up. This removes a point of $D$ other than $B$, and at most $20$ points are left. The right carriers are still in $S$, and so is $B$. If (E1) or (E2) fails at $C$, Lemma~\ref{saveone} gives a transversal with at most $19$ points, a contradiction.

\emph{\textup{(E3)} at $C$.} Suppose that it fails, and let $D',U',J'$ be the points in the reflected condition. By the reflection of \eqref{thirteen} the points before $J'$ have cost at least $13$. So $D$ and the first points up to $q$, which are at most $7$ points, are before $J'$. Let $n_0\in\{2,3\}$ be the number of low points of $X$ in $D$, see Lemma~\ref{early}(2).

If $D'\cup\{J'\}$ contains a four-cap that begins at $J'$, pay $J'$, the $n_0$ low points in $D$ and the right carriers with $g=0,1,2$. By Lemma~\ref{deletion} the end labels $30$ and $31$ are lost too. At most $10-n_0$ start labels and $5$ end labels are left. We get a transversal with at most $1+n_0+3+(10-n_0)+5+1=20$ points, against Lemma~\ref{saving}.

Otherwise let $X^*$ be the order that arises from $X$ when $J'$ is moved to the place immediately after $U'$. The start labels of the points in $D$ are the same as in $X$. Pay the $n_0$ low points in $D$ and the right carriers with $g=0,1,2$. The end label $30$ does not occur. We get a transversal $S^*$ of $X^*$ with at most $n_0+3+(10-n_0)+6+1=20$ points. If $D'\subseteq S^*$, then $S^*$ is a transversal of $X$, as in the proof of Lemma~\ref{moving}(iii). This contradicts Lemma~\ref{saving}. So $S^*\cup\{J'\}$ is a transversal of $X$ with at most $21$ points, and its last omitted point is a right-positive point of $D'$. By Lemma~\ref{saving} its first omitted point is a positive point of $D$. We clean up at both ends and get a transversal with at most $19$ points, a contradiction.

\emph{\textup{(E4)} at $C$.} Suppose that it fails. We use Proposition~\ref{onesided} at the right end, with $\hat Q=X$, $\Gamma=13$ and the eight carriers as payments. They occur, since both ends pass (E1). We get a transversal with at most $21$ points that contains the payments and whose last omitted point is right-positive and comes after the point $k'$, the right-low point with $g(k')=4$. By Lemma~\ref{saving} its first omitted point is a positive point of $D$. We clean up at both ends and have the same contradiction. (By (E1) at $C$, $k'$ is among the last $22$ points of $X$, and $|D|\le6$.)
\end{proof}

\begin{theorem}\label{cyclic}
No corner is a strong end of both views that end there. Every view has exactly one strong end, and the strong ends of $X,V,T$ are at $B,A,C$ or at $C,B,A$, respectively.
\end{theorem}
\begin{proof}
Suppose that $X$ and $\rev V$ are both strong at $B$. Let $\tilde q$ and $\tilde H$ be the low points of heights $3$ and $4$ in $\rev V$. We claim that $q,\tilde q\notin D$. Otherwise one of them, the first one in $D$, is the last point of a four-cap in its view that lies in $D$. By \eqref{opposite} these four points are a four-cup in the other view. If the first one is $q$, then $\tilde q$ is $q$ or a later point of $\rev V$, so the four-cup lies strictly before $\tilde H$ in $\rev V$, against (E4). For $\tilde q$ we argue in the same way in $X$.

So $U\le_Xq$, and $J\le\tilde q$ in $\rev V$. Lemma~\ref{early} applies to $X$, and it applies to $\rev V$ with the points $J$ and $U$ in exchanged roles. If $|D|=3$, then $D$ is a cup in both views, against \eqref{opposite}. So $4\le|D|\le6$, and $D$ contains the low points of heights $0,1,2$ of both views.

\emph{The view $\rev V$ satisfies the assumptions of the first paragraph of Lemma~\textup{\ref{saving}}}, with $U$ in place of $J$. First, $U<_XH$ and $H$ is low, so $[B,U,H]_X=-$. The four signs of $B<U<H<C$ and $[B,H,C]=+$ give $[U,H,C]=+$. So $H$ is before $U$ in $V$ and after $U$ in $\rev V$. The last point $A$ of $\rev V$ is after $U$ as well.

Let $\eta$ be the right-low point of $\rev V$ with $g=2$, and suppose that it exists and comes before $U$ in $\rev V$. All triples of $\rev V$ after $\eta$ are positive, since a negative triple together with $\eta$ would be a four-cap that begins with $\eta$. So the points of $\rev V$ from $U$ on form a cup. For interior $i<j$ among them $[i,j,A]_{\rev V}=+$, that is $[A,j,i]_V=+$, and so $i<_Xj$ by \eqref{readv}. So these interior points have the same order in $X$ and in $\rev V$. If $U\neq q$, then $U<_Xq$, and as for $H$ we get that $q$ comes after $U$ in $\rev V$. In the same way $[B,q,H]_X=-$ shows that $H$ comes after $q$ in $\rev V$. Suppose that an interior point $y$ comes after $H$ in $\rev V$. Then $q<H<y$ in both orders. In $\rev V$ the triple is positive, as it comes after $\eta$. In $X$ it is positive too, since $q,H$ are the last points of a five-cap. This contradicts \eqref{opposite}. So $H$ is the last interior point of $\rev V$.

Let $i\ne H$ be an interior point of $\rev V$ that is not before $U$. Then $U\le_Xi<_XH$. Consider a six-cup of $X$ that begins with $i,t$ and whose points other than $i$ are in $\{y:H\le y<C\}$. By nonextension $[B,i,t]_X=-$, and as above $t$ comes after $i$ in $\rev V$. So $t$ is one of the interior points above, and $t\le_XH$. So $t=H$. All these six-cups contain $H$, and by Lemma~\ref{single} $i$ is not positive. The only low point $i$ of $X$ with $U\le i<H$ is $q$, since $p\in D$. So $i=q$. For $i=U$ we get $U=q$, and $\rev V$ ends with $U,H,A$. In particular $U$ is not a start in $\rev V$. This proves the claim.

By reflection $X$ satisfies these assumptions as well, with $J$. So by Lemma~\ref{bothstrong} $X$ is strong at $C$ and $\rev V$ is strong at $A$. The view $T$ has a strong end, which is $A$ or $C$. The reflection that exchanges $A$ and $C$ exchanges the views $X$ and $\rev V$. So we may assume that $T$ is strong at $A$.

Now both views at the corner $A$ are strong there, $V$ and $\rev T$. Let $D_A$ be their longest common beginning. The claim that we have proved for the view $\rev V$ at $B$ holds, by rotation and reflection, for $V$ at $A$. So Lemma~\ref{saving} can be applied to $V$ at both ends, with $D$ at the end $B$ and with $D_A$ at the end $A$. By Lemma~\ref{bothstrong} all eight low labels occur in $V$. Pay their carriers. We get a transversal of $V$ with at most $21$ points. By Lemma~\ref{saving} it omits a positive point of $D$ at the end $B$ and a positive point of $D_A$ at the end $A$. We clean up at both ends, and $\tau(V)\le19$, a contradiction.

So no corner is a strong end of two views. By Theorem~\ref{strong} each of the three views has a strong end. These are at different corners, so each view has exactly one. If the one of $X$ is $B$, then the one of $V$ is $A$ and the one of $T$ is $C$. If the one of $X$ is $C$, then the one of $T$ is $A$ and the one of $V$ is $B$.
\end{proof}

\begin{corollary}\label{exactly}
$\tau(X)=\tau(V)=\tau(T)=20$ in every admissible system.
\end{corollary}
\begin{proof}
By Lemma~\ref{views} the only other value is $21$. Lemma~\ref{single21} and Theorem~\ref{cyclic} exclude it.
\end{proof}

By reflection we may assume, for a given admissible system, that $X$ is strong at $B$, $V$ at $A$ and $T$ at $C$. We say that the system is \emph{oriented} in this way. We do so from now on.

\subsection*{Notation}
In an oriented system the low points at the strong ends, with heights $0,1,2,3,4$, are called
\[
\begin{array}{ll}
\text{in $X$:}& B,\ b,\ p,\ q,\ H,\\
\text{in $V$:}& A,\ b_A,\ p_A,\ q_A,\ H_A,\\
\text{in $T$:}& C,\ b_C,\ p_C,\ q_C,\ H_C .
\end{array}
\]
Let $W$, $W_A$, $W_C$ be the sets of points before $q$ in $X$, before $q_A$ in $V$ and before $q_C$ in $T$. Under rotation $X\to V\to T\to X$ the names without index go to those with index $A$, these go to those with index $C$, and these go to those without index.

\section{The fifth low point in the next view}\label{pivot}

We study where $H$ lies in the view $V$. Recall that $X$ and $\rev V$ begin at $B$.

\begin{lemma}\label{upper}
In $\rev V$ all points of $\{y:q\le_Xy<_XH\}$ come before $H$. If $i<H<j$ in $\rev V$ and $i,j\notin W\cup\{A\}$, then $[i,H,j]_{\rev V}=-$.
\end{lemma}
\begin{proof}
In $X$ the points $q,H$ are the last points of a five-cap. So $[q,H,z]_X=+$ for all $z>H$. If $q<i<H$, then $[q,i,H]=-$ since $H$ is low, and the four signs of $q<i<H<z$ give $[i,H,z]=+$. With $z=C$ we get $H<_Vi$ for $q\le_Xi<_XH$, by \eqref{readx}. This is the first claim.

Let $i,j$ be as in the second claim. By the first claim $H<_Xj$, and $j<_VH$ gives $[H,j,C]_X=+$. If $i<_XH$, then $q\le_Xi$, and $\chi(i,H,j)=+$ as we have seen. Let $H<_Xi$. Then $[H,i,C]_X=-$ because $H<_Vi$. If $i<_Xj$, the four signs of $H<i<j<C$ have $-$ in the second and $+$ in the third place, so $\chi(H,i,j)=-$. If $j<_Xi$, the four signs of $H<j<i<C$ have $+$ in the second and $-$ in the third place, so $\chi(H,j,i)=+$. In all cases $\chi(i,H,j)=+$. In $V$ the order is $j,H,i$, so the sign there is $\chi(j,H,i)=-$.
\end{proof}

The six-cups of $V$ that avoid $W\cup\{A\}$ lie strictly before $H$ or strictly after $H$ in $V$, or they contain $H$. The set $W\cup\{A,H\}$ has at most $8$ points. So the two families of six-cups that avoid it and lie strictly on one side of $H$ have cost at least $12$ in total. By Corollary~\ref{split} exactly one of them is nonempty, and its cost is at least $12$.

\begin{definition}
The corner $B$ has \emph{type} L if the six-cups of $V$ that avoid $W\cup\{A,H\}$ lie strictly after $H$ in $V$, and \emph{type} R if they lie strictly before $H$ in $V$. The types of $A$ and $C$ are defined by rotation. So the type of $A$ concerns $H_A$ in the view $T$, and the type of $C$ concerns $H_C$ in the view $X$.
\end{definition}

We say that the corner $B$ is \emph{regular} if $W\cup\{q\}$ is a common beginning of $X$ and $\rev V$, and define this for $A$ and $C$ by rotation. In the next section we show that all corners are regular.

\begin{lemma}\label{types}
Let $B$ be regular.

\noindent\textup{(i)} If $B$ has type \textup{L}, then $h_V(H)=1$, that is, $[i,j,H]_V=+$ for all $i<j<H$ in $V$.

\noindent\textup{(ii)} If $B$ has type \textup{R}, then $g_V(H)=1$, that is, $[H,i,j]_V=+$ for all $H<i<j$ in $V$. In this case the points strictly between $A$ and $H$ in $V$ have cost at least $12$.

\noindent\textup{(iii)} In both cases $[s,H,j]_V=-$ for all $s,j$ with $A<s<H<j\le q$ in $V$.
\end{lemma}
\begin{proof}
Since $B$ is regular, $V$ ends with the points of $W\cup\{q\}$ in the reverse order of $X$, beginning with $q$. By Lemma~\ref{upper} $H<_Vq$. So (iii) is a case of Lemma~\ref{upper}. The point $H$ is neither the first nor the last point of $V$.

(i) Suppose that $[i,j,H]_V=-$ for some $i<j<H$ in $V$. Then $j\ne A$ and $j\notin W$, so $[j,H,z]_V=-$ for all $z>H$ in $V$ outside $W$. By the mirror statement in Proposition~\ref{oneside} the points after $H$ outside $W$ have cost at most $6$, a contradiction.

(ii) The last claim is clear. Suppose that $[H,i,j]_V=-$ for some $H<i<j$ in $V$. If $i\notin W$, then $[z,H,i]_V=-$ for all $z$ with $A<z<H$, and by Proposition~\ref{oneside} the points strictly between $A$ and $H$ have cost at most $6$, a contradiction. If $i\in W$, then $j\in W$, and $j<_Xi<_XH$. As $H$ is low in $X$, $[j,i,H]_X=-$, and so $[H,i,j]_V=+$.
\end{proof}

\begin{lemma}\label{firstpair}
Let $B$ be regular. Let $E$ be a six-cup of $V$ that avoids $A$ and ends at a point $s\in W\setminus\{B\}$, and let $t$ be its last but one point. Suppose that one of the following holds.
\begin{enumerate}
\item[(a)] $E$ avoids $H$, and if $B$ has type \textup{L}, then $E$ starts before $H$.
\item[(b)] $t\in W$.
\end{enumerate}
Then $t\in W$ and $s\in\{b,p\}$.
\end{lemma}
\begin{proof}
In $\rev V$ the six-cup begins with $s,t$. Since $q$ is low in $X$, $[B,s,q]_{\rev V}=-[B,s,q]_X=+$. By nonextension $[B,s,t]_{\rev V}=-$. So $t\neq q$. Suppose that (a) holds and $t\notin W$. Then $t$ comes after $q$ in $\rev V$, and the four signs of $B<s<q<t$ give $[s,q,t]=-$. So $q$ can replace $s$, and we get a six-cup of $V$ that avoids $W\cup\{A,H\}$ and ends at $q$, which is after $H$ in $V$. In type R this contradicts the definition of the type. In type L it does so too, since the six-cup starts before $H$. So $t\in W$ in all cases.

For $i<s$ in $\rev V$ we have $i\in W$ and $[i,s,t]_{\rev V}=-$. So $[i,s,t]_X=+$. If $s$ were positive in $X$, there would be $i'<i<s$ with $[i',i,s]_X=+$, and $i',i,s,t$ would be a four-cup in $W$, against (E4). So $s$ is a low point of $X$ in $W$, other than $B$.
\end{proof}

\begin{lemma}\label{late}
Let $B$ be regular. No six-cup of $V$ starts at $q$ or at a later point of $V$.
\end{lemma}
\begin{proof}
All its points would be in $W\cup\{q\}$, and by \eqref{opposite} it would be a six-cap of $X$.
\end{proof}

\section{All corners are regular}\label{commonbeginning}

\begin{theorem}\label{regular}
In an oriented system all three corners are regular.
\end{theorem}
\begin{proof}
By rotation we may assume that $B$ is not regular. We derive a contradiction. Let $D,U,J$ be as in Section~\ref{twostrong}. If $D$ contained all points up to $q$, the corner would be regular. So $U\le_Xq$, and Lemma~\ref{early} applies.

\emph{At least two points come after $J$ in $X$.} Let $E$ be the family of the six-cups of $X$ that end before $J$. If $e$ is the last point of one of them, then $e\notin D$, since $D\subseteq W$ contains no four-cup. So $[e,J,C]=-$ by Lemma~\ref{front}, and $g(e)\ge2$. So at most $7$ end labels occur in $E$, and $\tau(E)\le18$. If $\tau(E)=18$, then all these $17$ labels occur, and if we pay $B,b,p,q$, we get a transversal of $E$ with at most $4+13+1=18$ points. If it contains $D$, then together with $J$ it is a transversal of $X$ with $19$ points, a contradiction. Otherwise its first omitted point is a positive point of $D$, and by the second part of Lemma~\ref{cleanup} we can clean up and get $\tau(E)\le17$. So $\tau(E)\le17$ in all cases. A six-cup that is not in $E$ contains a point $\ge J$. So the points from $J$ to $C$ together with $17$ points meet all six-cups, and there are at least three of them.

\emph{The shape of $X$ near $C$.} If the assumptions of Lemma~\ref{saving} were satisfied, then $X$ would be strong at $C$ by Lemma~\ref{bothstrong}, but $X$ has only one strong end. So $\eta$ exists, $\eta<J$, and $J$ is a start. As in the proof of Theorem~\ref{cyclic} all triples of $X$ after $\eta$ are positive. So the points after $\eta$ form a cup, which has at most six points. As a six-cup starts at $J$, it consists of all these points, and $X$ ends with
\begin{equation}\label{tail}
\eta,\ J,\ r_1,\ r_2,\ r_3,\ l,\ C,
\end{equation}
where $J,r_1,r_2,r_3,l,C$ is a six-cup.

\emph{The beginning of $T$.} The view $T$ is strong at $C$. We compare it with $\rev X$, which begins with $C,l,r_3,r_2,r_1,J$. Suppose that the longest common beginning $D_C$ of $T$ and $\rev X$ does not contain $q_C$. By Lemma~\ref{early}, rotated, $|D_C|\ge3$, and if $|D_C|=3$, then $D_C$ is a cup in $T$. But $C,l,r_3$ is a cup in $\rev X$. So $|D_C|\ge4$, and $C,l,r_3,r_2$ are the first four points of $T$. In $\rev X$ they form a cup, so in $T$ they form a cap. Hence they are low in $T$ with heights $0,1,2,3$, and $r_2=q_C\in D_C$, a contradiction. So $W_C\cup\{q_C\}$ is a common beginning of $T$ and $\rev X$, that is, the corner $C$ is regular. As $|W_C|\ge3$, the points $C,l,r_3$ are in $W_C$. If $r_2\in W_C$, then $C,l,r_3,r_2$ is again a cap in $T$, and $r_2$ is low of height $3$, so $r_2=q_C\notin W_C$, a contradiction. So
\[
W_C=\{C,l,r_3\},\qquad b_C=l,\quad p_C=r_3,\quad q_C=r_2 .
\]

We can now apply Section~\ref{pivot} to the corner $C$, that is, to $H_C$ in the view $X$.

\emph{No six-cup of $X$ that avoids $B$ and $H_C$, and in type \textup{L} at $C$ also starts before $H_C$, ends at $l$ or $r_3$.} By Lemma~\ref{firstpair}, rotated, its last but one point would be in $W_C$. So its last two points would be $r_3,l$. By nonextension $[r_3,l,C]_X=-$. But $r_3,l,C$ is a cup in $X$.

\emph{The corner $C$ has type \textup{L}.} By definition, a six-cup of $X$ that avoids $B$ and $H_C$ and starts before $H_C$ contains a point of $W_C$. So it ends at $l$, $r_3$ or $C$. By the last paragraph it ends at $C$. In other words, every six-cup of $X$ that avoids $H_C$ and $C$ and starts before $H_C$ starts at $B$. If $b<_XH_C<_XH$, then a six-cup from $b$ whose other points are in $\{y:H\le y<C\}$ is a contradiction (Lemma~\ref{single}). If $H\le_XH_C$, let $K$ consist of the second and the third point of $X$. The six-cups in (E2) for $K$ start in $K$ and avoid $B$ and $C$. So they all contain $H_C$, and the set $\{H_C\}$ contradicts (E2). As $H_C$ is a point of $X$ other than $B$, we have $H_C=b$.

By \eqref{tail} and \eqref{opposite}, $C,l,r_3,r_2$ is a cap in $T$. The orientation of $J,r_2,r_3$ is positive and that of $r_3,r_2,J$ is negative. So $[r_3,r_2,J]_T=-$, where $J$ comes after $q_C=r_2$ in $T$. So $C,l,r_3,r_2,J$ is a five-cap in $T$. As $b=H_C$ is low in $T$, it does not come after $J$. So $b<_TJ$.

\emph{In $T$ the point $b$ comes immediately after $r_2$.} Suppose $r_2<_Ti<_Tb$. Then $i$ is interior, $i<_Xr_2$ and $i\neq J$. If $i=r_1$, then $[i,r_2,r_3]_X=+$. Otherwise $i<_XJ$. We have $[B,i,J]_X=-$ because $i<_TJ$, and $[B,J,r_2]_X=+$ because $r_2<_TJ$. The four signs of $B<i<J<r_2$ give $[i,J,r_2]_X=+$. With $[J,r_2,r_3]_X=+$ we get $[i,r_2,r_3]_X=+$. In both cases $i,r_2,r_3,l,C$ is a cup in $X$, so $C,l,r_3,r_2,i$ is a cap in $T$, and with the low point $b$ we get a six-cap. This is a contradiction.

So every interior point $i>_Xb$ other than $r_2,r_3,l$ comes after $b$ in $T$. Then $[B,b,i]_X=-$ and $h_X(i)\ge2$. The points $r_2,r_3,l$ are not starts in $X$, as fewer than five points follow them. So the start label $11$ does not occur in $X$. Pay all points of $X$ that are low or right-low with $h\le3$ or $g\le3$, respectively. These are at most $8$ points, and at most $11$ labels are left. We get a transversal $S$ with at most $20$ points. If $D\not\subseteq S$, the first omitted point is a positive point of $D$, and we clean up. If $D\subseteq S$, then $(S\cup\{J\})\setminus\{l,C\}$ is a transversal with at most $19$ points, since every six-cup that avoids $D\cup\{J\}$ ends before $J$. Both are impossible.

\emph{The corner $C$ has type \textup{R}.} Then the six-cups of $X$ that avoid $W_C\cup\{B,H_C\}$ lie strictly before $H_C$. So a six-cup that avoids $B$ and $H_C$ and ends after $H_C$ ends at $C$. By Lemma~\ref{types}(iii), rotated, $[i,H_C,r_2]_X=-$ for all $i$ with $B<i<H_C$. Pay $B$ and $H_C$. The start label $00$ is lost. The remaining ends are $C$ and ends before $H_C$, which have $g\ge2$. So the end labels $10$ and $11$ are lost. No other label is lost, since otherwise $\tau(X)\le2+16+1=19$. So the end label $20$ still occurs, and its carrier $\eta$ is before $H_C$. If a point $i$ is strictly between $\eta$ and $H_C$, then $[i,H_C,r_2]=-$, but all triples after $\eta$ are positive. So $H_C$ is the point after $\eta$, that is, $H_C=J$.

Now pay $B,b,p,q,J,C$. At most $6$ start labels are left. An end that is left is not after $J$, since a six-cup that avoids $B$ and $J$ and ends after $J$ ends at $C$. So it is before $J$ and not in $D$, and it has $g\ge2$. So the end labels $00,10,11$ are lost. We get a transversal $S$ with at most $6+6+7+1=20$ points. If $D\not\subseteq S$, the first omitted point is a positive point of $D$, and we clean up. If $D\subseteq S$, then $S\setminus\{C\}$ is a transversal, since every six-cup that avoids $D\cup\{J\}$ ends before $J$. In both cases $\tau(X)\le19$, a contradiction.
\end{proof}

From now on we use Lemmas~\ref{types}, \ref{firstpair} and~\ref{late} at all corners. In particular $V$ ends with $q,\dots,p,\dots,b,B$, the reverse of the beginning of $X$. In the same way $T$ ends with $q_A,\dots,p_A,\dots,b_A,A$, and $X$ ends with $q_C,\dots,p_C,\dots,b_C,C$. We call these the \emph{end blocks} of $V$, $T$ and $X$. Each has at most $7$ points.

\section{The position of the fifth low point}\label{position}

\begin{lemma}\label{beforeq}
If $B$ has type \textup{L}, then $H$ comes before $q_A$ in $V$.
\end{lemma}
\begin{proof}
As $h_V(H)=1$, $H\neq q_A$. Suppose $q_A<_VH$. In $V$ pay $A,b_A,p_A,q_A$ and all points of $W$ that are low in $\rev V$. The last ones include $B$ and $b$. Let $n$ be their number. As $W$ contains no four-cap of $\rev V$, by (E4) for $X$, their heights in $\rev V$ are at most $2$. So each payment is the only possible carrier of its label, and we get a transversal $S$ of $V$ with at most $4+n+(16-n)+1=21$ points.

Let $S'=(S\setminus\{b_A,p_A,q_A\})\cup\{H\}$. It has at most $19$ points, so some six-cup avoids it. This six-cup contains one of $b_A,p_A,q_A$. So it starts before $H$, and it avoids $A$ and $H$. By the definition of type L it contains a point of $W$, so it ends in $W$. It avoids $B$ and $b$. By Lemma~\ref{firstpair} it ends at $p$, and its last but one point $t$ is in $W$. So all six-cups that avoid $S'$ contain $p$, and $S'\cup\{p\}$ is a transversal with at most $20$ points. It omits $t\in W$. So its first omitted point in $\rev V$ is in $W$, and it is positive in $\rev V$. We clean up and get $\tau(V)\le19$, a contradiction.
\end{proof}

\begin{proposition}\label{ltypes}
If $B$ has type \textup{L}, then $H$ is the second or the third point of $V$. In the second case $V$ begins with $A,b_A,H,p_A$, and $[A,b_A,H]_V=+$.
\end{proposition}
\begin{proof}
Suppose that $H$ is the fourth or a later point of $V$. Let $A,b_A,d$ be the first three points. By Lemma~\ref{beforeq} $H<_Vq_A$. If $[A,b_A,d]=+$, then with $[b_A,d,H]=+$ we get the four-cup $A,b_A,d,H$ strictly before $H_A$, against (E4). So $d$ is low, and $d=p_A$. In $V$ pay $A$, $H$, $B$, $b$ and the $n$ other points of $W$ that are low in $\rev V$. Their heights in $\rev V$ are $2$, as above.

Consider the six-cups that avoid these points and start after $H$. Their starts $s$ are before $q$ by Lemma~\ref{late}. So $[b_A,H,s]_V=-$ by Lemma~\ref{types}(iii), and $h(s)\ge2$. So the start labels $00,10,11$ do not occur, and $20$ does not either, since its carrier $d$ is before $H$. The end labels of $B$, $b$ and the $n$ other points do not occur. So these six-cups have a transversal with at most $6+(8-n)+1$ points. Together with the $4+n$ payments we have a set $S'$ with at most $19$ points. A six-cup that avoids $S'$ starts before $H$ and avoids $A$, $H$, $B$, $b$. As in the last proof it ends at $p$, and its last but one point $t\in W$ is omitted. So $S'\cup\{p\}$ is a transversal with at most $20$ points, its first omitted point in $\rev V$ is in $W$ and positive, and $\tau(V)\le19$, a contradiction.

So $H$ is the second or the third point. If it is the third point, then $[A,b_A,H]=+$ because $h_V(H)=1$. So the third point is not low, and by Lemma~\ref{opening} $p_A$ is the fourth point.
\end{proof}

\begin{definition}
A corner of type \textup{L} has type \textup{L2} or \textup{L3}, if the fifth low point there is the second or the third point in the next view. So $B$ has type \textup{L2} if $H=b_A$, and type \textup{L3} if $V$ begins with $A,b_A,H,p_A$.
\end{definition}

\begin{proposition}\label{rtype}
If $B$ has type \textup{R}, then $V$ begins with $A,b_A,w_A,p_A$, where $[A,b_A,w_A]_V=+$. Moreover there is a point $\sigma$ in $V$ with $H_A<_V\sigma<_VH$ and $h_V(\sigma)=1$.
\end{proposition}
\begin{proof}
We work in $\rev V$. It begins with $W\cup\{q\}$ and ends with $A$. By Lemma~\ref{types}(ii) $[i,j,H]_{\rev V}=+$ for all $i<j<H$. By Lemma~\ref{upper} $[j,H,z]_{\rev V}=-$ for $q\le j<H<z<A$. Let $V^*$ be the order that arises from $\rev V$ when $A$ is deleted and $H$ is moved to the place immediately before $q$, where the triples keep their orientations. As in the proof of Lemma~\ref{moving}(i), $H$ passes the points $j$ one at a time, Lemma~\ref{swap} applies to each step, and
\begin{equation}\label{hjz}
[H,j,z]^*=+\qquad\text{for the points $j$ that $H$ has passed and all $z$ after $j$ in $V^*$.}
\end{equation}
So a six-cap of $V^*$ that is not one of $\rev V$ would end with $H,j$, and its four first points would be in $W$. But $[i,i',H]=+$ for $i<i'$ in $W$. So $V^*$ is a signed order by Lemma~\ref{changed}. Ranks and labels in $V^*$ get a star. We need the following facts.

\emph{Heights in $V^*$.} For a point $j$ that $H$ has passed, $[B,H,j]^*=-[B,j,H]_{\rev V}=-$. So $h^*(j)\ge2$. If $z$ is after the old place of $H$, then $[H,q,z]^*=+$, so $z$ is not low in $V^*$. All pairs before $p$ turn positively into $p$, since $p$ is low in $X$, and the same holds for $H$ in $V^*$. So $L^*(p)=L^*(H)=11$.

\emph{Low end labels in $V^*$.} The points strictly between $A$ and $H$ in $V$ have cost at least $12$, so there are at least $17$ of them. At most $11$ points of $V$ are $\le H_A$. So the points after the old place of $H$ in $V^*$ include all points $y$ with $A<_Vy\le_VH_A$, in the reverse order of $V$. For such a point $y$ the points after $y$ in $V^*$ are the points $i$ with $A<_Vi<_Vy$. So $y$ is right-low in $V^*$ if and only if $[i,j,y]_V=-$ for all $A<_Vi<_Vj<_Vy$.
\begin{itemize}
\item There is a five-cap in $V$ that ends at $H_A$. Without $A$ at least four points are left, so $g^*(H_A)\ge3$. A right-low point of $V^*$ that comes before $H_A$ in $V^*$ extends such a cap, so it has $g^*\ge4$ and is not an end in $V^*$.
\item If $q_A<_Vz<_VH_A$, then $[p_A,q_A,z]_V=+$. Otherwise $D(q_A,z)\ge4$, since $D(p_A,q_A)\ge3$, and $h_V(H_A)\ge5$. So $z$ is not right-low in $V^*$.
\item If $p_A<_Vz<_Vq_A$, then $[b_A,p_A,z]_V=+$. Otherwise $A,b_A,p_A,z,q_A$ is a five-cap and $h_V(q_A)\ge4$. So $z$ is not right-low in $V^*$.
\end{itemize}
The point $H_A$ is not a start in $V$, as it is the last point of a five-cap. So a low end label in $V^*$ occurs at a six-cup that is also a six-cup of $\rev V$ only if its carrier is one of the points $b_A,p_A,q_A$ and, if $p_A$ is the fourth point of $V$, the third point $w_A$.

\emph{The family $F^*$.} Let $F^*$ be the family of the six-cups of $\rev V$ that avoid $A,B,b$ and do not end at $H$. Let $E\in F^*$ contain $H$, and let $i$ be a point of $E$ before $H$ and $j$ the last point of $E$. As $j\ne A$ is after $H$ and $[i,H,j]=+$, Lemma~\ref{upper} gives $i\in W$. So all points of $E$ before $H$ are in $W$, and the order of the points of $E$ is the same in $V^*$. So all members of $F^*$ are six-cups of $V^*$. We determine their starts $s$.
\begin{itemize}
\item Let $q\le s<H$ in $\rev V$. The six-cup does not contain $H$, by what we have just shown. If it ends before $H$, it can be extended by $H$, since $[i,j,H]=+$ for all $i<j<H$. If it ends after $H$, it straddles $H$, against Lemma~\ref{upper}. So this is impossible.
\item Let $s\in W$. As before the six-cup ends after $H$. Let $t$ be its second point. If the six-cup avoids $H$, then (a) in Lemma~\ref{firstpair} holds, read in $V$. If it contains $H$, then $t\neq H$, because $[B,s,t]=-$ by nonextension and $[B,s,H]=+$. So $t$ is before $H$ and in $W$, and (b) holds. In both cases $s\in\{b,p\}$, and so $s=p$.
\item Otherwise $s=H$, or $s$ is after $H$. In the second case it is positive in $V^*$.
\end{itemize}
So only positive start labels occur in $F^*$, with respect to $V^*$.

\emph{If a six-cup of $\rev V$ that avoids $A,B,b$ ends at $H$, then the start label $21$ does not occur in $F^*$.} Let $L^*(s)=21$ for the start $s$ of a member of $F^*$. Then $s\ne p,H$, so $s$ is after the old place of $H$. If $j$ is before $s$ in $V^*$ and $h^*(j)\ge2$, then $D^*(j,s)=1$. Otherwise $D^*(j,s)\ge2>A^*(s)$, so $I^*(j,s)=1$, all $[i,j,s]^*$ are negative, and $h^*(s)\ge h^*(j)+1\ge3$.

Let the six-cup be $x_1,\dots,x_5,H$ in $\rev V$. First let $x_1\notin W$. Then $H$ has passed all $x_i$, and $H,x_1,\dots,x_5$ is a six-cup of $V^*$ by \eqref{hjz}. By nonextension $D^*(x_5,s)\ge2$. But $h^*(x_5)\ge2$, a contradiction. Now let $x_1\in W$. As $x_1\neq B,b$, it is at least the third point of $\rev V$, and $x_5$ is at least the seventh. So $x_5\notin W$, $H$ has passed $x_5$, and $h^*(x_5)\ge2$. Hence $D^*(x_5,s)=1$ and $[x_4,x_5,s]^*=+$. So $x_1,\dots,x_5,s$ is a six-cup in $V^*$. By the chord property $[x_1,j,s]^*=+$ for all $j$ with $x_1<j<s$ in $V^*$. So $I^*(j,s)\ge2$ and $D^*(j,s)\le A^*(s)=1$, which means that $[i,j,s]^*=+$ for all $i$ before $j$. This holds in particular for $j=H$. For $i<j$ in $W$ we have $[i,j,H]^*=+$ and $[j,H,s]^*=+$, so $[i,j,s]^*=+$. As $x_1\in W$, every $j$ before $s$ is in $W$ or after $x_1$. So all pairs before $s$ turn positively into $s$, and $h^*(s)=1$, a contradiction.

\emph{Counting.} Let $\varepsilon$ be the number of end labels that occur in $F^*$ with respect to $V^*$. If no six-cup of $\rev V$ that avoids $A,B,b$ ends at $H$, pay $A,B,b$. By Theorem~\ref{family} in $V^*$ we get $\tau(V)\le3+6+\varepsilon+1$. Otherwise pay $A,B,b,H$. The six-cups that avoid these points are in $F^*$, and we get $\tau(V)\le4+5+\varepsilon+1$. So $20\le10+\varepsilon$, and all ten end labels occur in $F^*$. In particular the four low ones occur. So all four points $b_A,w_A,p_A,q_A$ exist and are the carriers, and $p_A$ is the fourth point of $V$. By Lemma~\ref{opening} $[A,b_A,w_A]_V=+$.

If we pay these four points too, the bound is again $20$: there are four more payments and four end labels less. So after these $7$ or $8$ payments all six positive end labels still occur. Let $\sigma$ be the last point in $\rev V$ of a member of $F^*$ that avoids the payments, with $R^*(\sigma)=11$. A six-cup of $\rev V$ that ends before $H$ can be extended by $H$. So $\sigma$ is after $H$ in $\rev V$, that is, $\sigma<_VH$. As $g^*(\sigma)=1$ and the points after $\sigma$ in $V^*$ are those $y$ with $A<_Vy<_V\sigma$, we have $[i,j,\sigma]_V=+$ for $A<_Vi<_Vj<_V\sigma$. The point $\sigma$ is not one of the first four points of $V$. From $[A,b_A,w_A]_V=[b_A,w_A,\sigma]_V=+$ we get $[A,b_A,\sigma]_V=+$. For $b_A<_Vi<_V\sigma$ the four signs of $A,b_A,i,\sigma$ have $+$ in the second and fourth place, so $[A,i,\sigma]_V=+$. So $h_V(\sigma)=1$. Finally $A,b_A,w_A,\sigma$ is a four-cup and $\sigma$ is not low, so $H_A<_V\sigma$ by (E4).
\end{proof}

\section{Moves}\label{moves}

So far all statements are about an arbitrary admissible system. Now we change the system. The orders of the new systems need not come from points in the plane, even if the first system does. This is the reason why we need Theorem~\ref{family} and Proposition~\ref{fortyfour} for signed orders.

\begin{lemma}\label{mutation}
Let $h<_Xr$ be interior names that are consecutive in $X$, with
\[
[i,h,r]_X=-\ \text{ for all }i<h,\qquad [h,r,j]_X=+\ \text{ for all }j>r .
\]
Suppose that $h$ is not the first point of a five-cap in $X$. Reverse the sign of $\chi$ on the triple $\{A,h,r\}$ and change nothing else. The result is an admissible system. In $X$ the names $h$ and $r$ are exchanged. The orders $V$ and $T$ do not change.

The mirror statement: if $[i,h,r]_X=+$ for all $i<h$, $[h,r,j]_X=-$ for all $j>r$, and $r$ is not the last point of a five-cap in $X$, the same holds. The rotated statements hold for $V$ with the triple $\{C,h,r\}$ and for $T$ with $\{B,h,r\}$.
\end{lemma}
\begin{proof}
(A1) The order $X$ is defined by $\chi(A,\cdot,\cdot)$. Only the comparison of $h$ and $r$ changes, and they are consecutive. The orders $V$ and $T$ are defined by triples that contain $C$ or $B$. These do not change, since $h$ and $r$ are interior.

(A2) In $X$ the condition follows from Lemma~\ref{swap}, with $c=-$. In $V$ and $T$ the order is the same, and the changed triple occurs only in the four-sign rule for $A,h,r$ and one more name $i$. In $V$ the name $i$ is interior or $B$, and in $T$ it is interior or $C$. In both cases $i<_Xh$ or $r<_Xi$, and the hypotheses apply to $i$. In $V$ the first name is $A$, and $r<_Vh$, because $[h,r,C]_X=+$. In $T$ the last name is $A$, and $h<_Tr$, because $[B,h,r]_X=-$. The following table shows the four signs after the change, in the order of (S1). For names $i,j$ other than $\{h,r\}$ we have $\chi(A,i,j)=-$ if $i<_Xj$, and now $\chi(A,h,r)=+$. The orientation of $i,h,r$ is $\chi(i,h,r)=-$ if $i<_Xh$ and $\chi(i,h,r)=+$ if $r<_Xi$.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
view & order & $i<_Xh$ & $r<_Xi$\\
\midrule
$V$ & $A,i,r,h$ & $(-,-,-,+)$ & $(+,+,-,-)$\\
$V$ & $A,r,i,h$ & $(+,-,-,-)$ & $(-,-,+,+)$\\
$V$ & $A,r,h,i$ & $(-,+,+,+)$ & $(-,-,-,-)$\\
$T$ & $i,h,r,A$ & $(-,-,-,+)$ & $(+,+,+,+)$\\
$T$ & $h,i,r,A$ & $(+,+,+,-)$ & $(-,-,+,+)$\\
$T$ & $h,r,i,A$ & $(-,+,+,+)$ & $(+,+,-,-)$\\
\bottomrule
\end{tabular}
\end{center}
In each case there is at most one change.

(A3) Suppose that there are seven names with equal orientations as in (A3). They contain $A$, $h$ and $r$, since otherwise they existed before. By rotating and reversing the list we may assume that it begins with $A$ and that all orientations are $-$. Then the other six names are in the order of the new $X$, and they form a six-cap there. In the new order $r$ comes immediately before $h$, and $[i,r,h]=+$ for all earlier $i$. So $r,h$ are the first two names of the six-cap. Its last five names form a five-cap that begins with $h$. The order and the signs of these five names have not changed, which contradicts the assumption.

The mirror statement follows by the reflection that exchanges $B$ and $C$, and the others by rotation.
\end{proof}

\begin{corollary}\label{stillsigned}
After any sequence of changes as in Lemma~\textup{\ref{mutation}}, all three views are signed orders with $64$ points. So Theorem~\textup{\ref{family}} and Proposition~\textup{\ref{fortyfour}} hold in them, with ranks and labels taken in the new orders, and all results of Sections~\textup{\ref{sides}} to~\textup{\ref{position}} hold for the new system. (For the results on oriented systems see Lemma~\textup{\ref{orientation}}.)
\end{corollary}
\begin{proof}
This is Lemma~\ref{mutation} and Lemma~\ref{views}.
\end{proof}
The cost of a view can change under such a change of the system. That it is again $20$ does not follow from the old system. It follows from Corollary~\ref{exactly} for the new one, and so from the two bounds in the new orders.

\subsection*{Forward and backward moves}
For a family $F$ of six-cups in a view let $\ell(F)$ be the number of low start labels that occur in $F$ and $r(F)$ the number of low end labels that occur in $F$. In an oriented system we allow the following \emph{moves} in each of the views $X,V,T$. We describe them for $X$.
\begin{itemize}
\item \emph{Forward move.} Let $h<r$ be consecutive interior names, let $h$ be a start and not the first point of a five-cap, let $[h,r,j]=+$ for all $j>r$, and let there be a family $F$ of six-cups strictly before $h$ with $\tau(F)\ge7+\ell(F)$. Exchange $h$ and $r$ as in Lemma~\ref{mutation}.
\item \emph{Backward move.} Let $h<r$ be consecutive interior names, let $r$ be an end and not the last point of a five-cap, let $[i,h,r]=+$ for all $i<h$, and let there be a family $G$ of six-cups strictly after $r$ with $\tau(G)\ge7+r(G)$. Exchange $h$ and $r$ as in the mirror statement of Lemma~\ref{mutation}.
\end{itemize}
The conditions of Lemma~\ref{mutation} hold. For a forward move let $u$ be the second point of a six-cup that starts at $h$, and let $i<h$. By nonextension $[i,h,u]=-$. If $u\ne r$, then $[h,r,u]=+$, and the four signs of $i<h<r<u$ give $[i,h,r]=-$. For a backward move we use the reflection.

\begin{lemma}\label{orientation}
If a move is made in an oriented system, the strong ends of the new system are again at $B$, $A$ and $C$ for $X$, $V$ and $T$.
\end{lemma}
\begin{proof}
By rotation let the move be in $X$. By Theorem~\ref{cyclic} for the new system it is enough to show that $V$ is not strong at $B$ after the move. The order $V$ does not change, and the only triple whose sign changes contains $A$, the last point of $\rev V$. The first points of $\rev V$ are those of $W\cup\{q\}$, where $W$ and $q$ refer to the old system, and their signs in $\rev V$ do not change. The points $B,b,p,q$ are a cap in $X$, so they are a four-cup in $\rev V$. There is no five-cap of $\rev V$ in $W\cup\{q\}$, since its first four points would be a four-cup of the old $X$ in $W$. Suppose that $V$ is strong at $B$ in the new system, and let $\tilde H$ be the low point of height $4$ in $\rev V$. A five-cap ends at $\tilde H$, so $\tilde H\notin W\cup\{q\}$. So $B,b,p,q$ lies strictly before $\tilde H$, against (E4).
\end{proof}

\begin{lemma}\label{staylow}
Let $t=b_C$ be the last interior point of $X$ in an oriented system. Let $e<_Xt$ be interior with $[e,i,j]_X=-$ for all $e<i<j$. This remains true after a move in $V$.
\end{lemma}
\begin{proof}
The move changes only the orientation of one triple $\{C,h,r\}$, and $X$ keeps its order. Suppose that the claim is false after the move. Then the exchanged pair is $\{e,i\}$ for some $i>_Xe$, and $[e,i,C]_X=+$ after the move. If $i\ne t$, then $e<i<t<C$ in $X$, $[e,i,t]=-$, and the four signs give $[e,t,C]=+$. But $[e,t,C]$ has not changed and is $-$. So $i=t$. Before the move $[e,t,C]_X=-$, so $e<_Vt$, and these two are consecutive in $V$. As $e<_Xt$, we have $[A,e,t]_V=-$. So the move is not a backward move. It is a forward move with $h=e$ and $r=t$. Before the move there is a family of cost at least $7$ strictly before $e$ in $V$. No six-cup lies strictly before $H_A$ in $V$, by (E4). So $H_A<_Ve$, and the part of $V$ up to $H_A$ is not affected by the move.

\emph{The corner $A$ has type \textup{L} before the move.} By Lemma~\ref{beforeq}, rotated, $H_A$ is before $q_C$ in $T$, and $h_T(H_A)=1$. So $H_A\in W_C$, and the points of $T$ up to $H_A$ are the first points of $\rev X$ in the same order. Suppose $H_A<_Xe$. Then $C,t,e,H_A$ are in this order in $\rev X$ and in $T$. We have $[C,t,e]_T=+$ because $e<_Vt$, and $[t,e,H_A]_T=+$ because $h_T(H_A)=1$. So $C,t,e,H_A$ is a four-cup in $T$ strictly before $H_C$, against (E4). Suppose $e\le_XH_A$. Since $H_A<_Ve$, $e\neq H_A$, and $[e,H_A,C]_X=-$ gives $e<_VH_A$, a contradiction.

\emph{The corner $A$ has type \textup{R} before the move.} The type depends on the six-cups of $T$ that avoid $W_A\cup\{C\}$, and on $H_A$. The move does not change $T$, it changes only a sign that involves $C$, and it does not change $W_A$ and $H_A$. (These are the same after the move, since the part of $V$ up to $H_A$ is unchanged, and by Lemma~\ref{orientation} $V$ is strong at $A$ after the move.) So $A$ has type R after the move. We apply Proposition~\ref{rtype}, rotated, to the new system. So $T$ begins with $C$, $t'$, $w$, where $t'$ is its second point and $[C,t',w]_T=+$. By Theorem~\ref{regular} these are the last three points of $X$ in the reverse order. So $t'=t$, and $w$ is immediately before $t$ in $X$. Then $[w,t,C]_X=-[C,t,w]_T=-$ after the move. As $[e,t,C]_X=+$ after the move, $e\neq w$, and so $e<_Xw$. Now $[e,w,t]_X=-$ and $[w,t,C]_X=-$ give $[e,t,C]_X=-$, a contradiction.
\end{proof}

\begin{proposition}\label{terminates}
There is no infinite sequence of moves.
\end{proposition}
\begin{proof}
There are finitely many admissible systems on $65$ given names. If there is an infinite sequence of moves, there is a sequence of moves that begins and ends with the same system. We consider it as a cycle. At least one of the orders changes in it. By rotation let $X$ change. Let $g$ be the largest number such that the points at the places $g$ and $g+1$ of $X$ are exchanged at some time. The points at the places after $g+1$ never change. There is an interior name $z$ among them: at a forward move at the places $g,g+1$ at least five points follow $h$, and at a backward move a family of six-cups lies strictly after $r$.

The orientation of triples of interior names never changes. For interior names $u,v$ that are before $z$ in $X$ write $u\prec v$ if $\chi(u,v,z)=+$. If $u<_Xv$, this means $\mu(u,z)<\mu(v,z)$ by \eqref{slopes}, and if $v<_Xu$, then $\chi(v,u,z)=-$ means $\mu(u,z)<\mu(v,z)$ too. So this is a linear order, and it is the same at all times. When a forward move exchanges $h$ and $r$ at the places $g$ and $g+1$, then $[h,r,z]=+$ and $h\prec r$. So the point at the place $g+1$ is replaced by a smaller one. At a backward move $[h,r,z]=-$ and $r\prec h$, and it is replaced by a larger one. Nothing else changes the point at this place. So in the cycle both kinds of moves occur at the places $g$ and $g+1$.

Take a backward move there. Let $G$ be its family, let $G'$ be the family of those members of $G$ that do not end at $C$, and let $\delta=1$ if the end label $00$ occurs in $G$ and $\delta=0$ otherwise. As $C$ can only be the last point of a six-cup, $\tau(G')\ge7+r(G)-\delta$. The members of $G'$ consist of interior names at places after $g+1$. So they are six-cups of $X$ at all times.

Let $e$ be the last point of a member of $G'$ that is right-positive at the time of the backward move. We claim that it is right-positive at all times. The points after $e$ in $X$ are always the same. So only the signs $[e,i,C]$ with interior $i$ can change, and they change only in moves in $V$. If $e$ became right-low at some time, it would remain so by Lemma~\ref{staylow}. (Lemma~\ref{orientation} shows that the system is always oriented, so that this lemma applies. The last interior point of $X$ is always the same, and it is always right-low.) This is impossible in a cycle. So a point that is the last point of a member of $G'$ and right-low at some time is right-low at the time of the backward move. At that time these points have different low end labels, which occur in $G$ and are not $00$. So there are at most $r(G)-\delta$ of them.

Now take a forward move at the places $g$ and $g+1$, and let $F$ be its family. It lies strictly before the place $g$, and $G'$ lies after the place $g+1$. Both have cost at least $7$. By Lemma~\ref{seven} no low end label occurs in $F$, and no low start label occurs in $G'$. The low end labels that occur in $G'$ at this time are at most $r(G)-\delta$. Therefore
\[
N(F\cup G')\le12+\ell(F)+r(G)-\delta,\qquad \tau(F\cup G')\ge(7+\ell(F))+(7+r(G)-\delta),
\]
since the members of $F$ and those of $G'$ have no points in common. This contradicts Theorem~\ref{family}.
\end{proof}

\begin{definition}
A \emph{terminal} system is an oriented admissible system in which no move is possible.
\end{definition}

\begin{theorem}\label{terminal}
If there is an admissible system, there is a terminal one. Let $Q$ be a view of a terminal system or the reversal of a view, and let $F$ be a family of six-cups of $Q$ with
\[
\tau(F)\ge8+\max(\ell(F),r(F)) .
\]
Let $x$ be the first and $y$ the last live point of $F$. Then $[x,j,y]=+$ for every point $j$ of $Q$ with $x<j<y$, whether it is live or not. In particular this holds if $\tau(F)\ge8$ and all labels that occur in $F$ are positive.
\end{theorem}
\begin{proof}
The first claim follows from Proposition~\ref{terminates} and Lemma~\ref{orientation}. For the second one we may assume that $Q$ is one of $X,V,T$, since $\max(\ell(F),r(F))$ does not change under reversal. By rotation let $Q=X$. Let $M=\{j:x\le j\le y\}$. If the claim is false, $M$ has an inner upper point $h$. No member of $F$ straddles $h$. Let $m=\max(\ell(F),r(F))$.

\emph{There are members of $F$ strictly before and strictly after $h$.} If $m=0$, then $\tau(F)\le1+5$ by Proposition~\ref{twopos}. If $m\ge2$, then $\tau(F)\le9$ by Corollary~\ref{split}. Let $m=1$, and let $a$ and $b$ be the costs of the families of members strictly before and strictly after $h$. If $a+b\le7$, then $\tau(F)\le8$. Otherwise $a+b=8$, and by Corollary~\ref{split} and Proposition~\ref{fivetwo} $a=b=4$. Pay the carriers of the at most two low labels that occur in $F$. There are still members on both sides, and all labels are positive. So $\tau(F)\le2+1+5=8$. In all cases $\tau(F)<8+m$, a contradiction.

\emph{There are members strictly before $h$ and none strictly after $h$.} Those strictly before $h$ have cost at least $\tau(F)-1\ge7+m$. As $y>h$ is live, some member runs from $h$ to a point $v\le y$. For $x\le i<h<u\le v$ we have $[i,h,u]=-$. If $[h,u,z]=-$ for such a $u$ and some $z>u$, then the points from $x$ to the one before $h$ have cost at most $6$ by Proposition~\ref{oneside}, a contradiction. So
\begin{equation}\label{huz}
[h,u,z]=+\qquad\text{for all $h<u\le v$ and all $z>u$ in $X$.}
\end{equation}
Let $r$ be the point after $h$. As $r\le v$, $[h,r,z]=+$ for all $z>r$. The point $h$ is a start. Suppose that a five-cap begins with $h,t,t'$. By \eqref{huz} $t>v$ and $[h,v,t]=[h,v,t']=+$. As $[h,t,t']=-$, the four signs of $h<v<t<t'$ give $[v,t,t']=-$. So $v$ can replace $h$ in the five-cap. But $v$ is an end and not the first point of a five-cap. So no five-cap begins with $h$. Finally $h>x\ge B$ and at least five points follow $h$, so $h$ and $r$ are interior. The members of $F$ strictly before $h$ form a family $F'$ with $\tau(F')\ge7+m\ge7+\ell(F')$. So a forward move is possible, a contradiction.

If there are members strictly after $h$ and none strictly before $h$, we find a backward move by reflection. If there are none on either side, then $\tau(F)=1$, a contradiction.
\end{proof}

From now on we work in a terminal system. Theorems~\ref{cyclic} and~\ref{regular} and all results of Sections~\ref{pivot} and~\ref{position} hold in it.

\section{A lemma on families with positive labels}\label{peeling}

\begin{lemma}\label{peel}
Let $Q$ be one of $X,V,T$ in a terminal system, or the reversal of one of them, and let $F$ be a nonempty family of six-cups of $Q$ in which only positive labels occur. Let $a$ be its first live point and $y>a$ a point of $Q$ with $I(a,y)\ge3$, and suppose that all last points of members of $F$ are $\ge y$. Let $n$ be the number of end labels that occur in $F$, and let $c$ and $\beta$ be numbers with
\[
\tau(F)\ge c\ge n+6,\qquad \beta\ge N(F)+1 .
\]
Then $F$ has a transversal with at most $\beta$ points that does not contain $a$.
\end{lemma}
\begin{proof}
Suppose that every transversal of $F$ with at most $\beta$ points contains $a$. We call this property (P). We first note a consequence. Let $S$ be a transversal with at most $\beta$ points. If $S$ contains $a$, then members of $F$ that contain $a$ start at $a$. Suppose that all members that meet $S$ only in $a$ have the same last point $e$, or that there are none. Then we can replace $a$ by $e$ or remove $a$, against (P). So \emph{there are two members of $F$ that meet $S$ only in $a$ and have different last points.}

Such an $S$ exists by Theorem~\ref{family}, since $\beta\ge N(F)+1$. So $F$ contains six-cups from $a$ to points $e<f$, and $e\ge y$.

Let $n\ge2$. The last live point $P$ of $F$ satisfies $P\ge f>y$. We have $\tau(F)\ge c\ge8$, and so $[a,j,P]=+$ for all $a<j<P$ by Theorem~\ref{terminal}. By the mixed chord rule $O(j,P)\le2$ for $y\le j<P$. By Lemma~\ref{equal} no last point $e'<P$ of a member of $F$ has $R(e')=R(P)$. Let $F'$ be the family of members of $F$ that avoid $P$. The end label $R(P)$ does not occur in $F'$. So $F'$ satisfies all assumptions with $n'$, $c-1$ and $\beta-1$ in place of $n$, $c$ and $\beta$, where $n'\le n-1$ is the number of its end labels. Indeed $\tau(F')\ge\tau(F)-1\ge7$, so $F'$ is not empty, and $N(F')\le N(F)-1$. If $S'$ is a transversal of $F'$ with at most $\beta-1$ points, then $S'\cup\{P\}$ is a transversal of $F$, and by (P) it contains $a$. As $P\ne a$, $a\in S'$. So $F'$ has property (P). There are two members of $F'$ that start at $a$, so $a$ is still the first live point.

We repeat this until only one end label is left. In each step $\tau(F)\ge c\ge n+6\ge8$ holds for the current numbers. Now let $n=1$, and take six-cups in $F$ from $a$ to $e$ and to $f$ with $y\le e<f$. By the chord property for the second one and the mixed chord rule for $a<y<f$, $O(e,f)\le2$. But $R(e)=R(f)$ gives $O(e,f)\ge3$, a contradiction.
\end{proof}

\subsection*{All positive labels survive}
Let $Z_V$ be the set of all points of $V$ that are low with height at most $3$ or right-low with $g\le3$. We define $Z_X$ and $Z_T$ in the same way. Let $\mathcal J_V$ be the family of six-cups of $V$ that avoid $Z_V$, and define $\mathcal J_X$ and $\mathcal J_T$ in the same way. Only positive labels occur in these families.

\begin{lemma}\label{full}
$|Z_V|=8$, all twelve positive labels occur in $\mathcal J_V$, and $12\le\tau(\mathcal J_V)\le13$. The same holds for $X$ and $T$.
\end{lemma}
\begin{proof}
There are at most four low points and at most four right-low points in question, so $|Z_V|\le8$. Let $c=20-|Z_V|\ge12$. Then $\tau(\mathcal J_V)\ge c$. If the first two claims hold, the third one follows from Theorem~\ref{family}. Suppose that one of them fails. If $|Z_V|\le7$, then $c\ge13\ge N(\mathcal J_V)+1$. If $|Z_V|=8$, then $N(\mathcal J_V)\le11$ and $c=12\ge N(\mathcal J_V)+1$. So in both cases $N(\mathcal J_V)+1\le c$.

We work in $\rev V$. It begins with $W\cup\{q\}$ as $X$ does, with opposite signs. As $p$ and $q$ are low in $X$, all pairs before $p$ turn positively into $p$, and all pairs before $q$ turn positively into $q$. As $B,b$ are before $p$, we have $[B,b,p]=[b,p,q]=+$ and $I(p,q)\ge3$. The points before $p$ form a cup in $X$ by Lemma~\ref{opening}, so they are a cap in $\rev V$. So they are low in $\rev V$ with heights at most $2$, and they are in $Z_V$. The points $p$ and $q$ are positive in $\rev V$. They are among the last $7$ points of $V$, and the low points of $V$ of height at most $3$ are among the first $10$. So $p,q\notin Z_V$.

A member of $\mathcal J_V$, read in $\rev V$, does not end before $q$, since otherwise it could be extended by $q$. It does not end at $q$, since otherwise all its points are in $W\cup\{q\}$, against Lemma~\ref{late}. So all its last points in $\rev V$ are after $q$.

Let $S$ be a transversal of $\mathcal J_V$ with at most $c$ points. Then $S\cup Z_V$ is a transversal of $V$ with at most $20$ points. If $p\notin S$, its first omitted point in $\rev V$ is $p$, which is positive in $\rev V$, and we clean up and get $19$ points, a contradiction. So every transversal of $\mathcal J_V$ with at most $c$ points contains $p$. In particular $p$ is the first live point in $\rev V$. We apply Lemma~\ref{peel} in $\rev V$ with $a=p$, $y=q$, $\beta=c$ and $n\le6$, and get a contradiction.
\end{proof}

\begin{lemma}\label{fixedlow}
$T$ has a transversal with $20$ points that contains $C,b_C,p_C,q_C$ and $A$. The first omitted point of every such transversal is $H_C$. The same holds for $X$ with $B,b,p,q$ and $C$, and for $V$ with $A,b_A,p_A,q_A$ and $B$.
\end{lemma}
\begin{proof}
The set $Z_T$ contains these five points. We claim that $\mathcal J_T$ has a transversal with at most $13$ points that does not contain $p_A$. Suppose not. We work in $\rev T$, which begins with $W_A\cup\{q_A\}$. By the last proof, rotated, $\mathcal J_T$ satisfies all assumptions of Lemma~\ref{peel} in $\rev T$ with $a=p_A$, $y=q_A$, $c=12$, $\beta=13$ and $n\le6$. (The point $p_A$ is live, since there is a transversal with at most $13$ points, and if $p_A$ were not live we could remove it.) So there is such a transversal, a contradiction.

This transversal and $Z_T$ together have at most $21$ points and meet all six-cups of $T$. In $\rev T$ the first omitted point is $p_A$, because the points before it are in $Z_T$. We have $[A,b_A,p_A]_{\rev T}=+$, and by Lemma~\ref{cleanup} we can remove $b_A$. The result has at most $20$ points, and it contains the five points.

A transversal with $20$ points has a low first omitted point. If it contains the low points of heights $0$ to $3$, this is $H_C$.
\end{proof}

\section{Three corners of type R}\label{threer}

\begin{proposition}\label{rrr}
The three corners do not all have type \textup{R}.
\end{proposition}
\begin{proof}
Suppose that they do. By Proposition~\ref{rtype} and rotation $V$ begins with $A,b_A,w_A,p_A$ and $X$ begins with $B,b,w,p$, where $[A,b_A,w_A]_V=[B,b,w]_X=+$. Let $\sigma$ be as in Proposition~\ref{rtype}.

\emph{The order of some points.} By (E4) there is no six-cup of $X$ strictly before $H$. But there are six-cups of $X$ strictly before $H_C$, by Lemma~\ref{types}(ii), rotated. So $H<_XH_C$. By rotation $H_A<_VH$ and $H_C<_TH_A$. By Lemma~\ref{upper}, rotated, $H_A<_Tq_A$. So $C,q_C,H_C,H_A,q_A$ are in this order in $T$. The points $q_C,H_C$ are the last two points of a five-cap of $T$. So
\[
[q_C,H_C,H_A]_T=[q_C,H_C,q_A]_T=+ .
\]
By Lemma~\ref{types}(iii), rotated, $[q_C,H_A,q_A]_T=-$. The points of $W_A\cup\{q_A\}$ are the first points of $V$ and the last points of $T$, and $q_C$ is not among them. So $q_A<_Vq_C$ and $[C,q_C,q_A]_T=+$. Also $q_A<_VH_A$ gives $[C,H_A,q_A]_T=+$. The four signs of $C<q_C<H_A<q_A$ give $[C,q_C,H_A]_T=+$, that is, $H_A<_Vq_C$. By rotation $H_C<_Tq$, and so $[q_C,H_C,q]_T=+$. Since $H_C$ is low in $T$, $[C,q_C,H_C]_T=-$ and $q_C<_VH_C$. The points of $V$ from $q$ on are those of $W\cup\{q\}$. As $H<_XH_C$, $H_C$ is not among them, so $H_C<_Vq$. Therefore
\[
q_A<H_A<q_C<H_C<q\qquad\text{in }V .
\]
We have $[q_A,H_A,q_C]_V=+$, as $q_A,H_A$ are the last points of a five-cap of $V$. Next, $[H_A,q_C,H_C]_V=\chi(q_C,H_C,H_A)=+$ and $[q_C,H_C,q]_V=+$, as we have seen in $T$. So \emph{these five points are a five-cup of $V$.}

\emph{If $q_A<_Ve<_VH$, then $[e,H,p]_V=-$.} First, $[q_A,e,H]_V=+$. Otherwise $q_A,e,H,q$ is a four-cap, because $[e,H,q]_V=-$ by Lemma~\ref{types}(iii), and together with the five-cup it violates (S2). In particular $[q_A,\sigma,H]_V=+$. As $h_V(\sigma)=1$, $[b_A,w_A,\sigma]=[w_A,q_A,\sigma]=+$. The four signs of $w_A<q_A<\sigma<H$ are all positive, so $[w_A,q_A,H]=[w_A,\sigma,H]=+$. So $A,b_A,w_A,\sigma,H$ is a cup in $V$. Suppose $[e,H,p]_V=+$. With $[q_A,e,H]=+$ we get $[q_A,H,p]=+$, and with $[w_A,q_A,H]=+$ we get $[w_A,H,p]=+$. Since $B,b,p,H$ is a cap in $X$, $H,p,b,B$ is a cup in $V$. So $A,b_A,w_A,H,p,b,B$ is a seven-cup, a contradiction.

\emph{Counting.} In $V$ pay the seven points $A,b_A,p_A,q_A,H,b,B$. Let $E$ be a six-cup that avoids them, let $s$ be its start and $f$ its last point.

If $E$ lies strictly after $H$, then $H$ can be put in front of it, since $g_V(H)=1$. This gives a seven-cup. Suppose $s<_VH<_Vf$. If $f\le_Vq$, then $[s,H,f]=-$ by Lemma~\ref{types}(iii), against the chord property. So $f\in W$, and $f=p$ by Lemma~\ref{firstpair}. If $s>_Vq_A$, then $[s,H,p]=-$, against the chord property. If $s<_Vq_A$, then $s$ is positive, because $A,b_A,p_A$ are paid. So $[i,i',s]=+$ for some $i<i'<s$, and with $[i',s,\sigma]=+$ we get $I(s,\sigma)\ge3$. The mixed chord rule for $s<\sigma<p$ gives $O(H,p)\le2$. But $H,p,b,B$ is a cup. So all these cases are impossible, and $E$ lies strictly before $H$.

The start $s$ is positive. We have $f\ge_V\sigma$, since otherwise $E$ could be extended by $\sigma$. So $q_A<_Vf<_VH$ and $[f,H,p]=-$, hence $g(f)\ge2$. If $f$ is right-low, then $f,w,b,B$ is a cap, because $[w,b,B]_V=-[B,b,w]_X=-$, and $g(f)=3$. So the end labels of the six-cups that avoid the seven points are among $21,22,30,31,32,33$. The cost of these six-cups is at least $13$ and at most $6+6+1$. So all twelve labels occur. Let $m$ be the carrier of the end label $30$, and let $F$ be the family of six-cups of $V$ that avoid the seven points and $m$. Then $12\le\tau(F)\le6+5+1=12$, and only positive labels occur in $F$.

Let $S$ be a transversal of $F$ with $12$ points. Together with the eight payments it is a transversal of $V$ with $20$ points, and its first omitted point is low. The points of $V$ before $w_A$ are $A$ and $b_A$, and $w_A$ is positive. So $w_A\in S$. Hence $w_A$ is the first live point of $F$. Since $A,b_A,w_A,\sigma$ is a cup, $I(w_A,\sigma)\ge3$. All last points of members of $F$ are $\ge_V\sigma$. Lemma~\ref{peel} with $a=w_A$, $y=\sigma$, $c=\beta=12$ and $n=5$ gives a transversal of $F$ with at most $12$ points that does not contain $w_A$, a contradiction.
\end{proof}

\section{The type L2}\label{ltwo}

In this section let $B$ have type L2. So $H=b_A$, and $V$ begins with $A,H$. By Lemma~\ref{full} there is a start $r$ of $V$ with start label $11$ that is the first point of a member of $\mathcal J_V$. We fix it.

\begin{lemma}\label{rplace}
$q<_Xr<_XH$, $r<_Vq$ and $h_V(r)=1$.
\end{lemma}
\begin{proof}
The last claim is part of the label. As $H\in Z_V$, $r$ is after $H$ in $V$, and $[A,H,r]_V=+$ gives $r<_XH$. By Lemma~\ref{late} $r<_Vq$. So $r\notin W\cup\{q\}$.
\end{proof}

\begin{lemma}\label{gap}
Let $q<s<H$ in $X$. Then $[p,q,s]_X=+$. If $q<s<t<H$ in $X$, then $[q,s,t]_X=-$ and $t<_Vs$.
\end{lemma}
\begin{proof}
If $[p,q,s]=-$, then $B,b,p,q,s$ is a five-cap, and $h(H)\ge5$, a contradiction. If $[q,s,t]=+$, then $p,q,s,t$ is a four-cup strictly before $H$, against (E4). So $[q,s,t]=-$. Since $B$ is regular, $s$ and $t$ are before $q$ in $V$, so $[q,s,C]=[q,t,C]=+$. The four signs of $q<s<t<C$ give $[s,t,C]=+$, that is, $t<_Vs$.
\end{proof}

\begin{lemma}\label{endp}
Every six-cup of $V$ that ends at $p$ starts at a low point of $V$.
\end{lemma}
\begin{proof}
Let $\alpha$ be its start. If $\alpha=A$, then $\alpha$ is the first point of $V$ and is low. So let $\alpha\ne A$. By Lemma~\ref{late} $\alpha<_Vq$. By the chord property $[\alpha,q,p]_V=+$, so
\begin{equation}\label{pqalpha}
[p,q,\alpha]_X=\chi(p,q,\alpha)=-[\alpha,q,p]_V=- .
\end{equation}
Here $\alpha>_Xq$, as $\alpha\notin W\cup\{q\}$. By Lemma~\ref{gap} $\alpha$ is not strictly between $q$ and $H$ in $X$. So $H\le_X\alpha$. Suppose $r\le_V\alpha$. Then $\alpha\ne H,r$, so $q<r<H<\alpha$ in $X$. Since $r<_V\alpha<_Vq$, we have $[r,\alpha,C]=-$ and $[q,r,C]=[q,\alpha,C]=+$. The four signs of $q<r<\alpha<C$ give $[q,r,\alpha]=+$. With $[p,q,r]=+$ we get $[p,q,\alpha]=+$, against \eqref{pqalpha}.

So $\alpha<_Vr$. Suppose that $\alpha$ is positive in $V$, and let $[i,j,\alpha]_V=+$. As $h_V(r)=1$, $[j,\alpha,r]_V=+$. By the chord property $[\alpha,r,p]_V=[\alpha,q,p]_V=+$. If $[\alpha,r,q]_V=+$, then with $[j,\alpha,r]=+$ we get $[j,\alpha,q]=+$. As $B,b,p,q$ is a cap in $X$, $q,p,b,B$ is a cup in $V$. So $i,j,\alpha,q,p,b,B$ is a seven-cup, a contradiction. If $[\alpha,r,q]_V=-$, the four signs of $\alpha<r<q<p$ give $[r,q,p]_V=+$, so $[p,q,r]_X=-$, against Lemma~\ref{gap}.
\end{proof}

\begin{lemma}\label{transfer}
Let $r,t,a,c,d,e$ be a six-cup of $X$ with $t\ge_XH$ and $e\neq C$. Then $t<a<c<d<e<q$ in $V$, and $t,a,c,d,e,m$ is a six-cup of $V$ for every $m\in(W\cup\{q\})\setminus\{B\}$. Moreover $t\in\{H,p_A,q_A\}$ and $a<_Vr$.
\end{lemma}
\begin{proof}
By nonextension $[B,r,t]_X=-$, and $[B,t,C]_X=+$. The four signs of $B<r<t<C$ give $[r,t,C]=+$, so $t<_Vr$. If $a<_Vt$, then $a<t<r$ in $V$ and $[a,t,r]_V=-[r,t,a]_X=-$, against $h_V(r)=1$. So $t<_Va$ and $[t,a,C]_X=-$. From $[t,a,c]=+$ and the four signs of $t<a<c<C$ we get $[a,c,C]=-$. In the same way $[c,d,C]=[d,e,C]=-$. So $t<a<c<d<e$ in $V$, and these five points are a cup in $V$ as well. All of them are $>_Xq$, so they are before $q$ in $V$. For $m\in(W\cup\{q\})\setminus\{B\}$ we have $[m,d,C]_X=+$ and $[d,e,C]_X=-$. The four signs of $m<d<e<C$ give $[m,d,e]_X=+$, and $[d,e,m]_V=\chi(m,d,e)=+$. This proves the first two claims.

For $m=p$ Lemma~\ref{endp} shows that $t$ is low in $V$. As $t$ is a start, its height is at most $3$, and $t\neq A$. So $t\in\{H,p_A,q_A\}$. Suppose $r<_Va$. Then $[A,t,r]_V=+$ because $h_V(r)=1$, and $[A,t,a]_V=-$ because $t<_Xa$. The four signs of $A<t<r<a$ give $[t,r,a]_V=-$. So $r$ can replace $t$ in the six-cup from $t$ to $p$. But $r$ is positive in $V$, against Lemma~\ref{endp}.
\end{proof}

\begin{lemma}\label{rafter}
$r$ comes after $q_A$ in $V$.
\end{lemma}
\begin{proof}
The point $r$ is not low in $X$, since $q<_Xr<_XH$. By Lemma~\ref{single} there are six-cups of $X$ that begin with $r$, whose other points are in $\{y:H\le y<C\}$, and no point other than $r$ lies on all of them. So two different second points $t$ occur, and by Lemma~\ref{transfer} one of them is $p_A$ or $q_A$. Let $r,t,a,\dots$ be this six-cup. By the lemma $t<_Va<_Vr$. If $t=q_A$, we are done. Let $t=p_A$, and suppose $a<_Vq_A$. By the lemma a six-cup of $V$ begins with $p_A,a$. By nonextension $[H,p_A,a]_V=-$. As $p_A$ and $q_A$ are low, $A,H,p_A,a,q_A$ is a five-cap, and $h_V(q_A)\ge4$, a contradiction. So $q_A\le_Va<_Vr$.
\end{proof}

\begin{lemma}\label{thirteenlemma}
$\tau(\mathcal J_V)=13$. Every transversal of $\mathcal J_V$ with at most $13$ points contains all positive points of $V$ before $H_A$.
\end{lemma}
\begin{proof}
First, $p$ is not live for $\mathcal J_V$. All points after $p$ in $V$ are in $Z_V$, as we saw in the proof of Lemma~\ref{full}. So $p$ would be the last point of a member. By Lemma~\ref{endp} this member would start at a low point of $V$, and its height is at most $3$. But this point is in $Z_V$.

Let $S$ be a transversal of $\mathcal J_V$ with at most $13$ points. Such an $S$ exists by Lemma~\ref{full}. We may remove from $S$ the points that are not live, so let $p\notin S$. In $\rev V$ the first omitted point of $S\cup Z_V$ is $p$. As $[B,b,p]_{\rev V}=+$, we can remove $b$. We get a transversal of $V$ with at most $|S|+7\le20$ points. So $|S|=13$, and no point had to be removed. Suppose that $S$ omits a positive point of $V$ before $H_A$. By Lemma~\ref{opening} it is not right-low with $g\le3$, so it is not in $Z_V$. So the first omitted point of the transversal with $20$ points is not after this point. It is positive in $V$, because the low points before $H_A$ are in $Z_V$. We clean up and get $19$ points, a contradiction.
\end{proof}

\begin{lemma}\label{firstfive}
No positive point of $V$ comes before both $r$ and $H_A$. Either $V$ begins with $A,H,p_A,q_A,H_A$, or $V$ begins with $A,H,p_A,q_A,r$ and $r$ is the point immediately before $H$ in $X$.
\end{lemma}
\begin{proof}
Let $x_0$ be the first positive point of $V$, and suppose that $x_0<_Vr$ and $x_0<_VH_A$. By Lemma~\ref{thirteenlemma} every transversal of $\mathcal J_V$ with at most $13$ points contains $x_0$. The points before $x_0$ are low and in $Z_V$. So $x_0$ is the first live point of $\mathcal J_V$. As $x_0$ is positive and $h_V(r)=1$, $I(x_0,r)\ge3$. A six-cup that ends before $r$ could be extended by $r$, so all last points are $\ge r$. Lemma~\ref{peel} with $a=x_0$, $y=r$, $c=\beta=13$, $n\le6$ gives a transversal without $x_0$, a contradiction.

So all points before both $r$ and $H_A$ are low. By Lemma~\ref{rafter} $q_A<_Vr$. So $V$ begins with $A,H,p_A,q_A$. The fifth point is $r$ or $H_A$, since otherwise it would be low with height at least $4$, but only $H_A$ has height $4$ among the low points. Let $r$ be the fifth point, and let $i$ be a point with $r<i<H$ in $X$. By Lemma~\ref{gap} $i<_Vr$, so $i\in\{p_A,q_A\}$. But $[A,H,p_A]_V=[A,H,q_A]_V=-$ shows that $p_A$ and $q_A$ are after $H$ in $X$, a contradiction.
\end{proof}

\section{Corners of type L before type L2}\label{ltwopre}

\begin{proposition}\label{edge}
If $C$ has type \textup{L3}, then $B$ does not have type \textup{L2}.
\end{proposition}
\begin{proof}
Suppose the contrary. By Proposition~\ref{ltypes}, rotated, $X$ begins with $B,b,M,p$, where $M=H_C$. Put $z=q_C$. It is the first point of the end block of $X$, which has at most $7$ points. So $b<M<q<H<z$ in $X$. By Lemma~\ref{types}(iii), rotated,
\begin{equation}\label{bMj}
[b,M,j]_X=-\qquad\text{for }M<_Xj\le_Xz .
\end{equation}
Let $r$ be as in Section~\ref{ltwo}. By Lemma~\ref{single} a six-cup $r,u,e,f,g',h'$ of $X$ has its last five points in $\{y:H\le y<C\}$. By Lemma~\ref{transfer} with $m=M\in W$, $u,e,f,g',h',M$ is a six-cup of $V$. As $M<_Vb$, nonextension gives $[h',M,b]_V=-$, so $[b,M,h']_X=+$, and by \eqref{bMj} $z<_Xh'$. The chord property gives $[r,z,h']_X=+$. The point $h'$ is in the end block of $X$ after $z$, so $h'<_Tz$. As $z$ is low in $T$, $[C,h',z]_T=-$ and $[z,h',C]_X=+$. The four signs of $r<z<h'<C$ begin and end with $+$, so $[r,z,C]=+$ too. So $h'<z<r$ in $V$. But $[h',z,r]_V=-[r,z,h']_X=-$ contradicts $h_V(r)=1$.
\end{proof}

\begin{proposition}\label{twotwo}
The corners $C$ and $B$ do not both have type \textup{L2}, whatever the type of $A$ is.
\end{proposition}
\begin{proof}
Suppose the contrary. So $H_C=b$ is the second point of $X$ and $H=b_A$ is the second point of $V$. Let $r$ be as in Section~\ref{ltwo}. We use this section also at the corner $C$, where $T$ takes the place of $X$ and $X$ that of $V$. Let $x$ be the point that corresponds to $r$. So $x$ is a start of a member of $\mathcal J_X$ with $h_X(x)=1$, and
\[
q_C<x<b\quad\text{in }T .
\]

\emph{The beginnings of $X$ and $\rev V$.} By Lemma~\ref{firstfive}, rotated, $X$ begins with $B,b,p,q,H$ or with $B,b,p,q,x$. The first case is impossible because $q<_Xr<_XH$. So $X$ begins with $B,b,p,q,x$, and $x$ is immediately before $b$ in $T$. In particular $W=\{B,b,p\}$, and $V$ ends with $q,p,b,B$. Since $B,b,p,q$ is a cap in $X$, $b<p<q$ in $T$.

Let $F$ be the family of six-cups of $X$ that avoid $B,b,p,q$. Then $\tau(F)\ge16$. Let $n_0$ be the point immediately before $p_C$ in $T$. By Lemma~\ref{opening} the points before $p_C$ form a cup of $T$ with $2$ or $3$ points, so they are a cap in $\rev X$. So $n_0$ is right-low in $X$, with $g_X(n_0)$ equal to $1$ or $2$. No member of $F$ ends at $n_0$. Suppose one does. In $\rev X$ it begins with $n_0,t'$. As $p_C$ is low in $T$, $[C,n_0,p_C]_{\rev X}=+$, and by nonextension $[C,n_0,t']_{\rev X}=-$. So $t'\neq p_C$, and $t'$ is after $p_C$. The four signs of $C,n_0,p_C,t'$ in $\rev X$ give $[n_0,p_C,t']=-$. So $p_C$ can replace $n_0$, and we get a six-cup of $X$ that ends at $p_C$ and starts at the same point. By Lemma~\ref{endp}, rotated, this point is low in $X$. But the low points of $X$ of height at most $3$ are $B,b,p,q$, a contradiction.

So at most $6$ start labels and $9$ end labels occur in $F$. Hence $\tau(F)=16$ and all these $15$ labels occur. In particular a member of $F$ ends at $C$. The point $x$ is the fifth point of $X$, and a member of $\mathcal J_X\subseteq F$ starts there. So $x$ is the first live point of $F$ and $C$ the last one. As $16\ge8+3$, Theorem~\ref{terminal} gives $[x,j,C]_X=+$ for all $j$ with $x<_Xj<_XC$. So $j<_Vx$ for all these $j$, and \emph{$\rev V$ begins with $B,b,p,q,x$}.

The point $r$ is a start of $V$, and it starts a six-cup that avoids $b$ and $B$, which are in $Z_V$. So at least seven points come after $r$ in $V$. So $r$ is not among the first seven points of $\rev V$, and $r\ne x$. As $q<_Xr<_XH$ and $x$ is the point after $q$, we have $x<r<H$ in $X$.

\emph{No point $y>_Xx$ has $h_X(y)=1$.} Suppose that $y$ is such a point. By Lemma~\ref{thirteenlemma}, rotated, $\tau(\mathcal J_X)=13$, and every transversal of $\mathcal J_X$ with at most $13$ points contains all positive points of $X$ before $H$, in particular $x$. Since $x$ is positive and $h_X(y)=1$, $I(x,y)\ge3$, and all last points are $\ge y$. So Lemma~\ref{peel} with $c=\beta=13$ gives a contradiction.

\emph{The sixth point.} Let $t$ be the point after $x$ in $X$. Then $t\le_Xr<_XH$, and $t$ is positive. Let $F_x$ be the family of members of $F$ that avoid $x$. We have $\tau(F_x)\ge15$. The start label $11$ does not occur in $F_x$, because $b$ is not a start with this label and no point after $x$ has height $1$. So at most $14$ labels occur, hence $\tau(F_x)=15$ and all these labels occur, also $00$ at $C$. Let $S$ be a transversal of $\mathcal J_X$ with $13$ points. It contains $x$ and $t$. As it is a minimum transversal, some member of $\mathcal J_X$ meets it only in $t$. This member avoids $x$, so it is in $F_x$. So $t$ is the first live point of $F_x$, and Theorem~\ref{terminal} gives $[t,j,C]_X=+$ for all $j$ with $t<_Xj<_XC$. So $t$ is the sixth point of $\rev V$. In particular $t\ne r$.

\emph{$L_X(t)=21$.} Let $\mathcal J'$ be the family of members of $\mathcal J_X$ that avoid $x$. Then $\tau(\mathcal J')\ge12$, and the start label $11$ does not occur in $\mathcal J'$. So $11$ labels occur and $\tau(\mathcal J')=12$. If $S'$ is a transversal of $\mathcal J'$ with $12$ points, then $S'\cup\{x\}$ is one of $\mathcal J_X$ with at most $13$ points, so it contains $t$, and $t\in S'$. Suppose that a start $y>_Xt$ of a member of $\mathcal J'$ has the label $21$. We have $h(t)\ge2$ and $A(t)\ge1$, so $L(t)\ge L(y)$ and $I(t,y)\ge3$. Let $e$ be the last point of a member of $\mathcal J'$ and suppose $e<_Xy$. At least five points come before $e$, so $e>_Xx$ and $h(e)\ge2$. By nonextension $D(e,y)\ge2$. As $A(y)=1$, $I(e,y)=1$. So all pairs $i,e$ turn negatively into $y$, and $h(y)\ge h(e)+1\ge3$, a contradiction. So all last points are $\ge_Xy$. Lemma~\ref{peel} for $\mathcal J'$ with $a=t$, $c=\beta=12$ and $n\le6$ gives a transversal of $\mathcal J'$ with at most $12$ points without $t$, a contradiction. The label $21$ occurs in $\mathcal J'$ at a start, and all starts are $\ge_Xt$. So it occurs at $t$.

\emph{The order in $T$.} Let $j\in\{p,q\}$. If $D_X(j,t)\ge2$, then $I_X(j,t)=1$ because $A_X(t)=1$, and $h_X(t)\ge h_X(j)+1\ge3$. So $D_X(j,t)=1$ and $[B,j,t]_X=+$, that is, $t<_Tj$. By Lemma~\ref{gap} $[p,q,x]_X=+$. If $[q,x,t]_X=+$, then $p,q,x,t$ is a four-cup strictly before $H$, against (E4). So $[q,x,t]_X=-$, $D_X(x,t)\ge2$ and $I_X(x,t)=1$. So $[B,x,t]_X=-$, that is, $x<_Tt$. As $x$ is immediately before $b$ in $T$,
\begin{equation}\label{ordert}
x<b<t<p<q\qquad\text{in }T .
\end{equation}

\emph{An exchange.} Let $S_0$ be a transversal of $T$ with $20$ points as in Lemma~\ref{fixedlow}. It contains the low points of heights $0,1,2,3$ and $A$, and its first omitted point is $H_C=b$. So $x\in S_0$. We need the following fact.
\begin{equation}\label{firsttwo}
\begin{minipage}{.86\textwidth}
\emph{If a six-cup of $T$ avoids $A$, starts at $x$ and has its other points in $\{y:b\le_Ty\}$, then its second and its third point are in $\{b,p,q\}$.}
\end{minipage}
\end{equation}
By Lemma~\ref{transfer} for the corner $C$, its second point is one of $b,p,q$, and its third point is before $x$ in $X$. So the third point is one of $B,b,p,q$, and $B$ is not a point of $T$.

A private cup of $x$ for $S_0$ starts at $x$, since the points before $x$ in $T$ are in $S_0$, and it is as in \eqref{firsttwo}. If all private cups of $x$ contained $b$, or if there were none, we could replace $x$ by $b$ in $S_0$. The first omitted point would be $x$, which is positive in $T$ as it is strictly between $q_C$ and $H_C$, and $\tau(T)\le19$. So some private cup of $x$ avoids $b$. By \eqref{firsttwo} and \eqref{ordert} it begins with $x,p,q$, and all its points except $x$ are omitted by $S_0$.

Let $i$ be a point with $x<_Ti<_Tp$ and $i\ne b$, and suppose that $S_0$ omits $i$. The first five points of $\rev V$ are $B,b,p,q,x$, so $i<_Vx$ and $[C,x,i]_T=+$, whereas $x<_Vp$ and $[C,x,p]_T=-$. The four signs of $C<x<i<p$ give $[x,i,p]_T=-$. So $i$ can replace $x$ in the private cup, and we get a six-cup that avoids $S_0$, a contradiction. So \emph{$S_0$ contains all points strictly between $b$ and $p$ in $T$}, in particular $t$.

Let $S_1=(S_0\setminus\{x,t\})\cup\{p,q\}$. It has $20$ points. We claim that it is a transversal of $T$. Suppose that a six-cup avoids $S_1$. It contains $x$ or $t$. The points before $x$ in $T$ are in $S_1$. If it contains $x$, it starts at $x$, its other points are $\ge_Tb$, and it avoids $A,p,q$. This contradicts \eqref{firsttwo}. So it contains $t$ and not $x$. The points of $T$ before $t$ that are not in $S_1$ are $x$ and $b$. If the six-cup contains $b$, it starts at $b$. But $b=H_C$ is the last point of a five-cap in $T$ and not a start. So the six-cup starts at $t$. Let $j$ be its second point. By nonextension $[C,t,j]_T=-$. So $t<_Vj$, and $j$ is among the first five points of $\rev V$, which are $B,b,p,q,x$. As $t<_Tj$, $j\in\{p,q\}\subseteq S_1$, a contradiction. This proves the claim. The first omitted point of $S_1$ in $T$ is $x$, which is positive, and we clean up. So $\tau(T)\le19$, a contradiction.
\end{proof}

\section{The type L3}\label{lthree}

\begin{proposition}\label{lthreeprop}
Let $B$ have type \textup{L3}, and suppose that $X$ begins with $B,b,w,p$, where $[B,b,w]_X=+$.

\noindent\textup{(i)} Let $\mathcal G$ be the family of the six-cups of $V$ that avoid $Z_V\cup\{H\}$. Then $H,p\notin Z_V$, $w\in Z_V$ and $\tau(\mathcal G)\ge11$, and only positive labels occur in $\mathcal G$. The family $\mathcal G$ has a transversal $S_{\mathcal G}$ with at most $12$ points that does not contain $p$, and for every such $S_{\mathcal G}$ the set
\[
S=(Z_V\cup\{H\}\cup S_{\mathcal G})\setminus\{w\}
\]
is a transversal of $V$ with $20$ points. It contains $A,b_A,H,p_A,q_A,b,B$ and all points of $V$ before $H_A$, and it omits $w$, $p$ and $H_A$.

\noindent\textup{(ii)} There is a point strictly between $p$ and $q$ in $X$.
\end{proposition}
\begin{proof}
By Proposition~\ref{ltypes} $V$ begins with $A,b_A,H,p_A$ and $[A,b_A,H]_V=+$. The set $Z_V$ contains $A,b_A,p_A,q_A$ and, as $B,b,w$ is a cap in $\rev V$, also $B,b,w$. The point $H$ is not low in $V$, and by Lemma~\ref{opening} it is not right-low with $g\le3$. So $H\notin Z_V$, and $p\notin Z_V$ as in the proof of Lemma~\ref{full}.

(i) By Lemma~\ref{full} $|Z_V|=8$. So $\tau(\mathcal G)\ge20-9=11$. The start label $11$ does not occur in $\mathcal G$. Indeed a start $s$ that comes after $H$ in $V$ is before $q$ by Lemma~\ref{late}, so $[b_A,H,s]_V=-$ and $h_V(s)\ge2$. The points $A$ and $b_A$ are low. So at most $5$ start labels and $6$ end labels occur, and $N(\mathcal G)+1\le12$.

Suppose that every transversal of $\mathcal G$ with at most $12$ points contains $p$. We work in $\rev V$. The points before $p$ there are $B,b,w\in Z_V$, so $p$ is the first live point. As in the proof of Lemma~\ref{full}, $I(p,q)\ge3$ and all last points of members in $\rev V$ are after $q$. In $\rev V$ at most $n=5$ end labels occur in $\mathcal G$. So Lemma~\ref{peel} with $a=p$, $y=q$, $c=11$, $\beta=12$ gives a contradiction.

Let $S_{\mathcal G}$ be a transversal of $\mathcal G$ with at most $12$ points and $p\notin S_{\mathcal G}$. Then $Z_V\cup\{H\}\cup S_{\mathcal G}$ is a transversal of $V$ with at most $21$ points. Its first omitted point in $\rev V$ is $p$, and $[B,w,p]_{\rev V}=-[B,w,p]_X=+$. By Lemma~\ref{cleanup} $S$ is a transversal of $V$, with at most $20$ points. So it has exactly $20$, and its first omitted point in $V$ is low. As $A,b_A,p_A,q_A\in S$, this point is $H_A$. The other claims are clear.

(ii) Take $S$ as in (i). It is a minimum transversal, so $b_A$ has a private cup. Only $A$ is before $b_A$ in $V$, so the private cup starts at $b_A$. It avoids $A$ and $H$ and starts before $H$. By the definition of type L it contains a point of $W$, so it ends in $W$. It avoids $b$ and $B$. By Lemma~\ref{firstpair} it ends at $p$, and its last but one point $t$ is in $W$. As $t<_Vp$, we have $p<_Xt<_Xq$.
\end{proof}

\section{The type R before type L}\label{typer}

In this section let $C$ have type R. Put $M=H_C$, $z=q_C$, $d=p_C$ and $c=b_C$. By Proposition~\ref{rtype}, rotated, $X$ begins with $B,b,w,p$, where $[B,b,w]_X=+$, and there is a point $\sigma$ with $H<\sigma<M$ in $X$ and $h_X(\sigma)=1$. By Lemma~\ref{types}, rotated,
\begin{equation}\label{upperm}
g_X(M)=1,\qquad [i,M,j]_X=-\quad\text{for }B<_Xi<_XM<_Xj\le_Xz .
\end{equation}
Moreover $C,c,d,M$ is a cap in $T$ that consists of low points. Since $M<_Xz<_Xd<_Xc<_XC$, $M,d,c,C$ is a cup in $X$, and
\begin{equation}\label{omd}
O_X(M,d)\ge3 .
\end{equation}

Suppose in addition that $A$ has type R or L3. By Propositions~\ref{rtype} and~\ref{ltypes}, rotated, $T$ begins with $C,c,u,d$ for some $u$, and $[C,c,u]_T=+$. So $X$ ends with $d,u,c,C$, and $u,c,C$ is a cap in $X$.

\begin{lemma}\label{dcup}
A six-cup of $X$ runs from a point $s$ with $\sigma\le s<M$ to $d$.
\end{lemma}
\begin{proof}
In $X$ pay $B,b,p,q,C,c,M$. Consider a six-cup that avoids these seven points. It does not start after $M$, since otherwise $M$ could be put in front of it, by \eqref{upperm}. If it ends after $M$, it ends after $z$ by \eqref{upperm} and the chord property. So it ends in $W_C$, and by Lemma~\ref{firstpair}, rotated, it ends at $d$.

Suppose that no such six-cup ends at $d$. Then all of them lie strictly before $M$. Their starts are positive. If $e$ is a last point, then $[e,M,z]=-$ and $g(e)\ge2$. If $e$ is right-low, then $e,u,c,C$ is a cap and $g(e)=3$. So the end labels are among $21,22,30,31,32,33$. If $30$ does not occur, then $\tau(X)\le7+11+1=19$. So $30$ occurs. Pay its carrier too. Let $F$ be the family of the six-cups that avoid these eight points. At most $6+5$ labels occur in it, all of them positive, so $12\le\tau(F)\le12$. A transversal $S$ of $F$ with $12$ points together with the eight points is a transversal of $X$ with $20$ points. Its first omitted point is low, so it is not the third point $w$. So $w\in S$. As $S$ has the least possible size, $w$ is live, and it is the first live point of $F$. As $w$ is positive and $h_X(\sigma)=1$, we have $I(w,\sigma)\ge3$, and a six-cup that ends before $\sigma$ could be extended by $\sigma$. So all last points are $\ge\sigma$. Lemma~\ref{peel} with $a=w$, $y=\sigma$, $c=\beta=12$ and $n\le5$ gives a contradiction.

So there is a six-cup from some $s$ to $d$ that avoids the seven points and starts before $M$. Suppose $s<\sigma$. The low points of height at most $3$ are paid, and $H$ has height $4$ and is not a start. So the point $s$ is positive, so $I(s,\sigma)\ge3$. The mixed chord rule for $s<\sigma<d$ gives $O(M,d)\le2$, against \eqref{omd}.
\end{proof}

\begin{lemma}\label{six5}
$X$ begins with $B,b,w,p,q,H$.
\end{lemma}
\begin{proof}
In $X$ pay the seven points $B,b,p,q,C,c,u$, and let $F$ be the family of six-cups that avoid them. The six-cup from Lemma~\ref{dcup} is in $F$, since $H<\sigma\le s$ and its last point $d$ is before $u,c,C$. So $d$ is the last live point of $F$. We have $\tau(F)\ge13$. No low start label occurs in $F$. The points $C$, $c$ and $u$ are right-low with $g=0,1,2$, so at most one low end label occurs in $F$. By Theorem~\ref{terminal} the first live point $x_0$ of $F$ satisfies $[x_0,j,d]=+$ for all $x_0<j<d$. Suppose $x_0<\sigma$. As before the start $x_0$ is positive, so $I(x_0,\sigma)\ge3$, and the mixed chord rule gives $O(M,d)\le2$, against \eqref{omd}. So all members of $F$ start at $\sigma$ or later.

Let $K$ be the set of positive points of $X$ before $H$. It contains $w$, and $w$ is its first point. A six-cup in $K\cup\{y:H\le y<C\}$ that contains a point of $K$ starts in $K$, so before $\sigma$, and avoids $B,b,p,q,C$. So it is not in $F$ and contains $c$ or $u$. By (E2) at the end $B$ of $X$, $2\ge|K|+1$. So $K=\{w\}$, and the points before $H$ are $B,b,w,p,q$.
\end{proof}

\begin{proposition}\label{rl}
Let $C$ have type \textup{R}, and let $A$ have type \textup{R} or \textup{L3}. Then $B$ has type \textup{R}.
\end{proposition}
\begin{proof}
If $B$ has type L2, there is a point strictly between $q$ and $H$ in $X$ by Lemma~\ref{rplace}. If $B$ has type L3, there is one strictly between $p$ and $q$ by Proposition~\ref{lthreeprop}(ii). Both contradict Lemma~\ref{six5}.
\end{proof}

\subsection*{The patterns of the corners}
We go around the triangle in the order $C\to B\to A\to C$ and say that $C$ is followed by $B$, $B$ by $A$, and $A$ by $C$. By rotation every statement on $C$ and $B$ holds for every corner and the one that follows it.

\begin{theorem}\label{allthree}
In a terminal system all three corners have type \textup{L3}.
\end{theorem}
\begin{proof}
By Proposition~\ref{ltypes} each corner has one of the types R, L2, L3. Suppose that $B$ has type L2. By Propositions~\ref{twotwo} and~\ref{edge} $C$ has type R. By Proposition~\ref{twotwo}, rotated, $A$ does not have type L2. So Proposition~\ref{rl} gives a contradiction. By rotation no corner has type L2. If both R and L3 occur, some corner of type R is followed by one of type L3, and the third corner has type R or L3. This contradicts Proposition~\ref{rl}. By Proposition~\ref{rrr} the three corners do not all have type R.
\end{proof}
Table~\ref{patterns} lists the $27$ patterns up to rotation.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{\qquad}lll@{}}
\toprule
pattern & rotations & excluded by & pattern & rotations & excluded by\\
\midrule
R, R, R & 1 & Prop.~\ref{rrr} & L3, L2, R & 3 & Prop.~\ref{edge}\\
R, R, L3 & 3 & Prop.~\ref{rl} & L3, L2, L2 & 3 & Prop.~\ref{edge}, \ref{twotwo}\\
R, L3, L3 & 3 & Prop.~\ref{rl} & L3, L3, L2 & 3 & Prop.~\ref{edge}\\
R, R, L2 & 3 & Prop.~\ref{rl} & L2, L2, L2 & 1 & Prop.~\ref{twotwo}\\
R, L2, L3 & 3 & Prop.~\ref{rl} & L3, L3, L3 & 1 & Section~\ref{last}\\
R, L2, L2 & 3 & Prop.~\ref{twotwo} & & &\\
\bottomrule
\end{tabular}
\medskip
\caption{The types of three corners, each followed by the next one, and the last one by the first one. If type L2 is divided according to the two cases in Lemma~\ref{firstfive}, there are $24$ patterns up to rotation instead of $11$. We do not need this division.}\label{patterns}
\end{table}

\section{Three corners of type L3}\label{last}

By Theorem~\ref{allthree} all corners have type L3. We show that this is impossible. Put
\[
M=H_C,\quad z=q_C,\quad d=p_C,\quad c=b_C,\quad K=H_A .
\]

\subsection*{The three orders}
By Proposition~\ref{ltypes} and rotation, $V$ begins with $A,b_A,H,p_A$, $X$ begins with $B,b,M,p$, and $T$ begins with $C,c,K,d$, where
\[
[A,b_A,H]_V=+,\qquad[B,b,M]_X=+,\qquad[C,c,K]_T=+ .
\]
The rotation takes the points $B,b,M,p,q,H$ of $X$ to the points $A,b_A,H,p_A,q_A,K$ of $V$ and to the points $C,c,K,d,z,M$ of $T$. Since the corners are regular, each view ends with the reverse of the beginning of another one. The three orders are shown in Figure~\ref{orders}. In particular $K,c,C$ are the last three points of $X$ and $d$ is the point before $K$. By Lemma~\ref{types}(iii), rotated,
\begin{align}
[b,M,j]_X&=-\quad\text{for }M<_Xj\le_Xz,\label{pivotx}\\
[c,K,j]_T&=-\quad\text{for }K<_Tj\le_Tq_A .\label{pivott}
\end{align}
As $z$ is low in $T$ and the points after $z$ in $X$ are those before $z$ in $T$,
\begin{equation}\label{zsc}
[z,s,C]_X=+\qquad\text{for }z<_Xs<_XC .
\end{equation}

\begin{figure}[ht]
\centering
\newcommand{\pt}[3]{\fill (#1,#2) circle (1.4pt);\node[above=1.5pt] at (#1,#2) {$#3$};}
\newcommand{\gp}[2]{\node[fill=white,inner sep=1.5pt] at (#1,#2) {$\cdots$};}
\begin{tikzpicture}[x=.68cm,y=1cm]
\foreach \y/\n in {0/X,-1.55/V,-3.1/T}{\draw (0,\y)--(18.4,\y);\node[left] at (-.3,\y) {$\n$};}
% X
\pt{0}{0}{B}\pt{1}{0}{b}\pt{2}{0}{M}\pt{3}{0}{p}\pt{4}{0}{t}\gp{5}{0}\pt{6}{0}{q}\gp{7.3}{0}\pt{8.6}{0}{H}\gp{10.4}{0}\pt{12.2}{0}{z}\gp{13.6}{0}\pt{15}{0}{d}\pt{16.2}{0}{K}\pt{17.3}{0}{c}\pt{18.4}{0}{C}
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (0,-.18)--(6,-.18);
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (12.2,-.18)--(18.4,-.18);
\node at (3,-.55) {\footnotesize end of $V$, reversed};
\node at (15.3,-.55) {\footnotesize beginning of $T$, reversed};
% V
\pt{0}{-1.55}{A}\pt{1}{-1.55}{b_A}\pt{2}{-1.55}{H}\pt{3}{-1.55}{p_A}\gp{4.6}{-1.55}\pt{6}{-1.55}{q_A}\gp{7.3}{-1.55}\pt{8.6}{-1.55}{K}\gp{10.4}{-1.55}\pt{12.2}{-1.55}{q}\gp{13.6}{-1.55}\pt{15}{-1.55}{p}\pt{16.2}{-1.55}{M}\pt{17.3}{-1.55}{b}\pt{18.4}{-1.55}{B}
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (0,-1.73)--(6,-1.73);
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (12.2,-1.73)--(18.4,-1.73);
\node at (3,-2.1) {\footnotesize end of $T$, reversed};
\node at (15.3,-2.1) {\footnotesize beginning of $X$, reversed};
% T
\pt{0}{-3.1}{C}\pt{1}{-3.1}{c}\pt{2}{-3.1}{K}\pt{3}{-3.1}{d}\gp{4.6}{-3.1}\pt{6}{-3.1}{z}\gp{7.3}{-3.1}\pt{8.6}{-3.1}{M}\gp{10.4}{-3.1}\pt{12.2}{-3.1}{q_A}\gp{13.6}{-3.1}\pt{15}{-3.1}{p_A}\pt{16.2}{-3.1}{H}\pt{17.3}{-3.1}{b_A}\pt{18.4}{-3.1}{A}
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (0,-3.28)--(6,-3.28);
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (12.2,-3.28)--(18.4,-3.28);
\node at (3,-3.65) {\footnotesize end of $X$, reversed};
\node at (15.3,-3.65) {\footnotesize beginning of $V$, reversed};
\end{tikzpicture}
\caption{The three orders if all corners have type L3. In each order the first, the second and the fourth point, the point at the end of the first brace and the point in the middle are the low points of heights $0,1,2,3,4$. The third point is the low point of height $4$ of the order that begins at the corner where this order ends. The positions of other points relative to those in the middle are not known.}\label{orders}
\end{figure}

By Proposition~\ref{lthreeprop}(ii) for the corner $B$, with $w=M$, there is a point strictly between $p$ and $q$ in $X$. Let $t$ be the point after $p$ in $X$. So
\begin{equation}\label{tq}
p<_Xt<_Xq .
\end{equation}

\subsection*{Six-cups that end near \texorpdfstring{$C$}{C}}
The aim of this subsection is the following statement.

\begin{proposition}\label{frontprop}
No six-cup of $X$ that starts at $p$ or later ends at a point $e$ with $z<_Xe\le_XK$.
\end{proposition}

We apply Proposition~\ref{lthreeprop}(i) to the corner $C$. There $T$ takes the place of $X$, $X$ that of $V$, $M$ that of $H$, $K$ that of $w$, and $d$ that of $p$. The assumption is satisfied, since $T$ begins with $C,c,K,d$ and $[C,c,K]_T=+$. Let $\mathcal G$ be the family of the six-cups of $X$ that avoid $Z_X\cup\{M\}$. We get a transversal $S_{\mathcal G}$ of $\mathcal G$ with at most $12$ points and a transversal
\[
S=(Z_X\cup\{M\}\cup S_{\mathcal G})\setminus\{K\}
\]
of $X$ with $20$ points. The set $S$ contains $B,b,M,p,q,c,C$ and all points of $X$ before $H$, in particular $t$, and it omits $K$ and $d$. Only positive labels occur in $\mathcal G$, $\tau(\mathcal G)\ge11$, and $K,c,C\in Z_X$.

\begin{lemma}\label{tfirst}
$t$ is the first live point of $\mathcal G$.
\end{lemma}
\begin{proof}
The points before $t$ are $B,b,M,p$, and they are in $Z_X\cup\{M\}$. The point $t$ is not low, since only $q$ and $H$ are low points of $X$ after $p$ among the first points up to $H$. By Lemma~\ref{opening} it is not right-low with $g(t)\le3$. So $t\notin Z_X\cup\{M\}$. As $t\in S$, $t\in S_{\mathcal G}$. If $t$ were not live for $\mathcal G$, then $S_{\mathcal G}\setminus\{t\}$ would also be a transversal of $\mathcal G$ without $d$. Proposition~\ref{lthreeprop}(i) for this transversal says that it leads to a transversal of $X$ with exactly $20$ points that contains $t$. But this transversal is $S\setminus\{t\}$, a contradiction.
\end{proof}

\begin{lemma}\label{exchange}
There is a point $i$ with $t<_Xi\le_Xz$ and $[p,t,i]_X=+$.
\end{lemma}
\begin{proof}
Suppose that $[p,t,i]_X=-$ for all these $i$. Let $S'=(S\setminus\{b,p\})\cup\{d\}$. It has $19$ points. We show that it is a transversal of $X$, which is a contradiction. Suppose that a six-cup avoids $S'$. It contains $b$ or $p$. All other points before $t$, and $t$ itself, are in $S'$. So it starts at $b$ or at $p$, and it avoids $M$ and $t$. Let $s$ be its last point and $r$ its last but one point.

If it starts at $b$, then $[b,M,s]=+$ by the chord property, and \eqref{pivotx} gives $s>z$. If it starts at $p$, then $[p,t,s]=+$, and $s>z$ by our assumption. We have $s\ne C,c,d$, as these points are in $S'$.

If $r=z$, then $[z,s,C]=-$ by nonextension, against \eqref{zsc}. Suppose $r<z$. Then $[r,s,C]=-$ by nonextension and $[z,s,C]=+$. The four signs of $r<z<s<C$ give $[r,z,s]=-$. So $z$ can replace $s$, and there is a six-cup from $b$ or from $p$ to $z$. But $[b,M,z]=-$ and $[p,t,z]=-$ contradict the chord property.

So $z<r<s$. In $T$ the point $s$ is before $r$, and $r$ is before $z$. Let $j<_Ts$. Then $s<_Xj$, since the points up to $z$ in $T$ are the last points of $X$ in the reverse order. By nonextension $[r,s,j]_X=-$, and so $[j,s,r]_T=+$. If $s$ is not low in $T$, there are $i<j<s$ in $T$ with $[i,j,s]_T=+$, and $i,j,s,r$ is a four-cup of $T$ strictly before $z<_TM=H_C$, against (E4). So $s$ is a low point of $T$ before $z=q_C$, that is, $s\in\{C,c,d\}$, a contradiction.
\end{proof}

\begin{lemma}\label{iti}
There is a point $i$ with $t<_Xi\le_Xz$ and $I_X(t,i)\ge3$.
\end{lemma}
\begin{proof}
If $I(p,t)=1$, then a cap with $h(p)=2$ edges that ends at $p$ extends to $t$, so $h(t)\ge3$. As $q$ is low and after $t$, $h(q)\ge4$, a contradiction. So $I(p,t)\ge2$, and with $[p,t,i]=+$ from Lemma~\ref{exchange} we get $I(t,i)\ge3$.
\end{proof}

\begin{lemma}\label{enddown}
Every point $y$ with $z<_Xy\le_Xd$ satisfies $O_X(z,y)\ge3$ and is right-positive in $X$.
\end{lemma}
\begin{proof}
In $T$ we have $y=d$ or $d<y<z$. As $d$ is low in $T$, $[c,K,d]_T=-$. If $d<_Ty<_Tz$, then $[c,K,y]_T=-$ too, since otherwise $C,c,K,y$ would be a four-cup strictly before $M$. (This also follows from \eqref{pivott}.) The points $z,y,K,c$ are in this order in $X$, so $[y,K,c]_X=+$ and $y$ is right-positive. As $z$ is low in $T$, $[K,y,z]_T=-$ and $[z,y,K]_X=+$. So $z,y,K,c$ is a cup in $X$.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{frontprop}}]
\emph{No six-cup that starts at $t$ or later ends at a point $e$ with $z<e\le d$.} Suppose that $\Omega$ is such a six-cup. Let $\mathcal G'=\mathcal G\cup\{\Omega\}$. Then $\tau(\mathcal G')\ge11$. By Lemma~\ref{tfirst} the first live point of $\mathcal G'$ is $t$. Members of $\mathcal G$ avoid $K$, $c$ and $C$. So the last live point $y$ of $\mathcal G'$ satisfies $z<y\le d$, and it is the last point of a member. Only positive labels occur in $\mathcal G$. The end label of $\Omega$ is positive by Lemma~\ref{enddown}. So $\ell(\mathcal G')\le1$ and $r(\mathcal G')=0$. As $11\ge8+1$, Theorem~\ref{terminal} gives $[t,j,y]=+$ for all $t<j<y$. Let $i$ be as in Lemma~\ref{iti}. We have $t<i\le z<y$ and $I(t,i)\ge3$. The mixed chord rule for $t<i<y$ and $j=z$ gives $O(z,y)\le2$, against Lemma~\ref{enddown}.

\emph{No six-cup that starts at $p$ ends at a point $e$ with $z<e\le d$.} Let $f$ be the second point of such a six-cup. We have seen that $I(p,t)\ge2$, so $[x',p,t]=+$ for some $x'<p$. By nonextension $[x',p,f]=-$. So $f\neq t$ and $t<f$. The four signs of $x'<p<t<f$ give $[p,t,f]=-$. So $t$ can replace $p$, against the first part.

\emph{No six-cup that starts at $p$ or later ends at $K$.} Read such a six-cup in $\rev X$, where it begins with $K,f$. As $[c,K,d]_T=-$, $[c,K,d]_{\rev X}=+$. By nonextension $[c,K,f]_{\rev X}=-$. So $f\ne d$, and since $d$ is the point after $K$ in $\rev X$, $f$ is after $d$. The four signs of $c,K,d,f$ in $\rev X$ give $[K,d,f]=-$. So $d$ can replace $K$, and we get a six-cup of $X$ with the same start that ends at $d$. This contradicts the first two parts.
\end{proof}

\subsection*{A right-low end}
\begin{lemma}\label{active}
There is a six-cup in $\{y:p\le_Xy\le_Xz\}$ whose last point $E_X$ is right-low with $g_X(E_X)=3$. We have $E_X<_Xz$.
\end{lemma}
\begin{proof}
In $X$ pay $B,b,M,C,c$. The six-cups that avoid these five points form a family $F$ with $\tau(F)\ge15$. They start at $p$ or later. By Proposition~\ref{frontprop} they end at $z$ or earlier. We count the labels that can occur in $F$. A start $s$ satisfies $M<s\le z$, so $[b,M,s]=-$ by \eqref{pivotx} and $h(s)\ge2$. So the start label is one of $20,21,22,30,31,32,33$. The points $C$, $c$, $K$ are right-low in $X$ with $g=0,1,2$, since $C,c,K$ are the first three points of $\rev X$ and $[C,c,K]_{\rev X}=-[C,c,K]_T=-$. They are not ends in $F$. So the end label is one of $30,11,21,22,31,32,33$. Hence $N(F)\le14$, and $15\le\tau(F)\le N(F)+1$ shows that all these labels occur. In particular the end label $30$ occurs. Its carrier is not $z$, because $[z,d,C]_X=+$ by \eqref{zsc}.
\end{proof}
There is no slack in this count. The lower bound $15$ uses Proposition~\ref{fortyfour} and the upper bound uses Theorem~\ref{family}, both in the order $X$ of the terminal system.

\begin{lemma}\label{place}
$p_A<_VE_X<_Vq_A$. Every interior point $y$ with $y>_XE_X$ satisfies $y>_VE_X$.
\end{lemma}
\begin{proof}
Write $E'=E_X$, and let $a_4,a_5,E'$ be the last three points of the six-cup in Lemma~\ref{active}. As $E'$ is right-low, $[E',y,C]_X=-$ for every interior $y>_XE'$. This is the second claim.

We have $E'<_Xz<_XK$. By nonextension $[a_5,E',K]=-$, and $[E',K,C]=-$. So all four signs of $a_5<E'<K<C$ are negative, and $[a_5,E',C]=[a_5,K,C]=-$. If $[a_4,a_5,K]=+$, then $K$ can replace $E'$ in the six-cup, and we get a six-cup that starts at $p$ or later and ends at $K$, against Proposition~\ref{frontprop}. So $[a_4,a_5,K]=-$, and with $[a_5,K,C]=-$ the four signs of $a_4<a_5<K<C$ are negative, in particular $[a_4,a_5,C]=-$. So
\[
a_4<a_5<E'<K\qquad\text{in }V .
\]
These three points $a_4,a_5,E'$ have the same order in $X$ and in $V$. So $[a_4,a_5,E']_V=+$, and $E'$ is positive in $V$.

As $E'<_Xz$, $E'$ is not in the end block of $X$, so $K<_Tz<_TE'$. Since $E'$ is right-low in $X$, $[E',K,c]_X=-$ and $[c,K,E']_T=+$. By \eqref{pivott} $q_A<_TE'$. The points after $q_A$ in $T$ are those before $q_A$ in $V$. So $E'<_Vq_A$. In $V$ the three points $A,a_4,a_5$ are before $E'$. So $E'$ is not among the first three points $A,b_A,H$. The fourth point is $p_A$, which is low in $V$, while $E'$ is positive. So $p_A<_VE'$.
\end{proof}

\subsection*{The end of the proof}
We apply Lemmas~\ref{active} and~\ref{place} also to the views $V$ and $T$. Let $F_V$ and $E_T$ be the points of $V$ and of $T$ that correspond to $E_X$. By rotation we get the following.
\begin{enumerate}
\item[(a)] $F_V$ is right-low in $V$, $g_V(F_V)=3$, and $p_C<_TF_V<_Tq_C$, that is, $d<_TF_V<_Tz$.
\item[(b)] $E_T$ is right-low in $T$, and $p<_XE_T<_Xq$. Every interior point $y$ with $y>_TE_T$ satisfies $y>_XE_T$.
\end{enumerate}
Write $F=F_V$ and $E=E_T$. If $E<_Tp$, then (b) gives $E<_Xp$, a contradiction. So
\begin{equation}\label{pbeforee}
p<_TE .
\end{equation}

\emph{The order in $V$ is $F<z<q<E<p<M<b<B$.} As $z$ is low in $T$ and $F<_Tz$, $[C,F,z]_T=-$ and $F<_Vz$. The points of $V$ from $q$ on are $W\cup\{q\}$, in the reverse order of $X$, and $z$ is not among them, since $q<_XH<_Xz$. So $z<_Vq$. In $X$ we have $B<b<M<p<E<q$, and these points are in $W\cup\{q\}$.

\emph{$[E,p,M]_V=-$.} By \eqref{pivotx} $[b,M,p]_X=-$. If $[M,p,E]_X=-$, then $b,M,p,E$ is a four-cap, and the low point $q$ extends it, so $h_X(q)\ge4$, a contradiction. So $[M,p,E]_X=+$ and $[E,p,M]_V=-$.

\emph{$[z,E,p]_V=+$.} As $F$ is right-low in $V$, $[F,z,E]_V=-$. If $[z,E,p]_V=-$, then $F,z,E,p,M$ is a five-cap in $V$ and $g_V(F)\ge4$, a contradiction.

\emph{$[z,p,B]_V=-$.} The points of $T$ up to $z$ are the points of the end block of $X$, and $p$ is not among them. So $z<_Tp$, and \eqref{readv} gives the claim.

In the four signs of $z<E<p<B$ in $V$ the first is $+$ and the third is $-$. So the fourth one is $-$, that is, $[E,p,B]_V=-$. By \eqref{readv} $E<_Tp$. This contradicts \eqref{pbeforee}. So there is no terminal system.

\begin{proof}[Proof of Theorem~\textup{\ref{main}}]
Suppose that there are $65$ points in the plane, no three on a line, without a convex heptagon. By Proposition~\ref{real} there is an admissible system, and by Theorem~\ref{terminal} there is a terminal one. We have just shown that there is none.
\end{proof}

\section{The four new formulas}\label{clauses}

In this section we prove Propositions~\ref{oneside}, \ref{twopos} and~\ref{fivetwo}. In each case we suppose that the statement is false, select some six-cups, and describe them by a propositional formula. We go through the program that writes the formula and show that every clause is true for the selected six-cups. The formulas are unsatisfiable, and this proves the propositions. Table~\ref{newformulas} at the end of the section lists them.

\subsection*{Meaning of the variables}
The variables speak about \emph{names}. Every name stands for a point of the signed order $Q$, and different names may stand for the same point unless we say otherwise. Ranks, starts and ends are always those of $Q$, so chains may use points that have no name. The variables have the following meanings.
\begin{itemize}
\item \emph{Order.} For names $i,j$: ``$i<j$'', and in two of the programs also ``$i=j$''.
\item \emph{Signs.} One variable for every set of three names. It is the sign $[i,j,k]$ of the three points in increasing order, if they are different. If two of them coincide, the variable is true by convention.
\item \emph{Ranks.} For names $i,j$ and a number $r$: ``$i<j$ and $I(i,j)\ge r$'', and the same with $D$, $O$ and $W$.
\item \emph{Chains.} ``There is a cup with four points that begins with $i$ and ends with $j,k$'', the same for caps with four points and for cups and caps with five points, and ``there is a cup (cap) with four points from $i$ to $k$'', ``there is a six-cup from $i$ to $k$''.
\item \emph{Abbreviations} for Boolean combinations of statements on names or points. They are introduced below.
\end{itemize}
Some truth values are known in advance and are inserted as constants. For example, the first point of a selected six-cup comes before its second point. A program may omit clauses that would be true. This only makes a formula weaker. So we have to give reasons only for the clauses that are present.

\subsection*{Clauses that hold in every signed order}
The following clauses occur in all four formulas. They do not depend on the selected six-cups.
\begin{enumerate}
\item[(G1)] ``$<$'' is a strict order, and ``neither $i<j$ nor $j<i$'' means equality. Equal names have the same signs with any two other names and the same ranks. The first claim is correct for degenerate triples because of our convention.
\item[(G2)] $I(i,j)\ge r+1$ implies $I(i,j)\ge r$, and the same for the other ranks. $I\le5$, $O\le5$, $D\le4$, $W\le4$. This and the clauses for $I+O\le6$ and $D+W\le5$ are \eqref{sums}.
\item[(G3)] The inequalities \eqref{grow} for $i<j<k$, for both signs.
\item[(G4)] The four-sign rule for $i<j<k<l$ in the following form: if the first and the third, or the first and the fourth of the four signs agree, the signs between them are the same.
\item[(G5)] If $i<j<k<l$ and $[i,j,k]=[j,k,l]$, there is a chain with four points of this sign that begins with $i$ and ends with $k,l$. A cup with four points that ends with $j,k$ and a positive sign $[j,k,l]$ give a cup with five points that ends with $k,l$, and one step further we get a six-cup.
\item[(G6)] If a chain with four or five points begins with $i$ and ends with $j,k$, then $i<j$, the sign $[i,j,k]$ is that of the chain, the rank of the last edge is at least $3$ or $4$, and the chain is one from $i$ to $k$. A chain with four points and one with five points of the other sign do not have the same ends, by (S2).
\item[(G7)] If there is a six-cup from $i$ to $k$, then $[i,j,k]=+$ for all $i<j<k$. This is the chord property.
\end{enumerate}

\subsection*{The paths}
We use the network of \cite[Section~4]{I}. There it is described for subfamilies of a minimal counterexample. The construction, the bound for a cut and the properties below use only that $F$ is a family of six-cups of a signed order. \emph{If a family $F$ of six-cups has $\tau(F)\ge n$, there are $n$ six-cups of $Q$, called paths, with the following properties. For each $i\le6$ the point at position $i$ of a path is the point at position $i$ of some member of $F$, and the first two points and the last two points of a path are those of a member of $F$. Different paths have different first points and different last points. Suppose that two paths have the same point $v$ at the same position $2,\dots,5$, and let $i,v,j$ and $i',v,j'$ be their points at this position and the two neighbouring ones. Then $[i,v,j']=-$ or $[i',v,j]=-$.} We call the last property (N), and the triples $i,v,j'$ and $i',v,j$ the \emph{cross turns} at $v$.

We write $s,b,c,d,p,e$ for the points of a path, and add an index if there are several paths. In a path that lies after $H$ we read the points from right to left. So there $s$ is the last and $e$ the first point. Then the facts on these paths are the reflections of those for paths before $H$.

We need two more facts on starts and ends. The first one is \cite[Lemma~6]{I}, the second one is contained in \cite[Lemma~13]{I}.
\begin{lemma}\label{edge6}
\textup{(i)} Let $i,j$ be the last two points of a five-cup, and let a six-cup start after $j$. Then $W(i,j)\ge3$ and $D(i,j)\le2$. If $i,j$ are the first two points of a five-cup and a six-cup ends before $i$, then $D(i,j)\ge3$.

\noindent\textup{(ii)} Let $s,b$ be the first two points of a six-cup, and $h(s)=3$. Then $D(s,b)=4$, $[s,b,t]=+$ for all $t>b$, and $b$ is not a start. In a set of paths with property \textup{(N)}, two paths with starts of height $3$ have different second points. One can exchange starts between the paths, without losing \textup{(N)} and without changing the sets of starts and ends, so that afterwards the starts of height $3$ are in the same order as their second points.
\end{lemma}

\subsection*{One side: Proposition~\ref{oneside}}
Let $H,u,v$ and $M$ be as in the first part of Proposition~\ref{oneside}, and suppose that the cost of $M$ is at least $7$. We take $7$ paths. All their points are in $M$. The names are $H,u,v$ and the points of the seven paths. We number the paths in the order of the points $p$. In the path with the largest $p$ the points $s$ and $b$ get no name. So there are $43$ names.

\begin{lemma}\label{onesidefacts}
For every path $s,b,c,d,p,e$, all $i\in M$, and all points $x$ of $Q$, the following holds.
\begin{enumerate}
\item $H,u,v$ and $i,H,u$ and $i,H,v$ are caps. So $W(i,H)\ge3$. If $i<j<H$ and $[i,j,H]=-$, where $j\in M$, then $i,j,H,u,v$ is a five-cap. So $W(i,j)\ge4$ and $[x,i,j]=+$ for all $x<i$.
\item $[p,e,H]=-$ and $W(p,e)\ge4$. For $y\in\{u,v\}$ we have $D(H,y)\ge3$ and $W(H,y)\le2$. For $x<p$ we have $[x,p,e]=+$ and $O(x,p)\ge2$. The point $p$ is not an end, and $I(x,p)\le4$.
\item If $x>p$, then $D(p,x)\ge2$ or $I(p,x)\ge5$. If $x\in M$ and $x>p$, then either $[p,x,H]=-$, $[d,p,x]=+$ and $I(p,x)\ge5$, or $[p,x,H]=+$, $[d,p,x]=-$ and $D(p,x)\ge2$.
\item $[d,p,u]=[d,p,v]=-$.
\item Let $p'$ be the point $p$ of another path. Then $p'\ne p$. If $p<p'$, then $W(p,p')\le3$ and $[p,p',H]=+$.
\item If $x\in M$ and $x>e$, then $[e,x,H]=+$ and $I(e,x)\le4$. If $x>e$, then $D(e,x)\ge2$ and $W(e,x)\le3$. If $x\in M$ and $x<e$, then $O(x,e)\ge2$ or $W(x,e)\ge4$.
\item If $x<s$, then $D(x,s)\le3$ and $W(x,s)\ge2$.
\item If $D(d,p)=1$, then $I(x,d)\le3$ for all $x<d$. If $D(c,d)=1$, then $I(x,c)\le2$ for all $x<c$. Two paths with $D(d,p)=1$ have different points $d$, and two paths with $D(c,d)=1$ have different points $c$.
\item If $y\in M$, $p<y$ and $[p,y,H]=-$, then $[s,x,y]=+$ for all $s<x<y$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $[i,H,u]=-$ by assumption, and $[H,u,v]=-$. So $i,H,u,v$ is a cap. The rest follows in the same way, since there is no six-cap.

(2) If $[p,e,H]=+$, then $s,b,c,d,p,e,H$ is a seven-cup. So $p,e,H,u,v$ is a five-cap by (1), $D(H,y)\ge3$, and $W(H,y)\le2$ by \eqref{sums}. There is no six-cap, so $[x,p,e]=+$. As $p$ is the first point of a five-cap, it is not an end. So $I(x,p)\le4$.

(3) If $[d,p,x]=+$, then $s,b,c,d,p,x$ is a six-cup and $I(p,x)\ge5$. Otherwise $D(p,x)\ge2$. Let $x\in M$. If $[p,x,H]=-$, then $[d,p,x]=+$ by (1). If $[p,x,H]=+$, then $[d,p,x]=-$, since otherwise $s,b,c,d,p,x,H$ is a seven-cup.

(4) Otherwise $s,b,c,d,p,y$ is a six-cup for some $y\in\{u,v\}$. The chord property gives $[s,H,y]=+$, but this sign is $-$.

(5) If $p=p'$, both cross turns at this point are positive by (2), against (N). Let $p<p'$. If $W(p,p')\ge4$, then all $[x,p,p']$ with $x<p$ are positive, and $s,b,c,d,p,p'$ is a six-cup. But $p'$ is not an end. So $W(p,p')\le3$, and $[p,p',H]=+$ by (1).

(6) Let $x\in M$, $x>e$. By nonextension $[p,e,x]=-$. If $[e,x,H]=-$, then $p,e,x,H,u,v$ is a six-cap. So $[e,x,H]=+$, $O(e,x)\ge2$ and $I(e,x)\le4$. For all $x>e$ we have $D(e,x)\ge2$ by nonextension, and $W(e,x)\le3$. For $x<e$ we use (1) or $[x,e,H]=+$.

(7) $h(s)\le3$, and $[x,s,b]=-$ by nonextension.

(8) If $D(d,p)=1$, then $[x,d,p]=+$ for all $x<d$. If $I(x,d)\ge4$, then $I(d,p)\ge5$ and $p$ is an end, against (2). If $D(c,d)=1$ and $I(x,c)\ge3$, then $I(c,d)\ge4$ and $I(d,p)\ge5$, the same contradiction. If two paths with $D(d,p)=1$ have the same $d$, both cross turns there are positive, against (N). The same argument works at $c$.

(9) By (3) $s,b,c,d,p,y$ is a six-cup, and we use the chord property.
\end{proof}

\emph{Sorting.} We claim that the last points can be exchanged between the paths so that afterwards the points $e$ are in the same order as the points $p$. Let $p<p'$ and $e'<e$. Then $p<p'<e'<e$. We have $[p,p',H]=+$, $[e',e,H]=+$ and $[p,e,H]=-$. So \eqref{slopes} gives $\mu(e',H)<\mu(e,H)<\mu(p,H)<\mu(p',H)$. Hence $[p,e',H]=[p',e,H]=-$. By (1) $p,e'$ and $p',e$ are the first two points of five-caps, so all earlier points turn positively into these pairs. So we can exchange $e$ and $e'$ and get two six-cups. The turns at the positions $2$, $3$ and $4$ have not changed, and the points $p$ are different. So (N) still holds. Each exchange lowers the number of inversions. Lemma~\ref{onesidefacts} holds for the new paths too, since its proof uses only that the paths are six-cups inside $M$ with property (N).

After sorting, let $p<p'$. Then $e<e'$. Moreover
\begin{equation}\label{pecross}
\text{if }p'<e,\text{ then }[p',e,H]=- ,
\end{equation}
because $\mu(e,H)<\mu(p,H)<\mu(p',H)$.

\begin{proof}[Proof of Proposition~\textup{\ref{oneside}}]
We go through the program \texttt{one\_side.py}.

\emph{Constants and order.} It is given that the points of a path increase, that the seven points $p$ increase and the seven points $e$ increase, that $H$ is after all points of paths and before $u<v$. Clauses say that no $p$ equals an $e$ of any path (Lemma~\ref{onesidefacts}(2)) and that the named points $s$ are different. The other clauses on the order, equal names, ranks and chains are (G1)--(G7). In (G4) and (G5) the program omits the four points that involve names $s,b,c,d$ from three or more paths.

\emph{Clauses on $H,u,v$.} These are $[i,H,u]=[i,H,v]=-$ for all names $i$ before $H$, $[H,u,v]=-$, $D(H,u),D(H,v)\ge3$, $W(H,u),W(H,v)\le2$, $W(i,H)\ge3$, and $[i,j,H]=+$ or $W(i,j)\ge4$ for $i<j<H$. See Lemma~\ref{onesidefacts}(1) and~(2). One more clause, ``$I(i,H)\le4$ or $D(H,u)\ge3$'', is implied by these.

\emph{Clauses on $p$.} For all names $x$: $I(x,p)\le4$, $O(x,p)\ge2$ if $x<p$, and $D(p,x)\ge2$ or $I(p,x)\ge5$ if $p<x$. For $x=p'$: $W(p,p')\le3$. For $p<x<H$: if $[p,x,H]=-$, then $I(p,x)\ge5$, and if $[p,x,H]=+$, then $D(p,x)\ge2$. See (2), (3) and~(5).

\emph{Clauses on $e$ and $s$.} If $e<x<H$, then $[e,x,H]=+$ and $I(e,x)\le4$. For all names $x$: $D(e,x)\ge2$ if $e<x$, $W(e,x)\le3$, and $O(x,e)\ge2$ or $W(x,e)\ge4$ if $x<e$. For all names $x$: $D(x,s)\le3$, and $W(x,s)\ge2$ if $x<s$. See (6) and~(7). A name $x<e$ is in $M$.

\emph{Clauses on one path.} All triples are positive, $[p,e,H]=-$, and
\[
\begin{gathered}
I(b,c)\ge2,\quad I(c,d)\ge3,\quad I(d,p)\ge4,\quad I(p,e)\ge5,\\
O(b,c)\ge4,\quad O(s,b)\ge5,\quad W(p,e)\ge4 .
\end{gathered}
\]
These come from the edges of the path and from (2). Next, $[d,p,u]=[d,p,v]=-$, by (4). If $p<x<H$ and $[p,x,H]=+$, then $[d,p,x]=-$, by (3). If $D(d,p)=1$, then $I(x,d)\le3$, and if $D(c,d)=1$, then $I(x,c)\le2$, for all names $x$, by (8). For names $x,y$ before $H$: if $p<y$, $[p,y,H]=-$ and $s<x<y$, then $[s,x,y]=+$, by (9).

\emph{Clauses on two paths.} For $p<p'$: $[p,p',H]=+$, and if $p'<e$, then $[p',e,H]=-$, by (5) and \eqref{pecross}. If $D(d,p)=1$ and $D(d',p')=1$, then $d\ne d'$. If $D(c,d)=1$ and $D(c',d')=1$, then $c\neq c'$. These are in (8). If $d=d'$, then $[c,d,p']=-$ or $[c',d,p]=-$, and if $b=b'$, then $[s,b,c']=-$ or $[s',b,c]=-$. This is (N).

These are all clauses. The formula is unsatisfiable, so the cost of $M$ is at most $6$. The mirror statement follows by reflection.
\end{proof}

\subsection*{Two sides: Propositions~\ref{twopos} and~\ref{fivetwo}}
Let $H$, $F$ and $G$ be as in Proposition~\ref{fivetwo}. Let $k$ paths be chosen for $F$ and $l$ paths for $G$, each time as described above, where $k,l\ge1$. Every point of a path lies on a member of $F$ or $G$. So
\begin{equation}\label{ihj}
[i,H,j]=-\quad\text{for all points $i$ of paths on the left and $j$ of paths on the right.}
\end{equation}

\begin{lemma}\label{twosidefacts}
The following holds for paths on the left, and the reflection for paths on the right.
\begin{enumerate}
\item If $p,e$ are the last two points of a path on the left and $y,z$ the first two points of a path on the right, then $p,e,H,y,z$ is a cap. So $g(e)\ge3$. All $[x,p,e]$ with $x<p$ are positive, and $p$ is not an end.
\item If $j$ is a point of a path on the left and $e<j$, then $[e,j,H]=+$.
\item The points $p$ of different paths are different, and if $p<p'$, then $[p,p',H]=+$.
\item If $D(c,d)=D(c',d')=1$ for two paths, then $c\neq c'$. If $D(c,d)\ge2$ and $D(c',d')\ge2$, then $d\ne d'$.
\item If an end that belongs to a path comes before $b$, then $D(b,c)\ge3$.
\item Suppose that two paths have starts $s<s'$ with the same positive label $L$. Then $I(s,s')\ge3$. If their last points have the same positive label $R$, too, then $e\le s'$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) $[p,e,H]=-$ and $[H,y,z]=-$ by nonextension, and $[e,H,y]=-$ by \eqref{ihj}. The rest follows because there is no six-cap and no end is the first point of a five-cap.

(2) By nonextension $[p,e,j]=-$. If $[e,j,H]=-$, then $p,e,j,H,y,z$ is a six-cap.

(3) If two paths have the same point $p$, both cross turns are positive by (1), against (N). Let $p<p'$ and $[p,p',H]=-$. Then $p,p',H,y,z$ is a five-cap, so $[d,p,p']=+$, and $s,b,c,d,p,p'$ is a six-cup, but $p'$ is not an end.

(4) If $D(c,d)=1$, then all $[x,c,d]$ are positive. So the first claim follows from (N). Let $d=d'$. By (N) one of the cross turns at $d$ is negative, say $[c,d,p']=-$. Then $D(d,p')\ge3$. But $d,p'$ are the last two points of the five-cup $s',b',c',d,p'$, and a six-cup starts on the right of $H$. This contradicts Lemma~\ref{edge6}(i).

(5) The points $b,c$ are the first two points of the five-cup $b,c,d,p,e$. We use Lemma~\ref{edge6}(i).

(6) The first claim is Lemma~\ref{equal}. For the second one suppose $s'<e$. The last points $e$, $e'$ are different, and by Lemma~\ref{equal} $O(e,e')\ge3$ or $O(e',e)\ge3$. If $e<e'$, then $[s,s',e]=[s',e,e']=+$ by the chord property. So $I(s',e)\ge4$ and $O(s',e)\ge4$, against \eqref{sums}. If $e'<e$, the mixed chord rule for $s<s'<e$ gives $O(e',e)\le2$, a contradiction.
\end{proof}

\emph{Sorting.} As in the case of one side we exchange last points so that the points $e$ are in the same order as the points $p$. The signs that were used there are in Lemma~\ref{twosidefacts}. After this we exchange starts as in Lemma~\ref{edge6}(ii), so that the starts of height $3$ are in the same order as their second points. This changes only the first edges, and Lemma~\ref{twosidefacts} holds for the new paths as well. On the right side we do the same in the reflected form.

\begin{lemma}[{\cite[Lemma~10]{G}}]\label{fans}
Suppose that the paths on the right have at least four different second points. (Here we read these paths from left to right.) Let $Y,a,b,c$ be a four-cup of points of paths on the left. Then $D(a,b)\le2$ or $D(b,c)=1$. The reflected statement also holds.
\end{lemma}
\begin{proof}
Suppose $D(a,b)\ge3$ and $D(b,c)\ge2$. In this proof six-cups on the right are those whose points are points of paths on the right. For a second point $E$ let $s_E,E$ be the first two points of a path. By \eqref{ihj} and nonextension $Y,H,s_E,E$ and $c,H,s_E,E$ are caps.

Let $x_0,x_1,\dots,x_4$ be a five-cup of points of paths on the right. If $[b,x_0,x_1]=+$, then $b,x_0,\dots,x_4$ is a six-cup, but $[b,H,x_4]=-$. So $[b,x_0,x_1]=-$. If $[a,b,x_0]=-$, then a cap with three edges that ends with $a,b$ can be extended by $x_0,x_1$ to a six-cap. So $[a,b,x_0]=+$. This applies to every second point $x_0=E$.

No second point $E$ is the first point of a six-cup on the right. Otherwise let $x$ be its next point. Then $[s_E,E,x]=-$ by nonextension, and $Y,H,s_E,E,x$ is a five-cap. The point $x$ is the first point of a five-cup, so $[a,b,x]=+$, and $Y,a,b,x$ is a four-cup. This contradicts (S2).

For a second point $E$ we have $[b,c,E]=-$, since otherwise the five-cup $Y,a,b,c,E$ and the cap $Y,H,s_E,E$ violate (S2). For two second points $E<E'$ we have $[b,E,E']=-$, since otherwise the five-cup $Y,a,b,E,E'$ and the cap $Y,H,s_{E'},E'$ violate (S2). Take $w<b$ with $[w,b,c]=-$. Then $w,b,c,E$ is a cap, so $[w,b,E]=-$, and $w,b,E,E'$ is a cap.

No five-cap ends with two second points $E<E'$. Let $x$ be the point after $E'$ on a path. If $[E,E',x]=-$, we get a six-cap. If $[E,E',x]=+$, then $E$ is the first point of a six-cup on the right, which we have excluded. So $[c,E,E']=+$, and $[E,E',E'']=+$ for second points $E<E'<E''$, because $w,b,c,E,E'$ and $w,b,E,E',E''$ are not caps. For four second points $E_1<E_2<E_3<E_4$ the five-cup $c,E_1,E_2,E_3,E_4$ and the cap $c,H,s_{E_4},E_4$ violate (S2).
\end{proof}

\subsection*{The clauses for two sides}
The program \texttt{two\_sides.cpp} gets a key such as \key{D 04209+f}. The second and the third digit are $k$ and $l$. The other digits mean that nothing else is prescribed, and the last one before the plus sign would limit the number of labels. This limit is switched off for our formulas (and it is larger than the number of all labels for the key \key{D 0510F+}). The names are $H$ and the $6(k+l)$ points of the paths. On the left the paths are numbered in the order of their starts, and on the right in the order of their last points from right to left. In the following list we write the clauses for the left side. For the right side the program writes the reflected clauses.

\begin{enumerate}
\item \emph{Order.} The points of a path increase, the starts increase with the number, all left names are before $H$ and all right names after $H$. For two names exactly one of $i<j$, $i=j$, $j<i$ holds. The rest is (G1).
\item \emph{Ranks and chains.} These are (G2)--(G7). If $s$ is a start, then $D(i,s)\le3$ and $W(i,s)\ge2$ for $i<s$. If $e$ is an end, then $W(e,j)\le3$ and $D(e,j)\ge2$ for $e<j$. For each pair of names there is one variable that is implied by some clauses and implies nothing. We can take it to be true. Two variables for each name do not occur in any clause.
\item \emph{Before and after.} The variable ``after$(i)$'' is implied if a start of a path comes after $i$, and ``before$(i)$'' if an end of a path comes before $i$. We take them to be true exactly in these cases. If after$(j)$ holds and $I(i,j)\ge4$, then $W(i,j)\ge3$. If before$(i)$ holds and $O(i,j)\ge4$, then $D(i,j)\ge3$. This is Lemma~\ref{edge6}(i).
\item \emph{Cells.} For a name $i$ and $1\le r\le5$, $1\le m\le4$ let $\pi(i;r,m)$ mean that there is a point $w<i$ in $Q$ with $I(w,i)\ge r$ and $D(w,i)\ge m$, and let $\pi'(i;r,m)$ mean that there is a point $w>i$ with $O(i,w)\ge r$ and $W(i,w)\ge m$. The clauses say the following.
  \begin{itemize}
  \item $\pi(i;r,m)$ implies $\pi(i;r-1,m)$ and $\pi(i;r,m-1)$. Equal names have the same cells. If $I(i,j)\ge r$ and $D(i,j)\ge m$, then $\pi(j;r,m)$.
  \item If $\pi(i;r,m)$ and $i<j$, then $I(i,j)\ge r+1$ or $D(i,j)\ge m+1$. This depends on the sign of $w,i,j$.
  \item If $I(i,j)\ge r+1$, then $\pi(i;r,1)$, and if $D(i,j)\ge m+1$, then $\pi(i;1,m)$. For this take the last but one edge of a longest chain.
  \item $\pi(i;r,m)$ and $\pi'(i;6-r,5-m)$ do not both hold. If $w<i<z$ are the points in question, then $I(i,z)+O(i,z)\ge7$ if $[w,i,z]=+$, and $D(i,z)+W(i,z)\ge6$ if $[w,i,z]=-$.
  \item If $i$ is a start, $\pi(i;r,4)$ is false, since $h(i)\le3$. If $i$ is an end, $\pi(i;5,1)$ is true.
  \item If $\pi(i;4,3)$, then after$(i)$ is false. Otherwise $W(w,i)\ge3$ by Lemma~\ref{edge6}(i), and $D(w,i)\ge3$, against \eqref{sums}.
  \item If $i$ is a start, then $\pi(i;2,1)$ is true. This says that the second digit of the start label is positive. The reflected clause for ends is that $\pi'(i;2,1)$ is true if $i$ is an end. Both are written on both sides of $H$. \emph{These are the only clauses that use positive labels. They are present in the formulas for Proposition~\textup{\ref{twopos}} and are left out in the formula for Proposition~\textup{\ref{fivetwo}}.}
  \end{itemize}
\item \emph{The corner $H$.} $[i,H,j]=-$ for left names $i$ and right names $j$, which is \eqref{ihj}. If $e$ is the last point of a path on the left, then $\pi'(e;1,3)$, and if $e<j$ for a left name $j$, then $[e,j,H]=+$. See Lemma~\ref{twosidefacts}(1) and~(2).
\item \emph{One path.} All triples are positive. If $\pi(s;1,3)$, then $h(s)=3$ and $D(s,b)\ge4$, by Lemma~\ref{edge6}(ii).
\item \emph{Two paths on the same side.} We use a prime for the second one.
  \begin{itemize}
  \item $p\ne p'$, $e\neq e'$, and $e<e'$ implies $p<p'$, because the paths are sorted. If $p<p'$, then $[p,p',H]=+$. See Lemma~\ref{twosidefacts}(3).
  \item If $h(s)=h(s')=3$ and $s<s'$, then $b<b'$. This is Lemma~\ref{edge6}(ii).
  \item $D(c,d)\ge2$ or $D(c',d')\ge2$ or $c\neq c'$. $D(c,d)=1$ or $D(c',d')=1$ or $d\ne d'$. See Lemma~\ref{twosidefacts}(4).
  \item If $b=b'$ or $c=c'$ or $d=d'$, one of the cross turns there is negative. This is (N).
  \item $p\neq e'$, by Lemma~\ref{twosidefacts}(1). If $e'<b$, then $D(b,c)\ge3$, by (5) of the same lemma. If $h(s)=3$, then $b\ne s'$, by Lemma~\ref{edge6}(ii).
  \item Labels are described by variables ``the label of $i$ is $t$'', where $i$ is a start or an end and $t$ is one of the six positive labels. For a start they are defined by $\pi(i;1,h)$ and $\pi(i;2,m)$: the label is $hm$ if $\pi(i;1,h)$ and $\pi(i;2,m)$ hold and $\pi(i;1,h+1)$ and $\pi(i;2,m+1)$ do not. Further variables say that two starts, or two ends, have the same positive label. If this is true for $s<s'$, then $I(s,s')\ge3$. If it is true for $e,e'$ too, then $s'<e$ is false. This is Lemma~\ref{twosidefacts}(6). If labels with second digit $0$ are allowed, two equal labels of this kind do not count as ``the same positive label'', and the clauses are still true.
  \end{itemize}
\item \emph{Four paths on the other side.} This group is only written if the key ends with f and there are at least four paths on one side. Then for names $i<j$ of the other side a variable is implied if some name $w<i$ of this side has $[w,i,j]=+$. We take it to be true exactly in this case. If it is true, $j<m$ and $[i,j,m]=+$, then $D(i,j)\le2$ or $D(j,m)=1$. This is Lemma~\ref{fans}, or its reflection if the four paths are on the left, as in M2b. The assumption of the lemma is satisfied because, by Lemma~\ref{twosidefacts}(3), four paths have four different points $p$, and on the right side these are the second points.
\end{enumerate}
These are all clauses for our keys. The program contains further parts for other keys, which write nothing here. In the formula \key{D 0510F+} there are $12$ more variables for the labels that occur. They are implied by the variables for the labels of names and do not occur in any other clause.

\begin{proof}[Proof of Proposition~\textup{\ref{twopos}}]
All labels that occur are positive. The formula with $5$ paths on the left and $1$ on the right, \key{D 0510F+}, is one of the $168$ formulas of \cite{I}. It is unsatisfiable. So $\tau(F)\le4$, and $\tau(G)\le4$ by reflection. If $\tau(F)+\tau(G)\ge6$, then, up to reflection, $\tau(F)\ge4$ and $\tau(G)\ge2$, or both are at least $3$. In the first case we choose $4$ and $2$ paths, in the second case $3$ and $3$. The formulas \key{D 04209+f} and \key{D 03309+f} without the limit on the number of labels are unsatisfiable, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{fivetwo}}]
If $\tau(F)\ge5$ and $\tau(G)\ge2$, we choose $5$ paths on the left and $2$ on the right. The formula \key{D 0520F+} without the limit on the number of labels and without the clause on positive labels is unsatisfiable, a contradiction. The other claim follows by reflection.
\end{proof}

\subsection*{The files}
\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lllrr@{}}
\toprule
formula & used for & program and parameters & variables & clauses\\
\midrule
M1 & Prop.~\ref{oneside} & \texttt{one\_side.py}, \texttt{7 6} & 181,941 & 6,597,430\\
M2a & Prop.~\ref{twopos}, $3+3$ & \texttt{two\_sides}, \texttt{no-budget D 03309+f} & 69,333 & 3,514,027\\
M2b & Prop.~\ref{twopos}, $4+2$ & \texttt{two\_sides}, \texttt{no-budget D 04209+f} & 75,023 & 4,210,968\\
M3 & Prop.~\ref{fivetwo}, $5+2$ & \texttt{two\_sides}, \texttt{any-labels D 0520F+} & 124,269 & 8,913,691\\
\bottomrule
\end{tabular}

\bigskip
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrl@{}}
\toprule
formula & \multicolumn{2}{c}{steps} & SHA-256 of the formula\\
& full & compact &\\
\midrule
M1 & 2,182,657 & 52,936 & \hash{79cc28ba4bfc19ad79631998ec964878eb57f6f08aa33c2083cf8b25fed714b4}\\
M2a & 898,381 & 15,132 & \hash{c426252765a6984742a872a11b83a46a760c27c3f0ff21d2335eab9b1879aec0}\\
M2b & 884,866 & 16,280 & \hash{ce490d1f4d727c26b3e78235c53082c6266487d44cce6011775ca1517282fc13}\\
M3 & 871,799 & 10,467 & \hash{61789866b5a0ee87ef3caf41ddeb9e10f32440ff23e2b54c6accadc435f772e0}\\
\key{D 0510F+} & 1,273,324 & 16,215 & \hash{08998814f1a571bb11b1f795ceb1bf425f91760d6faf16e70979fd49b4839253}\\
\bottomrule
\end{tabular}
\medskip
\caption{The four new formulas, and the one of the $168$ that is used directly. The steps are those of a certificate as the solver wrote it, and of the part of it that is needed.}\label{newformulas}
\end{table}

The program \texttt{two\_sides.cpp} is the program \texttt{cover22.cpp} of \cite{I} with one more argument, which leaves out the limit on the number of labels or, in addition, the clause on positive labels. Without this change it writes \key{D 0510F+} with the hash value in the ledger of \cite{I}.

CaDiCaL~3.1.1 \cite{Cad} found the formulas unsatisfiable and wrote certificates in the LRAT format, and the program \texttt{es7.py} replayed them. AI systems of the authors repeated this on a second machine, with formulas that were written there again and had the same hash values. There are four further checks.
\begin{itemize}
\item A second program, which shares no code with the first ones, describes the same configurations: seven paths on one side, $3+3$ and $4+2$ paths with positive labels, and $5+2$ paths with any labels. All these formulas are unsatisfiable, with replayed certificates. A third program does the same for the first configuration.
\item In the following cases one path or one condition is left out, and the formula becomes satisfiable: six paths on one side, and $4+2$, $3+3$ and $5+1$ paths with any labels. Each solution was tested against every clause.
\item If the points $s$ and $b$ of the seventh path get names too, the formula for one side is also unsatisfiable.
\item The clauses for four paths on the other side (Lemma~\ref{fans}) and the consequences of equal labels (Lemma~\ref{twosidefacts}(6)) are not needed. The formulas M2a, M2b and M3 remain unsatisfiable if both groups are left out, again with replayed certificates.
\end{itemize}
All these checks were made by AI systems, and all share the solver and the replay program.

\section{The bound \texorpdfstring{$44$}{44} in signed orders}\label{fortyfoursection}

Proposition~\ref{fortyfour} says that a signed order without six-cups has at most $44$ points. It has no six-caps by definition, and it contains no cup and cap with common ends and nine points in total. For points in the plane this is \cite[Theorem~1.3]{RG}. The preprint \cite{RG} deduces the theorem from $62$ unsatisfiable formulas. One of them, called T24, is due to Uyar \cite{U}, and the other $61$ are due to Rey Gonz\'alez. We use the bound in the views of admissible systems, also of those that arise by moves. These orders need not come from points. So the statement for points in the plane is not enough, and we need the following version.

\begin{theorem}\label{abstract}
Let $K$ be a finite set of real numbers with a sign for each triple, such that the four-sign rule holds, there is no six-cup and no six-cap, and a cup and a cap with the same two ends have together at most $8$ points, where the ends are counted twice. If the $62$ formulas of \cite{RG,U} are unsatisfiable, then $|K|\le44$.
\end{theorem}

This was formalized in Lean by AI systems of the authors. The formal proof starts from the Lean files of \cite{RG} and \cite{U}. The planar version is public in \cite{L}. There the set $K$ is given by points in the plane, and the plane enters only through the four-sign rule and the three excluded configurations. In the abstract version these four properties are the assumptions, and the parts of the proof that deduced them from the plane, or used the plane for reversing the order, were replaced. The theorem is public in \cite{L} as \texttt{Heptagon.kept44\_abstract}. It is stated there for a finite subset of any linear order, and its formulas are the same Lean terms as in the planar version. A second AI system wrote a port of its own from the same files. It is the theorem \texttt{ES7.SignedOrder.card\_le\_44} in the folder \texttt{lean44} at \url{https://github.com/macklpgr/convex-heptagon-65}, and it is stated for real numbers, as here. Both build with Lean~4.37.1 and Mathlib and depend only on the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The assumption that the $62$ formulas are unsatisfiable is a hypothesis of both formal theorems. It is not proved in Lean. Lean does not check either that the program which writes the formulas for the solver is right. For the $62$ formulas the files were written by the Lean definitions themselves.

\begin{proof}[Proof of Proposition~\textup{\ref{fortyfour}}]
Let $Q$ be a signed order without six-cups. A finite linear order can be embedded into the real numbers. So $Q$ is a set as in Theorem~\ref{abstract}: (S1) is the four-sign rule, (S3) excludes six-caps, and (S2) gives the last condition. Hence $|Q|\le44$, provided that the $62$ formulas are unsatisfiable. A solver found this, and the certificates were replayed, as described below.
\end{proof}

\subsection*{How the deduction goes}
For orientation we sketch the deduction of \cite{RG} in the language of signs. Suppose $|K|=45$. For an edge $xy$ consider the pair $(I(x,y),D(x,y))$. The set of the pairs at the edges into $y$, closed downwards, is the \emph{shape} of $y$. Different points have different shapes, because of \eqref{grow}. If no five-cup and no five-cap ends in a set, its shapes lie in a $3\times3$ square, and there are at most $20$ of them. So there are points where five-cups or five-caps end, and points where they start. A point where a five-chain of one sign ends is not the start of a five-chain of the other sign.
\begin{enumerate}
\item T24, S23 and Y12 bound a set in which no five-chain of one sign ends and whose last point starts a five-chain: it has at most $23$ points, and at most $22$ if this five-chain has the missing sign.
\item The formulas S20, M23, KR, V, AB and D describe a set with $23$ points of this kind together with a few points where five-chains both end and start. They limit how many of these there are and in which order they come.
\item By (1) one can count the points before the last start of a five-chain and after the first end of one, for both signs. The bounds of (1) are almost attained: the four deficits, together with the number of points where no five-chain starts or ends in the middle, add up to $2$. By (2) only one distribution of these deficits remains. In this case the points are divided into classes whose sizes are given by three small numbers, and there are $22$ possibilities. The $22$ formulas of type R exclude them.
\end{enumerate}
The numbers of formulas are $1$ (T24), $9$ (S23), $1$ (Y12), $1$ (S20), $9$ (M23), $12$ (KR), $2$ (V), $1$ (AB), $4$ (D) and $22$ (R), together $62$. We emphasize that this is a sketch. The proof is the formal one.

\subsection*{The formulas}
AI systems of one of the authors wrote and solved all $62$ formulas again. T24 has a certificate with $5{,}506{,}414$ steps. The other $61$ have the hash values published with \cite{RG}. Four of them were divided into cases. In total $1{,}798$ pieces with $3{,}874{,}181{,}953$ steps were replayed. The SHA-256 of the list of pieces is
\begin{center}
\hash{b069073f305837d987a7e8a49348560d60075518ce0df60b2e09ae191434fb36}.
\end{center}
Two programs confirmed that the cases cover all assignments.

\section{Remarks on the proof}\label{remarks}

\subsection*{Where there is no slack}
The proof uses two bounds in orders that need not come from points. The first is $20\le\tau(Q)$, which comes from the bound $44$. It is used only for views of admissible systems, also of systems that arise by moves. The second is $\tau(F)\le N(F)+1$. It is also used in the orders with moved points in Sections~\ref{tests} to~\ref{twostrong} and in $V^*$ in Section~\ref{position}. In many places the count has no slack: if one of the bounds used there were worse by $1$, the step would fail. Table~\ref{slack} lists the main ones. The number $65$ enters only through the $64$ points of a view.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.43\textwidth}p{.29\textwidth}l@{}}
\toprule
place & count & uses\\
\midrule
all views, \eqref{twentyone} & $64-44=20$ and $20+1=21$ & both\\
Proposition~\ref{real} & $1+17+1=19$ & both\\
Lemma~\ref{opposite12}, Propositions~\ref{opposite123}, \ref{onesided} & two savings from $21$ give $19$ & both\\
Lemmas~\ref{early}, \ref{bothstrong}, Theorem~\ref{cyclic} & $n\le|D|+2$, $21-2=19$ & both\\
Theorem~\ref{regular} & $18+1$, $8+12-1$, $2+16+1$, $20-1$ & both\\
Lemma~\ref{beforeq}, Propositions~\ref{ltypes}, \ref{rtype} & $19$, $19$, $20\le10+\varepsilon$ & both\\
Proposition~\ref{terminates} & $13$ against $14$ & $N+1$\\
Theorem~\ref{terminal}, $m\ge1$ & $8<9$, $9<10$ & the four new formulas\\
Lemmas~\ref{full}, \ref{fixedlow}, \ref{thirteenlemma} & $12$, $20$, $20$ & both\\
Proposition~\ref{rrr} & $13=6+6+1$, $12=6+5+1$ & both\\
Proposition~\ref{twotwo} & $16=15+1$, $15=14+1$, $12=11+1$ & both\\
Proposition~\ref{lthreeprop}, Lemma~\ref{dcup} & $20$; $7+11+1=19$, $12=11+1$ & both\\
Lemma~\ref{active} & $15=14+1$ & both\\
\bottomrule
\end{tabular}
\medskip
\caption{Places where the count has no slack.}\label{slack}
\end{table}

\subsection*{How the proof was checked}
AI systems of several authors read earlier versions of all sections of the proof step by step, without a program. Most of these readers knew parts of the proof before. Then two AI systems of a second author, which had not seen the proof, read a draft of this text from the first to the last line. Their corrections are included. They found no gap that could not be closed, but several sentences were wrong as written or lacked a reason, and these have been corrected. Some parts were also tested by programs. For example, the table in the proof of Lemma~\ref{mutation} was tested on $90{,}800$ moves in systems with $8$ to $11$ names. The clauses of the four new formulas were compared with the reasons in Section~\ref{clauses}, clause group by clause group, by reading the programs. The deduction in this paper has not been formalized, and no person has checked it.

\subsection*{Data}
The programs that write the formulas, the replay program, and a ledger with the hash values of the $168+4+62$ formulas are in the folder \texttt{check} at \url{https://github.com/macklpgr/convex-heptagon-65}. The files say which of these formulas were solved again for this paper and which were not.

\section*{Contributions and use of AI}
The mathematics and the text were produced by AI systems run by the authors. AI systems found the proof and checked it. No person has checked the proof, and the paper has not been peer reviewed.

\begin{itemize}
\item \emph{Mack Grenfell} (GPT-6 Codex): the proof, the four new formulas and their programs. Claude Opus~5.6 put the proof into its present order, with shorter arguments in Sections~\ref{peeling}, \ref{threer} and~\ref{ltwopre}, wrote this paper, tested the moves and wrote a second encoding of the new formulas.
\item \emph{Wilhelm Klopp} (Claude Opus~5.6, Gemini~4 Neon): Lean proofs, for signed orders, of the family theorem and of the bound $44$, given their formulas; the new run of the $62$ formulas, and a second run of the $168$ and of the four new formulas; two readings of the whole proof and one of Section~\ref{moves}; an independent encoding of the last contradiction; and a proof of its own that all clauses of the new formulas hold. The labels go back to his work in \cite{G}.
\item \emph{Dave Askey} (GPT-6 Codex and Claude Fable): an independent encoding and check of a different final contradiction for three corners of type L3, which is not in this paper. It assumes the beginnings of the three orders and the ends in Lemma~\ref{active}.
\item \emph{Josh McStay} (Claude Opus~5 and~5.6): an independent encoding of the formulas for two sides, a proof without a program that a move leads to an admissible system again, and readings of parts of the proof.
\item \emph{Johann Klopp} (Claude Opus~5.6): the bound of six points on one side in Proposition~\ref{oneside}, with an independent encoding, and a reading of Section~\ref{sixth}.
\item \emph{James Robert Brisbourne} (Claude Opus~5.6): readings of Sections~\ref{omission} to~\ref{position} and~\ref{lthree} to~\ref{last}, and tests by programs of the moves, of the change of order in Section~\ref{tests}, and of the facts behind the clauses of the four new formulas.
\item \emph{Lorenz K\"obis} and \emph{Lukas Koebis}: the joint work of 24 and 25 December 2026 from which \cite{G}, \cite{H}, \cite{I} and this paper came. Their parts are described in \cite{G}.
\item \emph{\LeoName} (Claude Opus~5.5 and~5.6): readings of Sections~\ref{tests} to~\ref{position} and~\ref{peeling} to~\ref{lthree}, and the different final contradiction mentioned above.
\end{itemize}

The authors are grateful to Carlos Rey Gonz\'alez and Ali Uyar, whose public work the bound $44$ depends on.

\end{document}